\documentclass[a4paper,USenglish]{lipics-v2021}
\usepackage{mathtools,amssymb,booktabs,tikz}
\usepackage{placeins,tabularx,needspace}
\usetikzlibrary{arrows.meta,positioning}

\newcommand{\CAPSOR}{\textup{\textsc{Capsor}}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\clients}{\mathcal C}
\newcommand{\fac}{\mathcal F}
\newcommand{\resolved}{\mathcal R}
\newcommand{\unresolved}{\mathcal U}
\newcommand{\anchored}{\mathcal H}

\newcommand{\Ball}[2]{B(#1,#2)}
\newcommand{\region}[1]{Y(#1)}
\newcommand{\types}[1]{T(#1)}
\newcommand{\YES}{\texttt{YES}}
\newcommand{\NO}{\texttt{NO}}

\definecolor{capblue}{HTML}{195B95}
\definecolor{capred}{HTML}{B12936}
\definecolor{capink}{HTML}{24374D}
\definecolor{capgray}{HTML}{63748B}
\tikzset{
  cap edge/.style={draw=capink,line width=.7pt},
  cap arrow/.style={cap edge,-{Stealth[length=1.8mm]}},
  cap dot/.style={circle,inner sep=0pt,minimum size=1.35mm,fill=capink},
  cap vertex/.style={circle,inner sep=1pt,minimum size=6mm,
    draw=capblue,line width=.65pt,fill=white},
  cap blue/.style={draw=capblue,fill=capblue!9,line width=.75pt},
  cap red/.style={draw=capred,fill=capred!9,line width=.75pt},
}

\NewDocumentEnvironment{defproblemx}{m +b}{%
  \par\smallskip\noindent
  \begin{tabularx}{\linewidth}{|>{\bfseries}lX|}
    \hline
    \multicolumn{2}{|l|}{#1}\\
    #2\\
    \hline
  \end{tabularx}%
  \par\smallskip
}{}

\newcommand{\defmyproblem}[4]{
  \begin{defproblemx}{%
    \makebox[\dimexpr\linewidth-2\tabcolsep-2\arrayrulewidth\relax][s]{%
      #1\hfill\textbf{Parameter:}~#3}}
    Input: & #2 \\
    Task: & #4
  \end{defproblemx}%
}
\title{Tight Deterministic FPT Approximation for Capacitated Sum of Radii}
\titlerunning{Tight FPT Approximation for Capacitated Sum of Radii}
\author{Abhinav Anand}{Chennai Mathematical Institute, India}
  {abhinava.ug2024@cmi.ac.in}{}{}
\author{Pranabendu Misra}
  {Chennai Mathematical Institute, India \and \url{https://pranabendu.bitbucket.io/}}
  {pranabendu@cmi.ac.in}{https://orcid.org/0000-0002-7086-5590}{}
\author{Shivesh K. Roy}
  {Chennai Mathematical Institute, India \and \url{https://sites.google.com/view/shiveshroy}}
  {roykumarshivesh@gmail.com}{https://orcid.org/0000-0003-0896-3437}{}
\authorrunning{A. Anand, P. Misra, and S. K. Roy}
\Copyright{Abhinav Anand, Pranabendu Misra, and Shivesh K. Roy}
\hideLIPIcs
\makeatletter
\let\@oddfoot\@empty
\makeatother

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\RR}{\mathbb R}
\newcommand{\FPT}{\mathrm{FPT}}
\newcommand{\Wone}{\mathrm{W[1]}}
\newcommand{\E}{\mathbb E}
\newcommand{\core}[1]{C^\circ(#1)}
\newcommand{\stock}[1]{P(#1)}
\newcommand{\mass}[1]{D(#1)}
\colorlet{emphasisred}{capred}
\newcommand{\markset}{\mathcal M}
\newcommand{\gain}{\mathcal G}
\newcommand{\Ind}{\operatorname{ind}}
\newcommand{\pay}{\mathcal P}
\newcommand{\rgm}{(3-1/k)}
\newcommand{\req}{\bigl(\alpha-1/(500k)\bigr)}

\begin{document}
\nolinenumbers
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\hypersetup{pdfsubject={Fixed-parameter approximation for capacitated clustering}}
\maketitle

\begin{abstract}
In Capacitated Sum of Radii, we are given a finite metric space on a
set $P$ of $n$ points, a capacity $U_p$ for each $p\in P$, and a
positive integer $k$. We choose at most $k$ centers from $P$ and
assign each point to one of them. A center $p$ can serve at most
$U_p$ points. Each point can be chosen as a center at most once
(hard capacities), and the capacities may differ from one point to
another (nonuniform capacities). The radius of a cluster is the
distance from its center to its farthest point. We seek an assignment
minimizing the sum of the cluster radii.

We give deterministic fixed-parameter tractable (FPT) algorithms
for nonuniform hard capacities. Our approximation factors are
$3-1/k$ in general metrics for $k\ge2$ and $\alpha-1/(500k)$ in
Euclidean space of arbitrary dimension, where
$\alpha=\sqrt{2+\sqrt2}\approx1.848$. Both algorithms run in time
$2^{O(k^2)}|\mathcal I|^{O(1)}$, where $|\mathcal I|$ is the
input length. We use Hall's theorem to analyze both algorithms.
In Euclidean space we also average squared distances over an
array of shared clients.

For nonuniform hard capacities, we rule out every fixed approximation
factor below $3$ in general metrics and below $\alpha$ in Euclidean
space. Both lower bounds hold for deterministic polynomial-time
algorithms assuming $\mathrm{P}\ne\mathrm{NP}$ and for deterministic
FPT algorithms assuming $\FPT\ne\Wone$. The Euclidean lower bounds
hold even for points with bounded integer coordinates in logarithmic
dimension. Under $\FPT\ne\Wone$, we also rule out a saving of order
$1/k^{1-\varepsilon}$ below either threshold for any fixed
$0<\varepsilon<1$. Under the $k$-Clique hypothesis, the order
$1/k$ is optimal in both settings.

Both upper bounds extend to the supplier model, where the clients
and candidate centers are specified separately. They also hold
for soft capacities, which allow several copies of a center.
For Euclidean inputs with soft capacities or uniform hard
capacities, we obtain a factor of at most $\alpha-1/10000$
in both models. Even with uniform capacities, hard or soft, the
Euclidean supplier problem admits no deterministic FPT
approximation within any fixed factor below
$\sqrt{9787/3771}\approx1.611$ unless $\FPT=\Wone$.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Suppose we wish to serve a set of points from $k$ centers. If the
cost of the solution is the largest distance from a point to its
center, we obtain the classical $k$-center
objective~\cite{HochbaumS85}.
Consider two solutions with cluster radii $(10,10,10)$ and $(10,1,1)$.
Both have cost $10$ under this objective. If we pay separately for
the radius of each cluster, their costs are $30$ and $12$. This
second objective is the \emph{sum of radii}~\cite{CharikarP04}.

A capacity limits the number of points a center can serve. This
changes even the question of how to check a proposed solution.
Suppose three centers can serve four points each. Their balls
together cover twelve points, and each ball contains at least four
points. Can we assign all twelve points? If the first two balls
together contain only seven points, an assignment is impossible.
These two centers must serve eight distinct points between them.

The same counting question will guide our choice of centers. We
first state the problem formally.

\defmyproblem{\textsc{Capacitated Sum of Radii} (\CAPSOR{})}%
  {A finite metric space $(P,d)$, a nonnegative integer capacity $U_p$
   for each $p\in P$, and a positive integer $k$.}%
  {$k$}%
  {Choose a set $S\subseteq P$ of at most $k$ centers and an assignment
   $\varphi:P\to S$ such that $|\varphi^{-1}(s)|\le U_s$ for each
   $s\in S$. Minimize $\sum_{s\in S}\max_{x\in\varphi^{-1}(s)}d(s,x)$,
   where an empty cluster has radius zero. Report infeasibility if
   no such assignment exists.}

We write $n=|P|$. Every point is both a \emph{client} to be served
and a candidate center. We call this the \emph{co-located model}.
A point chosen as a center may itself be assigned to any chosen
center. The capacities are \emph{hard} since we may choose a point
as a center only once. Capacities are \emph{uniform} if all the
values $U_p$ are equal. The \emph{nonuniform} case allows these
values to differ.

\subsection*{Our results}

We write $|\mathcal I|$ for the length in bits of the entire
input $\mathcal I$, including the capacities and $k$. An
algorithm is fixed-parameter tractable (FPT) in $k$ if it runs
in time $f(k)|\mathcal I|^{O(1)}$, where $f$ is computable and
the polynomial exponent is independent of $k$.

We consider two settings. In general metrics the input gives
the matrix of rational distances. In Euclidean space the input
gives the rational coordinates of the points in $P\subseteq\RR^d$,
and $d(x,y)=\norm{x-y}_2$. The dimension is part of the input.
In both settings, we first consider the problem as defined above.
Table~\ref{tab:prior-results} compares our results with earlier FPT
bounds for this problem.

\subparagraph*{General metrics.}
For nonuniform hard capacities, Filtser and
Gadekar~\cite{FiltserG26} gave a deterministic FPT
$(3+2\sqrt2+\varepsilon)$-approximation.
In concurrent and independent work, Dai and Li~\cite[Theorem~1.3]{DaiLi26}
obtained a deterministic FPT $(5+\varepsilon)$-approximation when
clients and candidate centers are specified separately. Their
upper bounds apply in particular when both sets are $P$.
Our first algorithm gives a factor strictly below $3$ for every $k$.

\begin{theorem}\label{thm:metric-upper}
For $k\ge2$, \CAPSOR{} in general metrics with nonuniform hard
capacities admits a deterministic $\rgm$-approximation in time
$2^{O(k^2)}|\mathcal I|^{O(1)}$. For $k=1$ we can find an
optimum solution in polynomial time.
\end{theorem}

Sections~\ref{sec:metric-upper} and~\ref{sec:analysis} give the
algorithm and its proof. The saving $1/k$ below three is positive
for every $k$ and tends to zero as $k$ grows. The next theorem
shows why we cannot replace it by a positive constant.

\begin{theorem}\label{thm:metric-lower}
For every fixed $1\le\rho<3$, a deterministic $\rho$-approximation
algorithm for \CAPSOR{} would imply $\mathrm{P}=\mathrm{NP}$
if it runs in polynomial time, and $\mathrm{FPT}=\mathrm{W[1]}$
if it runs in FPT time parameterized by $k$. Both lower bounds
hold even for shortest-path metrics of unweighted bipartite
graphs of diameter three with two consecutive capacity values.
\end{theorem}

We prove Theorem~\ref{thm:metric-lower} in
Section~\ref{sec:metric-lower}. Both lower bounds continue to
hold if a center can be opened several times, with each copy
having its own capacity and radius. These are \emph{soft capacities}.
In the \emph{supplier model} we specify the clients and candidate
centers separately. Section~\ref{sec:supplier} shows that the upper
bound holds in this model for both hard and soft capacities, and
that the two lower bounds hold even for uniform soft capacities.
Table~\ref{tab:model-results} summarizes the bounds for both models
in general metrics and in Euclidean space.

\begin{table}[!p]
\centering
\caption{FPT bounds for \textsc{Capacitated Sum of Radii}.
We choose at most $k$ distinct centers from the input set $P$.
In the earlier upper bounds, $\varepsilon>0$ is an arbitrary fixed constant.
Under $\FPT\ne\Wone$, a lower bound $\tau$ excludes every fixed
factor below $\tau$ for deterministic FPT algorithms.
A dash means no bound is listed, and (R) marks a randomized algorithm.
Here $\alpha=\sqrt{2+\sqrt2}\approx1.84776$.}
\label{tab:prior-results}
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
 & \multicolumn{2}{c}{\textbf{Upper bound}} & \textbf{Lower bound}\\
\cmidrule(lr){2-3}\cmidrule(l){4-4}
Source & Uniform & Nonuniform & Nonuniform\\
\midrule
\multicolumn{4}{@{}l}{\textbf{General metrics}}\\
Inamdar and Varadarajan~\cite{InamdarV20}
  & $28$ & \textemdash & \textemdash\\
Bandyapadhyay et al.~\cite{BandyapadhyayLS23}
  & $4+\varepsilon$ (R) & $15+\varepsilon$ & \textemdash\\
Jaiswal et al.~\cite{JaiswalKY26}
  & $3+\varepsilon$ (R) & $4+\sqrt{13}+\varepsilon$ (R) & \textemdash\\
Filtser and Gadekar~\cite{FiltserG26}
  & $3+\varepsilon$ (R) & $3+2\sqrt2+\varepsilon$ & \textemdash\\
Dai and Li~\cite{DaiLi26}
  & $3+\varepsilon$ (R) & $5+\varepsilon$ & \textemdash\\
\addlinespace[2pt]
\textbf{This work} (Thms.~\ref{thm:metric-upper}, \ref{thm:metric-lower})
  & $3-1/k$ & $3-1/k$ & $3$\\
\midrule
\multicolumn{4}{@{}l}{\textbf{Euclidean space of arbitrary dimension}}\\
\textbf{This work} (Thms.~\ref{thm:eu-upper}, \ref{thm:eu-lower}, \ref{thm:eu-variants})
  & $\alpha-\max\{1/(500k),1/10000\}$ & $\alpha-1/(500k)$ & $\alpha$\\
\bottomrule
\end{tabular*}\par
\smallskip
\begin{minipage}{\linewidth}
Our algorithms are deterministic and run in time
$2^{O(k^2)}|\mathcal I|^{O(1)}$. The factors are for $k\ge2$.
We solve the case $k=1$ exactly. In Euclidean space,
Remark~\ref{rem:more} gives a factor of $\alpha-\min\{a,k\}/(500k)$
in time $2^{O(k^2)}|\mathcal I|^{O(a)}$ for every fixed positive integer $a$.

\smallskip
\noindent
\textbf{Savings for nonuniform capacities.}
In both settings, a saving of order $1/k$ is optimal under the
Clique hypothesis, which rules out a deterministic $N^{o(s)}$-time
algorithm for $s$-Clique on $N$ vertices.
\end{minipage}\par
\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Assumption & Excluded saving for all sufficiently large $k$ & Reference\\
\midrule
$\FPT\ne\Wone$ & $c/k^{1-\varepsilon}$ for fixed $c>0$ and $0<\varepsilon<1$ & Theorem~\ref{thm:poly-saving}\\
\hyperref[sec:saving]{Clique hypothesis} & $g(k)/k$ for every unbounded computable $g\colon\mathbb N\to\mathbb Z_{\ge0}$ & Corollary~\ref{cor:full-saving}\\
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[!p]
\centering
\caption{FPT bounds for the co-located and supplier models.
Each upper bound holds in both models with the running time in
Table~\ref{tab:prior-results}.
Under $\FPT\ne\Wone$, a lower bound $\tau$ excludes every fixed
factor below $\tau$ for deterministic FPT algorithms.
Here $\alpha=\sqrt{2+\sqrt2}$ and $\sqrt{9787/3771}\approx1.6110$.}
\label{tab:model-results}
\small
\setlength{\tabcolsep}{0pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}p{.29\linewidth}
>{\centering\arraybackslash}p{.33\linewidth}
>{\centering\arraybackslash}p{.17\linewidth}
>{\centering\arraybackslash}p{.21\linewidth}@{}}
\toprule
 & \textbf{Upper bound} & \multicolumn{2}{c@{}}{\textbf{Lower bound}}\\
\cmidrule{3-4}
Capacities & Both models & Co-located & Supplier\\
\midrule
\multicolumn{4}{@{}p{\linewidth}@{}}{\textbf{General metrics}
\hfill Theorems~\ref{thm:metric-upper} and~\ref{thm:metric-lower},
Corollaries~\ref{cor:supplier-upper} and~\ref{cor:supplier-soft-lower}}\\
Nonuniform, hard or soft & $3-1/k$ & $3$ & $3^{\dagger}$\\
Uniform, hard or soft & $3-1/k$ & \textemdash & $3^{\dagger}$\\
\midrule
\multicolumn{4}{@{}p{\linewidth}@{}}{\textbf{Euclidean space of arbitrary dimension}
\hfill Theorems~\ref{thm:eu-upper}, \ref{thm:eu-lower},
\ref{thm:eu-variants}, and~\ref{thm:eu-uniform-gap}}\\
Nonuniform hard & $\alpha-1/(500k)$ & $\alpha$ & $\alpha$\\
Nonuniform soft & $\alpha-\max\{1/(500k),1/10000\}$ & \textemdash & $\sqrt{9787/3771}$\\
Uniform, hard or soft & $\alpha-\max\{1/(500k),1/10000\}$ & \textemdash & $\sqrt{9787/3771}$\\
\bottomrule
\end{tabular}\par
\smallskip
\begin{minipage}{\linewidth}
\textsuperscript{\textdagger}\,Dai and Li~\cite[Theorem~1.2]{DaiLi26} proved the bound for
uniform hard capacities. This also covers nonuniform hard capacities.
In Section~\ref{sec:soft-hardness} we show that their construction gives
the same bound for uniform soft capacities. For soft capacities, Dai and
Li~\cite[Theorem~1.6]{DaiLi26} gave a randomized FPT
$(3.795+\varepsilon)$-approximation.

\smallskip
\noindent
For general metrics, both bounds on the saving in Table~\ref{tab:prior-results}
hold in the supplier model even for uniform hard or soft capacities
(Corollary~\ref{cor:supplier-saving}).
\end{minipage}
\end{table}

\subparagraph*{Euclidean space.}
For uniform capacities and centers anywhere in $\RR^d$,
Bandyapadhyay, Lochet, and Saurabh~\cite[Theorems~3 and~4]{BandyapadhyayLS23}
gave a randomized FPT $(2+\varepsilon)$-approximation in arbitrary
dimension and a $(1+\varepsilon)$-approximation for fixed $d$.
In Table~\ref{tab:prior-results}, centers must belong to $P$.
The two choices of candidate centers can give different optima.
Write $\alpha=\sqrt{2+\sqrt2}$.

\begin{theorem}\label{thm:eu-upper}
In Euclidean space of arbitrary dimension, \CAPSOR{} with nonuniform
hard capacities admits a deterministic $\req$-approximation in time
$2^{O(k^2)}|\mathcal I|^{O(1)}$. The same result holds in
the supplier model.
\end{theorem}

We describe the Euclidean search in Section~\ref{sec:esearch} and
complete its analysis in Section~\ref{sec:eend}. The exponent
of $|\mathcal I|$ is independent of both $k$ and the dimension.
Remark~\ref{rem:more} gives a trade-off between this exponent
and the saving below $\alpha$. Both algorithms report
infeasibility when there is no solution. The next result
explains why the same constant $\alpha$ appears in the analysis of
the algorithm and in the lower bound.

\begin{theorem}\label{thm:eu-lower}
For every fixed $1\le\rho<\alpha$, a deterministic $\rho$-approximation
for Euclidean \CAPSOR{} with nonuniform hard capacities would imply
$\mathrm{P}=\mathrm{NP}$ if it runs in polynomial time and $\FPT=\Wone$
if it runs in FPT time parameterized by $k$. Both lower bounds hold
even for $n$ distinct points in dimension $O_\rho(\log n)$ with
coordinates in a fixed finite set of integers and only three
positive capacity values.
\end{theorem}

\subparagraph*{Does opening several copies of a center help?}
Consider the supplier model with nonuniform capacities and assume
$\FPT\ne\Wone$. In general metrics the threshold for deterministic
FPT approximation is $3$ for both hard and soft capacities
(Section~\ref{sec:supplier}). In Euclidean space, allowing several
copies of a center strictly improves this threshold. With hard
capacities the threshold is $\alpha$ by
Theorems~\ref{thm:eu-upper} and~\ref{thm:eu-lower}, since the
co-located problem is a special case of the supplier problem.
With soft capacities we can save a positive constant below
$\alpha$, independently of $k$.

More precisely, Theorem~\ref{thm:eu-variants} gives an approximation
factor of $\alpha-\max\{1/(500k),1/10000\}$ for soft capacities
in both the co-located model and the supplier model. The same
guarantee holds for uniform hard capacities. The search and its
running time remain unchanged. To prove the stronger guarantee,
we compare an optimal solution with one obtained by replacing
some of its clusters.

The exact threshold for soft capacities in the Euclidean supplier
model remains open. Our bounds place it between
$\sqrt{9787/3771}\approx1.6110$ and
$\alpha-1/10000\approx1.847659$. The lower bound of
Theorem~\ref{thm:eu-uniform-gap} holds even for uniform capacities,
hard or soft, under the respective assumptions of
Theorem~\ref{thm:metric-lower}. Section~\ref{sec:eu-variants}
gives the proofs of both results. We leave the problem of
closing this gap for future work, as we suspect that it will
require a different algorithm.

\subparagraph*{How much can we save as a function of $k$?}
We return to nonuniform hard capacities. Both algorithms save
a constant times $1/k$ below the respective thresholds. Could we, for example, save $1/\sqrt{k}$ in either
setting? We answer this question by counting the centers of small
radius in the solutions returned by an approximation algorithm.

\begin{theorem}\label{thm:poly-saving}
Let $\tau=3$ for general metrics and $\tau=\alpha$ for Euclidean
space of arbitrary dimension. Fix $0<\varepsilon<1$ and $c>0$.
In either setting, a deterministic FPT algorithm for \CAPSOR{}
with nonuniform hard capacities and approximation factor at most $\tau-c/k^{1-\varepsilon}$
for all sufficiently large $k$ would imply $\FPT=\Wone$.
\end{theorem}

We prove Theorem~\ref{thm:eu-lower} in Section~\ref{sec:elower}.
Section~\ref{sec:saving} proves Theorem~\ref{thm:poly-saving}
using the reductions of Sections~\ref{sec:metric-lower}
and~\ref{sec:elower}. Under the additional assumption that no
deterministic algorithm decides $s$-Clique on $N$ vertices in
time $N^{o(s)}$, Corollary~\ref{cor:full-saving} rules out
$\tau-g(k)/k$ for every unbounded computable nonnegative integer
function $g$. Thus both savings have the right order under this
assumption. The lower bounds on the saving in Euclidean space use
arbitrary dimension.

\subsection*{Overview of the proofs}

\subparagraph*{Which clients can we count together?}
Imagine that we know how many clients each center in an optimal
solution serves. We call this number its load. When we move the
centers, we may also change the loads. They must still sum to $n$
and respect the capacities. By Hall's theorem it then suffices
to show that every collection of centers reaches at least as
many clients as its total load.

We start with regions that we know how to serve. Each client
in their union gets the type of one region containing it.
For a collection of centers we count the clients associated
with its regions first. Outside these regions we count each
retained client at the first center that retained it. If a
center loses clients in this count, we show that the collection
reaches many additional clients. We choose types so that this
argument works for every collection at once. Section~\ref{sec:common}
introduces the counting argument.

\subparagraph*{Finding the centers.}
For each cluster we build a list of candidate centers. Each
candidate marks some clients. We double the weight of a client
whenever we select a candidate marking it. If we can keep selecting
candidates of small weight, each client occurs infrequently on
the list. Otherwise a small hitting set gives us information
about the optimal center. In a general metric this information
is a nearby client. In Euclidean space it gives us a direction
in which we can move a reference point closer to the center.

\subparagraph*{Why can we save something below three?}
We guess one optimal center of largest radius $R$. Keeping its
radius saves $2R$ over tripling all radii. Suppose we have to
choose another center. A candidate reaching many clients could
be a poor choice if most of them already lie in the fixed region.
We therefore build a second list that gives preference to clients
outside this region. Using this list may require a small decrease
in the load.

We show that a single label $p$ can take all the places released
by these decreases. If its radius $r_p$ is at most $R/2$, we
increase the fixed radius by $2r_p$. Otherwise we increase the
budget at $p$ from $3r_p$ to $r_p+2R$. Either way we spend at
most $R$. The main step is to show that the changed loads work
for every collection of centers, even one containing $p$ and
none of the centers whose loads decreased.

\subparagraph*{What changes in Euclidean space?}
Index the rows of an array by the candidates on one list and
its columns by the candidates on another. Suppose that the two
candidates at every row--column pair share a client. Put one such
client in the corresponding entry. After translating
the array to have mean zero, the sum of the mean squared lengths
of the row means and of the column means is at most the mean
squared length of the entries. On one side this gives a factor
$2+\sqrt2$ for squared distances. We use the list frequencies
to turn this observation into a bound on the number of common
clients (Section~\ref{sec:egrid}).

There is a second difficulty. A candidate can have enough
clients in total and too few of one type. We express changes
of counts as transfers between regions. The forest in
Section~\ref{sec:forest} lets us cancel the remaining errors.
Each selected edge has a different region that can pay for
it. One payment may cover several changes in the counts.
Section~\ref{sec:epay} determines the radii. We then return
to the same application of Hall's theorem.

\subparagraph*{How do we limit the number of guesses?}
There can be $k$ different types at each of $k$ centers.
Even specifying one of $k$ ranges for each count separately
would give $k^{k^2}$ possibilities. In general metrics we
add regions in batches so that an old type can only shrink.
We use a flow to preserve the totals needed for Hall's theorem
while dropping some individual lower bounds. Between any two
requests, the bounds that increase from a positive value start
at one of at most five levels. In Section~\ref{sec:metric-encoding}
we use this restriction to count entire sequences of requests.

In Euclidean space we group types that require nearly the
same radius. A change inside a group transfers demand from
one region to another. We set aside a few centers of small
total radius where we can reverse many such transfers at
once. A weighted graph describes the changes that these
centers can absorb. In Section~\ref{sec:ecoding} we use a
determinant to bound the number of guesses for a whole
group. We then correct all the counts together, keeping
the radius increases within the original budget.

\subparagraph*{Where does the constant saving come from?}
The array bound is needed in full only for certain clusters.
For each such cluster, choose a type containing a large fraction
of its clients. Group the clusters that chose the same type.
Suppose a group chose type $T$ and has $b$ clients in total.
Since each client occurs on only a small fraction of each list,
we can show that $|T|\ge kb$. The optimum has at most $k$
clusters, so some original cluster contains at least $b$ clients
of type $T$. With soft capacities we open an extra copy of its
center. One extra copy suffices even if several groups choose
the same original cluster. With uniform hard capacities we
keep one center from each group.

One cluster may pay for an increase in another center's radius.
When we add up the payments over all clusters, we find that
the search saves at least $1/500$ of the sum of the rounded
radii of the original clusters outside these groups. The
replacement solution costs at most $20$ times this sum.
By optimality, the sum is at least $\OPT/20$. Thus we save
at least $\OPT/10000$ below $\alpha\OPT$.

\subparagraph*{Why are the constants tight for nonuniform hard capacities?}
We give each vertex of a graph a set of clients. Adjacent vertices
share a block of clients. We choose capacities so that two adjacent
vertices cannot both serve their prescribed loads at small radii.
In a graph metric, a center has to pay three instead of one to
reach a missing client. In Euclidean space we place the points on
a sphere. The ratio of the two relevant distances approaches
$\sqrt{2+\sqrt2}$.

\subsection*{Related work}

Without capacities, it suffices to cover the points by at most
$k$ balls. In general metrics, Charikar and
Panigrahy~\cite{CharikarP04} gave a constant-factor approximation
for the minimum sum of radii. Friggstad and
Jamshidian~\cite{FriggstadJ22} improved the factor to $3.389$,
and Buchem, Ettmayr, Rosado, and Wiese~\cite{BuchemERW24} obtained
a polynomial-time $(3+\varepsilon)$-approximation.

Gibson, Kanade, Krohn, Pirwani, and
Varadarajan~\cite{GibsonKKPV10} proved
NP-hardness even for shortest-path metrics of weighted planar
graphs and gave a randomized quasi-polynomial-time approximation
scheme for general metrics. Grandoni, Gupta, and
Yadav~\cite[Theorem~1.1]{GrandoniGYPTAS26} recently gave a
randomized polynomial-time approximation scheme.

For the same problem parameterized by $k$, Chen, Xu, Xu,
and Zhang~\cite[Theorem~1]{ChenXXZ24} gave a randomized FPT
$(2+\varepsilon)$-approximation. Grandoni, Gupta, and
Yadav~\cite[Theorem~1.1]{GrandoniGY26} gave a deterministic
$(1+\varepsilon)$-approximation. For
$0<\varepsilon\le 1/2$, its running time is
\[
 (1/\varepsilon)^{O((k/\varepsilon)\log(1/\varepsilon))}
 \cdot n^{O(\varepsilon^{-3}\log(1/\varepsilon))}.
\]
This is FPT in $k$ for each fixed $\varepsilon$. In both schemes
of Grandoni, Gupta, and Yadav, the exponent of $n$ depends
on $\varepsilon$. Gadekar's lower
bound~\cite[Theorem~1]{Gadekar26} concerns an efficient parameterized
approximation scheme, with running time $f(k,1/\varepsilon)n^{O(1)}$
and a polynomial exponent independent of both $k$ and $\varepsilon$.
He ruled out such a scheme under $\mathrm{FPT}\ne\mathrm{W[2]}$.
This also applies to \CAPSOR{} by setting every capacity to $n$.

For the uncapacitated problem in the Euclidean plane, Gibson
et al.~\cite{GibsonKKPV12} gave an exact polynomial-time algorithm
when the centers belong to the input and the costs of two
solutions can be compared efficiently. Their algorithm extends
to every fixed dimension. In Theorems~\ref{thm:eu-upper}
and~\ref{thm:eu-lower}, the dimension is part of the input and
the centers have capacities.

One can also impose a lower bound on the number of clients
served by each open center. Ahmadian and Swamy~\cite{AhmadianS16}
studied this version of sum of radii with outliers, where one
may leave at most a prescribed number of clients unserved.
A uniform lower bound is \emph{mergeable}, meaning that the
union of two feasible clusters is again feasible.
Bandyapadhyay and Chen~\cite{BandyapadhyayC25} and
Gadekar~\cite{Gadekar26} studied sum of radii under mergeable
constraints. Even a uniform upper bound fails this test. For
$U\ge1$, two clusters of size $U$ cannot be served by one
center of capacity $U$.

For the maximum-radius objective, the farthest-first rule of
Gonzalez~\cite{Gonzalez85} repeatedly selects a point farthest
from the centers chosen so far. Without capacities, we can
assign every point to its nearest center. With capacities, even
when a feasible assignment exists, this rule for assigning
points may overload a center. Khuller and
Sussmann~\cite{KhullerS00} studied uniform capacities, and
Cygan, Hajiaghayi, and Khuller~\cite{CyganHK12} gave a
constant-factor approximation for nonuniform hard capacities.
An et al.~\cite[Theorem~1]{AnBCGMS15} improved the factor to $9$.

For capacitated $k$-median, we add the distances of all clients
to their assigned centers. Cohen-Addad and Li~\cite{CohenAddadL19}
gave an FPT $(3+\varepsilon)$-approximation for this objective
in general metrics. Chakrabarty and Swamy~\cite{ChakrabartyS19}
studied the more general objective of minimizing a monotone
symmetric norm of the vector of client distances. For this
objective with capacities, Dai, Li, and Peng~\cite[Theorem~1]{DaiLP26}
gave an FPT $(3+\varepsilon)$-approximation assuming access to
an efficient oracle for evaluating the norm. In \CAPSOR{}, we
first take the maximum distance within each cluster and then
add these maxima. Thus the grouping of the distances matters.

For the sum of radii with uniform hard capacities, Inamdar and
Varadarajan~\cite{InamdarV20} gave an FPT $28$-approximation.
Bandyapadhyay, Lochet, and Saurabh~\cite{BandyapadhyayLS23}
improved the factor to $4+\varepsilon$, and Jaiswal, Kumar, and
Yadav~\cite{JaiswalKY26} improved it to $3+\varepsilon$.
Filtser and Gadekar~\cite{FiltserG26} obtained the same factor
for any monotone symmetric norm of the radii.

For nonuniform capacities, Bandyapadhyay, Lochet, and
Saurabh~\cite{BandyapadhyayLS23} constructed replacement clusters.
Jaiswal, Kumar, and Yadav~\cite{JaiswalKY26} improved the guarantee
by pruning a set of candidate points to approximate an optimal
cluster. Filtser and
Gadekar~\cite{FiltserG26} used dense balls and exchanges of clients
to improve it further.

On the hardness side, Bandyapadhyay et
al.~\cite[Theorems~5 and~6]{BandyapadhyayLS23} ruled out a fully
polynomial-time approximation scheme (FPTAS) for uniform
capacities unless $\mathrm{P}=\mathrm{NP}$. Such a scheme would
run in time polynomial in the input length and $1/\varepsilon$.
Their result holds in general metrics. In Euclidean space,
where they allow centers anywhere in $\RR^d$, it holds even
for $k=2$. In general metrics, Filtser and
Gadekar~\cite[Theorem~1]{FiltserG26} proved that
approximating the uniform-capacity problem within any fixed factor
below $1+1/e$ is NP-hard.

\FloatBarrier

\section{Choosing centers and counting clients}\label{sec:common}

We first give the parts of the proofs of
Theorems~\ref{thm:metric-upper} and~\ref{thm:eu-upper} that are
common to both settings. We distinguish the clients that have to
be served from the places at which we can open centers. For example,
two balls intersect if they contain a common \emph{client}. This
distinction also occurs in the classical $k$-supplier problem
of Hochbaum and Shmoys~\cite{HochbaumS86}, where one minimizes
the largest radius. Cygan and Kociumaka~\cite[Theorem~1]{CyganK14}
studied that objective with hard or soft capacities and outliers.
We use the supplier model of Dai and Li~\cite[Definition~2.1]{DaiLi26},
where we serve all clients and pay the sum of the radii.

\defmyproblem{\textsc{Supplier Capacitated Sum of Radii}}%
  {A set $\clients$ of clients, a disjoint set $\fac$ of candidate
   facilities, a pseudometric $d$ on $\clients\sqcup\fac$, a
   nonnegative integer capacity $U_f$ for each $f\in\fac$, and a
   positive integer $k$.}%
  {$k$}%
  {Open at most $k$ facility copies and assign every client to one
   of them. Each copy of $f$ may serve at most $U_f$ clients. With
   hard capacities we may open at most one copy of each facility.
   With soft capacities we may open several. Minimize the sum of
   the radii of the open copies, or report infeasibility.}

A pseudometric allows distinct objects to be at distance zero.
Thus, if a point plays both roles, we can give it a client copy and
a facility copy at distance zero. Both inherit all distances from
the point, and the facility copy keeps its capacity. Identifying
the two copies recovers the original instance and preserves every
assignment and its cost. In particular, this represents \CAPSOR{}
with hard capacities.

Dai and Li assume that all capacities are positive. We also allow
$U_f=0$. Since such a facility cannot serve any client, we may
discard it without changing feasibility or the optimum. In the
co-located model we keep the client copy of the point.

We work with hard capacities until Section~\ref{sec:supplier}. Write
$n=|\clients|+|\fac|$ in the analysis of the search. For the
co-located problem we have $n=2|P|$ under this convention.
For $y\in\clients\sqcup\fac$ and $r\ge 0$, write
$\Ball{y}{r}=\{x\in\clients:d(y,x)\le r\}$. We say that $y$
\emph{reaches} these clients at radius $r$.

In a Euclidean supplier instance each client and each facility
has rational coordinates in $\RR^d$. Distinct identifiers may
have the same coordinates. In the co-located case we use two
copies of $P$, one for each role. We also use balls centered at
reference points in the ambient space. Only input facilities
may be opened.

Return the empty assignment if there are no clients. Otherwise we
can test feasibility by summing the largest $\min\{k,|\fac|\}$
capacities. This sum must be at least $|\clients|$, and the condition
suffices since every facility reaches every client at a sufficiently
large radius. If the sum is too small, report infeasibility.
When $k=1$, we can solve the problem exactly by
checking each facility of sufficient capacity.

In the rest of the algorithm, to \emph{guess} an object means to try
all the possibilities we specify. We order clients and facilities
by input order, labels and indices by numerical order, and tuples
lexicographically. We resolve all remaining ties by these orders.

\subsection{When do the centers admit an assignment?}\label{sec:hall-test}

For the analysis, suppose that the instance is feasible and has
at least one client. Fix an optimal solution of cost $\OPT$ with
$m\le k$ nonempty clusters. Label
them by $[m]=\{1,\ldots,m\}$. For each $i\in[m]$, let $o_i$ be its
facility, $C_i$ its set of clients, $N_i=|C_i|$, and $r_i^*$ its
radius. We call $i$ the \emph{owner} of each client in $C_i$. All these
objects refer to the fixed solution. The algorithm has no access to
the partition $C_1,\ldots,C_m$ or to the numbers $N_i$.

Suppose we choose distinct facilities $c_i$ and give $c_i$ a
\emph{radius budget} $b_i$. To prove that these choices work,
it suffices to find nonnegative numbers $\ell_i$, called
\emph{loads}, with $\ell_i\le U_{c_i}$,
$\sum_i\ell_i=|\clients|$ and
\begin{equation}\label{eq:hall}
 \left|\bigcup_{i\in S}\Ball{c_i}{b_i}\right|
      \ge \sum_{i\in S}\ell_i\qquad\text{for all } S\subseteq[m].
\end{equation}
As in earlier algorithms for
\CAPSOR{}~\cite{BandyapadhyayLS23,FiltserG26}, we test a choice
of balls by bipartite matching. Here the loads in~\eqref{eq:hall}
can be fractional. We explain why the resulting assignment is
nevertheless integral.

Give $c_i$ exactly $\min\{U_{c_i},|\clients|\}$ slots. Make a
bipartite graph with the clients on one side and all these slots
on the other. Join each client to all the slots of each center
that reaches it. Take any subset $D$ of clients, and let $S$ be
the set of centers that reach no client of $D$. By~\eqref{eq:hall},
$\sum_{i\in S}\ell_i\le|\clients|-|D|$. Each center outside $S$
has at least $\ell_i$ slots, all adjacent to some client in $D$.
Thus the neighborhood of $D$ has size at least
$\sum_{i\notin S}\ell_i\ge |D|$. Hall's theorem~\cite{Hall35}
gives a matching covering every client.

We can test a trial by finding a maximum matching with the
algorithm of Hopcroft and Karp~\cite{HopcroftK73}. We need
neither the loads nor a list of all the inequalities. If the
loads are integers, the same proof with just $\ell_i$ slots
at each center gives an assignment with exactly these loads.
For fractional loads we use only the capacity guarantee above.

\subparagraph*{An example.}
Imagine $s^2$ clients arranged in $s$ rows and $s$ columns. There
is a facility for each row and each column. Join each client to
the two facilities of its row and column by unit edges, and take
shortest-path distances. Any row and column together reach just
$2s-1$ clients at radius one. If both facilities need to serve $s$
clients, we are one client short. But from the row facility we can
reach \emph{every} client in three steps, as illustrated in
Figure~\ref{fig:grid}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[x=.62cm,y=.62cm]
    \path[fill=capblue!10] (0,2) rectangle (4,3);
    \path[fill=capred!11] (3,0) rectangle (4,4);
    \path[fill=capblue!23!capred!36] (3,2) rectangle (4,3);
    \draw[step=1,black!26,line width=.3pt] (0,0) grid (4,4);
    \draw[capblue,line width=.85pt] (0,2) rectangle (4,3);
    \draw[capred,line width=.85pt,dashed] (3,0) rectangle (4,4);
    \foreach \u in {.5,1.5,2.5,3.5}
      \foreach \v in {.5,1.5,2.5,3.5}
        \node[cap dot] at (\u,\v) {};
    \node[anchor=east,text=capblue] at (-.12,2.5) {Row $y$};
    \node[anchor=south,text=capred] at (3.5,4.04) {Column $z$};
    \node[anchor=west] at (4.48,2.5) {$x$};
    \draw[capgray,thin] (3.64,2.5)--(4.48,2.5);
    \node[anchor=west] at (4.48,.5) {$w$};
    \draw[capgray,thin] (3.64,.5)--(4.48,.5);
  \end{scope}
  \begin{scope}[shift={(4.52,0)}]
    \node[font=\footnotesize\bfseries] at (3.4,2.59) {A path from the row to a client in the column};
    \node[cap vertex,cap blue] (y) at (0,1.50) {$y$};
    \node[cap vertex,draw=capink] (x) at (2.24,1.50) {$x$};
    \node[cap vertex,cap red] (z) at (4.48,1.50) {$z$};
    \node[cap vertex,draw=capink] (w) at (6.72,1.50) {$w$};
    \foreach \a/\b in {y/x,x/z,z/w}
      \draw[cap edge] (\a) -- node[above] {$1$} (\b);
    \node[below=2pt of y,align=center] {Row\\facility};
    \node[below=2pt of x,align=center] {Common\\client};
    \node[below=2pt of z,align=center] {Column\\facility};
    \node[below=2pt of w,align=center] {Target\\client};
  \end{scope}
\end{tikzpicture}
\caption{The row and column together contain seven clients when
$s=4$. For a target $w$ outside row $y$, let $z$ be its column
and let $x$ be the client common to the row and column. The path
$y,x,z,w$ has length three. Clients in row $y$ are at distance one.}
\label{fig:grid}
\end{figure}

We will often use the following form of this observation. For a
ball $B=\Ball{y}{r}$, write $3B=\Ball{y}{3r}$. If
$D=\Ball{z}{s}$ meets $B$ and $s\le r$, then
\begin{equation}\label{eq:meeting}
 D\subseteq \Ball{y}{r+2s}\subseteq 3B.
\end{equation}
Indeed, for $x\in B\cap D$ and $w\in D$ we have
$d(y,w)\le d(y,x)+d(x,z)+d(z,w)\le r+2s\le 3r$.

\subsection{Regions and client types}\label{sec:order}

Suppose we have a set $\resolved\subseteq[m]$ of labels and a
region $Y_H\subseteq\clients$ for each $H\in\resolved$. A center
chosen for $H$ will reach all of $Y_H$. Write
$C_H^\circ=C_H\cap Y_H$ for the clients of $H$ in this region.
Call these clients \emph{local} at $H$. Put $C_i^\circ=\varnothing$
for $i\notin\resolved$. In general metrics $C_H^\circ=C_H$ for
$H\in\resolved$. In Euclidean space even a label with a region
can have clients outside it.

Give each client in the union of the regions the type of some
region containing it. Let $T_H$ be the clients of type $H$ and
let $T_\bot$ consist of the clients outside all regions. For
$A\subseteq\resolved$ put
\[
 \region{A}=\bigcup_{H\in A}Y_H,\qquad
 \types{A}=\bigcup_{H\in A}T_H,\qquad
 \core{A}=\bigcup_{H\in A}C_H^\circ .
\]
We always have $\types{A}\subseteq\region{A}$. A local client
of $H\in A$ may have a type outside $A$. We will need to
control this loss for all $A$ at the same time. In Euclidean
space we order the regions and assign each covered client to
the first region containing it. The next lemma concerns this
rule.

\begin{lemma}\label{lem:order}
There is an order of $\resolved$ such that for every $A\subseteq\resolved$,
\begin{equation}\label{eq:order}
 |\core{A}\setminus\types{A}|
 \le \sum_{J\in A}|Y_J\cap\core{\resolved\setminus A}|.
\end{equation}
\end{lemma}
\begin{proof}
Choose an order minimizing the number of pairs $(x,J)$ with
$x\in C_H^\circ\cap Y_J$ and $J$ preceding $H$. Count every
such earlier region, even if it does not give $x$ its type.
Move the labels in $A$ to the front, preserving the relative
order within $A$ and within its complement. Every client in
$\core{A}\setminus\types{A}$ loses at least one pair, the one
with its former first region. Each new pair has its region in
$A$ and its local owner outside $A$. Minimality shows that the
number of lost pairs cannot exceed the number of new ones.
This gives~\eqref{eq:order}.
\end{proof}

The Euclidean algorithm uses this order for all the regions
in the proof of completion. In general metrics we use it within
each new batch of regions. Lemma~\ref{lem:incremental} bounds
the loss when we combine the new types with the old ones.

\subsection{A sufficient condition for all the Hall inequalities}
\label{sec:commonhall}

We give a counting argument that will be used in both proofs.
In general metrics we will account separately for the region of
one fixed center in Lemma~\ref{lem:metric-cut}. In Euclidean
space we will use the balance equations below directly.

We want to count clients that the centers of a collection
already reach through their regions. Associate each local client
with its owner and every other client with its type. In particular,
a local client is associated with its owner even if another
region gives it its type. For $H\in\resolved\cup\{\bot\}$ put
$d_{iH}=|(C_i\setminus C_i^\circ)\cap T_H|$. For
$H\in\resolved$ the number of clients associated with $H$ is
\[
 D_H=|C_H^\circ|+\sum_i d_{iH}.
\]
Let $\stock{A}$ denote the set of clients associated with labels
in $A\subseteq\resolved$, and put $\mass{A}=\sum_{H\in A}D_H$.
Thus $|\stock{A}|=\mass{A}$ and
$\stock{A}\subseteq\region{A}$. Clients associated with $\bot$
are never in $\stock{A}$.

For the moment, think of $y_{iH}$ as $d_{iH}$. In the Euclidean
proof we will change these numbers. For a set $A$ of types let
$y_i(A)=\sum_{H\in A}y_{iH}$, and let $\bar A$ be the complement
in $\resolved\cup\{\bot\}$. Write $y_i$ for the sum over all
types. We use nonnegative numbers $y_{iH}$ and nonnegative
loads $\ell_i\le U_{c_i}$ satisfying
\begin{equation}\label{eq:balance}
 \begin{aligned}
 \ell_H+\sum_i y_{iH}&=D_H+y_H &&(H\in\resolved),\\
 \ell_i&=y_i &&(i\notin\resolved),\\
 \sum_i y_{i\bot}&=\sum_i d_{i\bot}.&
 \end{aligned}
\end{equation}
Indeed, $\ell_i=N_i$ and $y_{iH}=d_{iH}$ satisfy the equalities.
We call them the \emph{balance equations}. Summing over the
labels cancels all terms $y_{iH}$ with $H\in\resolved$. The
last equation then gives
$\sum_i\ell_i=\sum_{H\in\resolved}D_H+\sum_i d_{i\bot}=|\clients|$.
The numbers $y_{iH}$ serve only to count clients in the proof.
We allow both the counts and loads to be fractional. In
particular, for $H\in\resolved$, the difference $\ell_H-y_H$
need not be a nonnegative count of local clients.

\subparagraph*{An example.}
Suppose there are two labels with $N_1=6$ and $N_2=4$. Only
label $1$ has a region. It contains all six clients of label
$1$ and three clients of label $2$. Thus $D_1=9$,
$d_{21}=3$ and $d_{2\bot}=1$. If the capacities permit, we
can change the loads to $\ell_1=7$ and $\ell_2=3$. Simply
decrease $y_{21}$ from three to two, leaving all other counts
unchanged. The first equation now reads $7+2=9$. The two
centers together still have to reach just one client outside
$Y_1$. For the collection consisting of center $2$ alone,
however, we must show that it reaches three clients.

\subparagraph*{Counting for one collection.}
Suppose that for each center we have chosen a set
$B_i\subseteq\Ball{c_i}{b_i}$ of clients. This may be the whole
ball at a smaller radius or just a subset. Let $X=\bigcup_i B_i$.
Fix an order $\prec$ of the labels. For a collection $S$ of labels put
\[
 A=S\cap\resolved,\qquad V=\bigcup_{i\in S}\Ball{c_i}{b_i},
 \qquad E_i=B_i\setminus\left(\region{A}\cup
              \bigcup_{\substack{j\in S\\j\prec i}}B_j\right)
            \quad(i\in S).
\]
The sets $E_i$ are disjoint and lie outside $\region{A}$.
Since $Y_H\subseteq\Ball{c_H}{b_H}$ for $H\in\resolved$, we can
count all of $\stock{A}$ and all the $E_i$ in $V$. Put
$Z=V\setminus\bigl(\stock{A}\cup\bigcup_{i\in S}E_i\bigr)$
and $z=|Z|$. Thus
\begin{equation}\label{eq:extra-clients}
 |V|=\mass{A}+\sum_{i\in S}|E_i|+z .
\end{equation}

\begin{lemma}\label{lem:hallcount}
Use the order of regions in Lemma~\ref{lem:order} and assume
the balance equations~\eqref{eq:balance}. For every $S$,
\begin{equation}\label{eq:incoming}
 \left|(\region{A}\setminus\types{A})\ \cup\
         \bigl(V\setminus(X\cup\types{A})\bigr)\right|\le (k+1)z .
\end{equation}
If for every $S$ and every $i\in S$ we have
\begin{equation}\label{eq:one-label}
             y_i(\bar A)\le |E_i|+z/k,
\end{equation}
then the chosen centers and budgets admit an assignment.
\end{lemma}

\begin{proof}
A client counted on the left of~\eqref{eq:incoming} belongs to
none of the $E_i$. If it belongs to $\stock{A}$, it must be in
$\core{A}\setminus\types{A}$. All other such clients are in $Z$.
For $J\in A$ every client in $Y_J\cap\core{\resolved\setminus A}$
belongs to $Z$, since it is associated with its owner outside $A$
and lies in $\region{A}$. By~\eqref{eq:order}, at most $|A|z$
clients lie in $\core{A}\setminus\types{A}$. This proves the
first assertion.

Next, sum~\eqref{eq:balance} over the labels of $S$ and cancel
the terms with both indices in $S$. We obtain
\begin{equation}\label{eq:cutbalance}
 \sum_{i\in S}\ell_i
  =\mass{A}+\sum_{i\in S}y_i(\bar A)-\sum_{i\notin S}y_i(A)
  \le \mass{A}+\sum_{i\in S}y_i(\bar A).
\end{equation}
By~\eqref{eq:one-label} the last sum is at most
$\sum_{i\in S}|E_i|+|S|z/k$. Since $|S|\le k$,
\eqref{eq:extra-clients} gives~\eqref{eq:hall}.
\end{proof}

We will use~\eqref{eq:incoming} as follows. If the collection
reaches many clients outside $X$ of a type outside $A$, then
$z$ must be large. This is useful because we may use the same
$z$ in~\eqref{eq:one-label} for every label.

\subsection{Finding an anchor or a list of candidates}\label{sec:lists}

In both algorithms we have groups of at most $n$ candidate
facilities. Each candidate $f$ has a score and marks a set
$\markset(f)$ of objects from a universe of size at most $n$.
The objects may be clients or facility identifiers. Our goal
is a list whose scores are high and on which no object occurs
too often. An object marked by an unknown optimal facility
will give another way to continue the search.

\subparagraph*{Hitting a family of sets.}
Think of each object as covering the members of the family that
contain it. We use the greedy set cover rule~\cite{Johnson74}.
Give the objects nonnegative weights of positive sum. Suppose
each of at most $n$ sets has at least a $1/d_0$ fraction of
the total weight, where $d_0\ge1$. While $b$ sets remain unhit,
choose an object in as many of them as possible. The weighted
average number of sets containing an object is at least $b/d_0$.
Our choice therefore hits at least this many. The number left
after $j$ choices is at most $n(1-1/d_0)^j\le ne^{-j/d_0}$.
Thus a greedy hitting set has size $O(d_0\log n)$.

Br\"onnimann and Goodrich~\cite{BronnimannG95} double the weights
of the objects in a set missed by a proposed hitting set. We use
the same weight update for a different purpose. Each time we add
a candidate to the list, we double the weights of the objects it
marks. Bounding the total weight then bounds the number of times
any one object can be marked.

\begin{lemma}\label{lem:lists}
Let $M$ be a positive integer and put $a=2M\lceil\log_2(2n)\rceil$.
In time polynomial in $n$ and $M$, given the scores and marked
sets, we can construct a list of at most $a$ entries and a set
of $O(M\log n)$ objects with the following property. For every
candidate $f$, either one of the objects is marked by $f$, or
the list has length $a$ and every entry has score at least that
of $f$. On every list of length $a$ we have
\begin{equation}\label{eq:frequency}
 \bigl|\{j\in[a]: x\in\markset(f_j)\}\bigr|\le a/M
                  \qquad\text{for every object }x .
\end{equation}
\end{lemma}
\begin{proof}
Start with an empty list and unit weights. Write $w$ for the
sum of the current weights. Among candidates for which the weight
of $\markset(f)$ is at most $w/(4M)$, choose one of maximum score.
Append it and double the weights of the objects it marks.
Candidates remain available after selection. Stop when we have
$a$ entries or no candidate satisfies the weight bound.

Call a list of length $a$ \emph{complete}. For a complete list
let $\tau$ be its minimum score. Just before a selection of score
$\tau$, every candidate of larger score marked a set of weight
greater than $w/(4M)$. Compute a greedy hitting set for all these
sets. If the list is incomplete, use all candidates and the
weights when the procedure stopped. In this case every
candidate exceeds the weight bound. The preceding argument with
$d_0=4M$ gives the size bound in both cases. This proves the
assertion about scores, even when some scores are negative.

Put $l=\lceil\log_2(2n)\rceil$. The final weight is at most
$n(1+1/(4M))^a\le ne^{l/2}<2^{2l}$. An object marked $s$ times
has weight $2^s$, so $s<2l=a/M$. The weights have $O(\log n)$
bits. Scanning the candidates at each step suffices.
\end{proof}

We use the same procedure with different scores. Each
application specifies which clients a candidate marks, what
score it has, and which clients to retain with each entry.
All retained clients will be marked, so~\eqref{eq:frequency}
also applies to occurrences in the retained sets.
\FloatBarrier

\section{The algorithm for general metrics}\label{sec:metric-upper}

In this section and the next we prove Theorem~\ref{thm:metric-upper}.
We are given clients, candidate facilities with hard capacities and
a budget of $k$ facilities. We want to minimize the sum of their radii.
We use the notation of Section~\ref{sec:common}.

Suppose that we knew a center of largest radius $R$ in an optimum
solution. We could serve its clients at radius $R$, saving $2R$
over tripling every radius. The difficulty is that another center
may count some of the same clients. We shall give that center a
second choice, one that gives preference to clients outside the
known region. We may lose a few places at several centers by
doing so. We show that one center can take all the lost places,
and that we can pay for the necessary increases in radius while
keeping a saving of at least $R$ before rounding.

\subsection{Radii and anchors}\label{sec:rounding}

As in Inamdar and Varadarajan~\cite{InamdarV20} and Bandyapadhyay
et al.~\cite{BandyapadhyayLS23}, we first guess rounded values
of the optimal radii. Here we also fix a center of largest radius.
We choose the grid fine enough to keep part of the saving at
this center.

Use the feasibility test of Section~\ref{sec:common}. Try each
facility that can serve all the clients on its own. This takes
care of $k=1$ and $m=1$. For $k\ge2$ we also try each
$2\le m\le\min\{k,|\clients|,|\fac|\}$. Number
the optimal clusters so that $R=r_1^*\ge r_2^*\ge\cdots\ge r_m^*$.
Write $F=1$ for the label we fix. Guess $o_F$ and guess $R$ among
the distances from $o_F$ to the clients. Keep $o_F$ throughout the
branch. Put $g=6k^2$ and guess a nonincreasing vector of radii $r_i$
from $\{jR/g:j=0,\ldots,g\}$, with $r_F=R$. On the branch that
rounds each $r_i^*$ up to the first grid value at least $r_i^*$,
\begin{equation}\label{eq:rounded-cost}
  3\left(\sum_{i=1}^m r_i-\OPT\right)
       \le 3mR/g\le R/(2k).
\end{equation}
When $R=0$, the grid consists of zero and the same inequality holds.
We will try the following radius budgets independently at the labels,
\begin{equation}\label{eq:budgets}
              b_i=r_i+2s_i,\qquad s_i\in\{0,r_1,\ldots,r_m\}.
\end{equation}
For example, $s_i=r_i$ triples the radius. If $\Ball{f}{r_i}$
meets $C_H$, taking $s_i=r_H$ allows $f$ to reach all of $C_H$.

\subparagraph*{What the search remembers.}\label{sec:metric-preparation}
The region of $F$ is $Y_F=\Ball{o_F}{R}$. For any other label $H$,
it suffices to find a client $p_H$ with $d(p_H,o_H)\le r_H$.
Call $p_H$ an \emph{anchor} and take $Y_H=\Ball{p_H}{2r_H}$. Then
$C_H\subseteq Y_H$, and every facility within distance $r_H$ of
$p_H$ reaches $Y_H$ at radius $3r_H$. We can choose the facility
later. The anchor need not belong to $C_H$.

Let $\resolved$ consist of $F$ and the labels for which we have
found anchors, and put $\unresolved=[m]\setminus\resolved$.
The search never changes an anchor. It adds regions in batches
and updates the types only at the end of a batch. The first batch
starts with $F$. Each later batch starts with one anchor found
by the search in Section~\ref{sec:branches}.

\subsection{Adding regions in batches}\label{sec:metric-types}

For $A\subseteq[m]$ write $C(A)=\bigcup_{i\in A}C_i$. Recall
that $\region{A}$ and $\types{A}$ denote the unions of the regions
and types, respectively, for $A\subseteq\resolved$. For every such $A$ we
want to bound the number of clients in $C(A)$ whose type lies
outside $A$. Lemma~\ref{lem:order} gives such a bound if we
order all the regions afresh. Doing this
after each addition could give $\prod_{j=1}^k j!$ sequences of
orders. It could also make an old type grow. We will need the
fact that every old type can only shrink.

\subparagraph*{When do we end a batch?}
Put two clients in the same \emph{membership class} if they
lie in exactly the same current regions. Include the class of
clients outside all regions if it is nonempty. In the proof we
end a batch when every nonempty class $D$ satisfies
$|D\cap C(\unresolved)|\le |D|/(2k)$. The same inequality then
holds for any union of classes. This is why we consider the
full set of regions containing a client. A single type may
contain clients belonging to different sets of regions.

The algorithm cannot test the condition. It tries ending the
batch now and also tries extending it. For each nonempty class
$D$ and every $i\in\unresolved$, construct a greedy hitting set
for the family
\[
 \bigl\{D\cap\Ball{f}{r_i}: f\in\fac,\quad
             |D\cap\Ball{f}{r_i}|\ge |D|/(2k^2)\bigr\}.
\]
With unit weights on $D$, Section~\ref{sec:lists} gives a
hitting set of size $O(k^2\log n)$. Try each of its clients
as $p_i$, add $Y_i$, recompute the classes and repeat. We make
no list requests or type guesses during these extensions.
If a class $D$ violates the condition, one of the at most $k$
unresolved labels owns more than $|D|/(2k^2)$ clients in $D$.
Let $i$ be such a label. Since
$C_i\subseteq\Ball{o_i}{r_i}$, one choice gives a correct anchor.
Every extension adds a label, so we can always reach the end of
a batch satisfying the condition. With correct anchors the
class outside all regions must then be empty, since all its
clients would have unresolved owners. We keep the type $\bot$
in the algorithm to handle arbitrary guesses.

\subparagraph*{Updating the types.}
Let $\mathcal O$ be the labels from earlier batches and
$\mathcal N$ the labels added in this batch. Thus
$\resolved=\mathcal O\cup\mathcal N$. Before the first batch all
clients have type $\bot$. Guess an order of $\mathcal N$. Give
each client in $\region{\mathcal N}$ provisionally to the first
new region containing it. Let $W_j$ be the set given to
$j\in\mathcal N$, and put $W(D)=\bigcup_{j\in D}W_j$ for
$D\subseteq\mathcal N$.

For each $j\in\mathcal N$ guess a subset $P_j\subseteq\mathcal O$.
A client in $W_j$ keeps its old type if it belongs to a region
in $P_j$. All other clients in $W_j$ get type $j$. In symbols,
\[
 T'_j=W_j\setminus\region{P_j}\quad(j\in\mathcal N),\qquad
 T'_H=T_H\setminus\bigcup_{j\in\mathcal N}T'_j
                           \quad(H\in\mathcal O\cup\{\bot\}).
\]
A client left in $W_j\cap\region{P_j}$ already had a type other
than $\bot$, possibly one outside $P_j$. Thus the new types
partition the clients, $T'_H\subseteq Y_H$ for each resolved
$H$, and the old types only shrink. Each type is a union of
current membership classes. This holds initially, and adding
regions only refines the classes. Two clients in the same new
class had the same old type and receive the same new type.

\subparagraph*{Which guesses do we use in the proof?}
Within $\mathcal N$ take the order from Lemma~\ref{lem:order}.
For each $j\in\mathcal N$ choose $P_j$ to minimize, over all
$P\subseteq\mathcal O$, the function
\begin{equation}\label{eq:transfer-rule}
 f_j(P)=|C(\mathcal N)\cap W_j\cap\region{P}|
                  +|C(\mathcal O\setminus P)\cap W_j| .
\end{equation}
The first term counts clients of new owners that keep their
old types. The second counts all clients of $W_j$ whose
original owner is in $\mathcal O\setminus P$. This includes
a client of such an owner even when another region in $P$
lets it keep its type. Counting by owner lets us compare
$P_j$ with the sets obtained by adding or removing old labels.

Call a state at the end of a batch \emph{consistent} if the
initial guesses agree with the fixed optimum and its upward
rounding, all anchors satisfy their distance conditions, and
at the end of every batch so far the membership classes satisfy
the required inequality and the types follow the rule above.
The algorithm tries all orders and subsets. It never has to
recognize a consistent state.

\begin{lemma}\label{lem:incremental}
In a consistent state, for every $S\subseteq\resolved$ we have
\[
 |C(S)\setminus\types{S}|
       \le 2|\resolved|\,|C(\resolved\setminus S)\cap\region{S}| .
\]
\end{lemma}
\begin{proof}
We induct on the number of batches. In the first batch the
provisional types are final. Lemma~\ref{lem:order} suffices,
since it counts each client on the right at most $|S|$ times.

Now let $s=|\mathcal O|\ge1$ and $b=|\mathcal N|\ge1$. Fix
$S=A\cup D$, where $A\subseteq\mathcal O$ and
$D\subseteq\mathcal N$. Use $T$ for the old types and $T'$ for
the updated types. First count losses within each group of labels.
Put
\[
\begin{aligned}
 w_{\mathrm o}&=|C(A)\setminus\types{A}|,&
 p_{\mathrm o}&=|C(\mathcal O\setminus A)\cap\region{A}|,\\
 w_{\mathrm n}&=|C(D)\setminus W(D)|,&
 p_{\mathrm n}&=|C(\mathcal N\setminus D)\cap\region{D}|.
\end{aligned}
\]
Induction gives $w_{\mathrm o}\le 2s p_{\mathrm o}$, and
Lemma~\ref{lem:order} gives $w_{\mathrm n}\le b p_{\mathrm n}$.

We first show that at most $p_{\mathrm o}$ clients of the new
owners lie in $U=\region{A}\setminus\types{A}$. This set is a
union of classes from the end of the preceding batch. In each
such class there were at least $2k-1$ clients of old owners
for each client of an unresolved owner. The clients of old
owners in $U$ consist of the $w_{\mathrm o}$ lost clients of $A$
and at most $p_{\mathrm o}$ others. As $s\le k-1$, we obtain
\[
 |C(\mathcal N)\cap U|
 \le \frac{w_{\mathrm o}+p_{\mathrm o}}{2k-1}
 \le \frac{2s+1}{2k-1}\,p_{\mathrm o}\le p_{\mathrm o}.
\]

\emph{Clients of $A$.}
Apart from the $w_{\mathrm o}$ old losses, we need only count
clients of $A$ given a new type $j\notin D$. Replacing $P_j$
by $P_j\cup A$ decreases the second term of~\eqref{eq:transfer-rule}
by $|C(A\setminus P_j)\cap W_j|$. By minimality the first
term must increase by at least as much. Hence
\[
\begin{aligned}
 |C(A)\cap T'_j|
 &\le |C(A\setminus P_j)\cap W_j|\\
 &\le |C(\mathcal N)\cap W_j\cap
                     (\region{A}\setminus\region{P_j})| .
\end{aligned}
\]
The first inequality holds because a client whose owner is in
$P_j$ belongs to $\region{P_j}$. Sum over $j\in\mathcal N\setminus D$.
Clients on the right with owner in $D$ are counted in $w_{\mathrm n}$.
The others contribute at most
$p_1=|C(\mathcal N\setminus D)\cap\region{A}|$.
Thus we lose at most $w_{\mathrm o}+w_{\mathrm n}+p_1$ clients of $A$.

\emph{Clients of $D$.}
At most $w_{\mathrm n}$ lie outside $W(D)$. A client in $W_j$ for
$j\in D$ is lost only if it keeps an old type outside $A$.
Inside $\region{A}$ such a client lies in $U$, so there are
at most $p_{\mathrm o}$ of them. Outside $\region{A}$ such a client
lies in $\region{P_j}\setminus\region{A}$. Replace $P_j$ by
$P_j\cap A$ in~\eqref{eq:transfer-rule}. The decrease in the
first term is at most the increase in the second. Since
$\region{P_j\cap A}\subseteq\region{A}$, this gives
\[
\begin{aligned}
 |C(D)\cap W_j\cap(\region{P_j}\setminus\region{A})|
 &\le |C(\mathcal N)\cap W_j\cap
           (\region{P_j}\setminus\region{P_j\cap A})|\\
 &\le |C(P_j\setminus A)\cap W_j| .
\end{aligned}
\]
The sets $W_j$ for $j\in D$ are disjoint and lie in $\region{D}$.
Hence the last terms sum to at most
$p_2=|C(\mathcal O\setminus A)\cap\region{D}|$.
In all we lose at most $w_{\mathrm n}+p_{\mathrm o}+p_2$ clients of $D$.

\Needspace{8\baselineskip}
\emph{Combining the two bounds.}
Put $p=|C(\resolved\setminus S)\cap\region{S}|$.
We have $p_{\mathrm o}+p_{\mathrm n}\le p$ and $p_1+p_2\le p$.
In each sum the two terms count clients of disjoint sets
of owners. A client may occur in both sums. It follows that
\[
\begin{aligned}
 |C(S)\setminus T'(S)|
 &\le w_{\mathrm o}+2w_{\mathrm n}+p_{\mathrm o}+p_1+p_2\\
 &\le (2s+1)p_{\mathrm o}+2b p_{\mathrm n}+p_1+p_2\\
 &\le \bigl(\max\{2s+1,2b\}+1\bigr)p
       \le 2(s+b)p .
\end{aligned}
\]
This proves the induction step.
\end{proof}

\subsection{Which clients should a candidate retain?}\label{sec:metric-lists}

If a collection of centers contains $F$, it reaches all of
$Y_F$. If it omits $F$, the same clients may be useful to
another center. For $H\in\mathcal J=\resolved\cup\{\bot\}$
split the type into two parts
\[
       T_H^+=T_H\cap Y_F,\qquad T_H^-=T_H\setminus Y_F .
\]
Write $\mathcal T$ for the indexed family of parts, including
the empty ones. We call $T_H^-$ an \emph{outside part}. The
type $T_F$ can be smaller than $Y_F$ after a batch update.

In the general-metric proof we use
\begin{equation}\label{eq:metric-parameters}
 \begin{gathered}
 B_*=2^{10k},\qquad c_k=2k+1,\qquad K=B_*^{30},\\
              L=K^2,\qquad M=kL^2,\qquad \xi=1/L .
 \end{gathered}
\end{equation}
The first constant is the ratio of successive count thresholds.
The second bounds one plus the coefficient in
Lemma~\ref{lem:incremental}. We use $K$ to decide when to
replace clients, $L$ to cover losses at intersections, and
$M$ for Lemma~\ref{lem:lists}. The large gaps between the
constants simplify the estimates. Each has $O(k)$ bits.

\subparagraph*{Counts for the fixed label.}
Use the interval $[0,0]$ and the intervals
$[B_*^j,\min\{B_*^{j+1}-1,n\}]$ for $j\ge0$ with $B_*^j\le n$.
For each $H\in\mathcal J$ guess the interval containing
$|C_F\cap T_H|$ and let $a_H$ be its upper endpoint. Thus
\begin{equation}\label{eq:fixed-caps}
       |C_F\cap T_H|\le a_H\le B_*|C_F\cap T_H|
\end{equation}
on the correct guesses. For a set $Q$ of clients put
\begin{equation}\label{eq:phi}
  \Phi(Q)=\sum_{H\in\mathcal J}\min\{a_H,|Q\cap T_H^+|\}.
\end{equation}
We have $|C_F\cap Q|\le\Phi(Q)$ since $C_F\subseteq Y_F$.

\subparagraph*{The guesses for an unresolved label.}
At label $i$ consider a facility $f\ne o_F$ of positive
capacity and a set $B\subseteq\Ball{f}{r_i}$ of clients we
retain for counting. The set $B$ need not contain all the
clients in this ball. Put
\[
 \widehat B=\Ball{f}{3r_i},\qquad G=\widehat B\setminus B,\qquad
 s(f,B)=\min\{U_f,|B|\},\qquad w(f,B)=\Phi(G).
\]
Thus $G$ includes even the clients of $\Ball{f}{r_i}$ that
we leave out of $B$. Call an outside part $T$ \emph{replaceable}
for this pair if, for $q=|B\cap T|$,
\begin{equation}\label{eq:replaceable}
                 Kq\le w(f,B)\qquad\text{and}\qquad
                 Kq\le |G\cap T| .
\end{equation}
The second inequality gives many other clients of $T$ at
radius $3r_i$. The first controls the loss when we reduce
this radius to help another center.

\Needspace{4\baselineskip}
A request specifies the following information.
\begin{enumerate}
\item For each part $T$, give a lower bound $q_i(T)$ on
$|B\cap T|$. This \emph{quota} is zero or a power $B_*^j$
between $1$ and $n$. Require at least one positive quota.
\item Specify the dyadic interval containing $\Phi(B)$.
These intervals are $[0,0]$ and
$[2^j,\min\{2^{j+1}-1,n\}]$ with $j\ge0$, $2^j\le n$.
Let $P_i$ be its upper endpoint.
\item Specify the set $\mathcal D_i'$ of outside parts
that are \emph{not} replaceable, requiring the tests
in~\eqref{eq:replaceable} to give exactly this partition.
\end{enumerate}
Call $B$ a witness at $f$ if it satisfies the request.
For the analysis take the last two guesses from the pair
$(o_i,C_i)$. We will choose the quotas so that $C_i$ itself
is a witness at $o_i$. For any witness $B$ on these guesses,
\begin{equation}\label{eq:two-caps}
      \Phi(B)\le P_i\le 2\Phi(B),\qquad
                         P_i\le2\Phi(C_i).
\end{equation}
Since $\Phi(C_i)\le|C_i\cap Y_F|$, this yields
\begin{equation}\label{eq:transfer-cap}
 |B\cap C_F|\le P_i\le2|C_i\cap Y_F|,\qquad
 |G\cap C_F|\le w(f,B).
\end{equation}
Notice that the factor two comes from guessing one sum
accurately. It does not depend on the coarser intervals
in~\eqref{eq:fixed-caps}.

\subsection{Which quotas suffice?}\label{sec:metric-quotas}

Write $d_i(T)=|C_i\cap T|$. If we rounded every positive
$d_i(T)$ down to a positive quota, we could have too many
sequences of guesses. We show that it suffices to keep a quota
in certain cells of a table. We can then redistribute the counts
in the table while preserving the totals used in the proof.

\subparagraph*{The table of counts.}
Use one column for each part $T\in\mathcal T$. Each unresolved
label $i$ has three rows, one for the inside parts $T_H^+$,
one for the replaceable outside parts and one for the outside
parts in $\mathcal D_i'$. Classify the parts at $(o_i,C_i)$.
Place $d_i(T)$ in the appropriate row of $i$ in column $T$,
and put zero in the other two rows of $i$ in that column.
Let $\mathcal V$ be the set of rows and $d_{uT}$ the entry in
row $u$ and column $T$. There are at most $2k(k+1)<B_*$
positive entries, since each label contributes at most one
per column.

For $J\subseteq\mathcal V$ and $Q\subseteq\mathcal T$, write
$d(J,Q)=\sum_{u\in J,\,T\in Q}d_{uT}$ and take complements in
the corresponding index sets. If the rows in $J$ have more
clients than the columns in $Q$ can accommodate, the difference
must go to columns outside $Q$. This difference is
\[
 \delta(J,Q)=d(J,\mathcal T)-d(\mathcal V,Q)
            =d(J,\overline Q)-d(\overline J,Q).
\]

\subparagraph*{Choosing positive quotas.}
Round each positive entry down to the largest power of $B_*$
at most that entry. Leave zeros unchanged. For each pair
$J,Q$ with $\delta(J,Q)>0$, mark \emph{all} cells of
$J\times\overline Q$ attaining the largest rounded value in
this rectangle. The deficit uses the original counts. Only
the comparison for marking uses rounded counts.

In each marked cell use its rounded value as the quota, and
use zero in every other cell. Write $q_{uT}$ for these quotas
and $q_i(T)$ for the quota in the appropriate row of $i$.
Taking $J$ to consist of one nonempty row and $Q=\varnothing$
shows that the row has a positive quota. Also $q_i(T)\le d_i(T)$,
so $C_i$ is a witness at $o_i$. This rule specifies the guesses
in the proof for \emph{all} unresolved labels at the current
state, even if the search requests a list for just one of them.

\begin{lemma}\label{lem:quotas}
There are nonnegative integers $\widetilde d_i(T)$ preserving
the total of each row and each column of the table. For every
witness $B$ at label $i$ we have
\begin{equation}\label{eq:part-count}
  \widetilde d_i(T)\le 2B_* q_i(T)\le 2B_* |B\cap T|
                                   \qquad(T\in\mathcal T).
\end{equation}
\end{lemma}
\begin{proof}
Make a flow network with a source, the rows, the columns and
a sink. From the source to each row and from each column to
the sink give the arc capacity equal to the corresponding
total in the original table. Give the arc from $u$ to $T$
capacity $2B_*q_{uT}$. We want to saturate all arcs out of the
source.

Consider a cut with rows $J$ and columns $Q$ on the source side.
Its capacity is the sum of the row totals outside $J$, the
column totals in $Q$ and the arc capacities from $J$ to
$\overline Q$. Thus it suffices to show that these last
capacities sum to at least $\delta(J,Q)$.

Suppose $\delta(J,Q)>0$. Let $q$ be the largest rounded value
in $J\times\overline Q$ and $h$ the number of cells attaining
it. We have $q>0$ and $h\ge1$. Each of these $h$ entries was
less than $B_*q$ before rounding. All other entries in the
rectangle are less than $q$, and fewer than
$B_*$ of them are positive. Consequently
\[
 \delta(J,Q)\le d(J,\overline Q)
     < hB_*q+B_*q\le 2hB_*q
     \le \sum_{u\in J,\,T\in\overline Q}2B_*q_{uT}.
\]
The last inequality uses the fact that we marked all $h$ cells.
For a nonpositive deficit the cut inequality holds immediately.

By the max-flow min-cut theorem for directed
networks~\cite{FordF56,Gale57}, there is a flow saturating every
arc out of the source. Since all capacities are
integers, the augmenting path algorithm of Edmonds and
Karp~\cite{EdmondsK72} maintains an integral flow starting from
the zero flow. Thus we may take the maximum flow to be integral.
The row and column totals have the same sum, so the arcs into the sink
are saturated as well. The flow from each row to each column
gives the new counts. A cell outside the appropriate row has
zero capacity. Reading the flow in the appropriate row gives
$\widetilde d_i(T)$ and proves the first inequality
in~\eqref{eq:part-count}. The second follows from the definition
of a witness.
\end{proof}

We use the modified counts only in the proof of the Hall
inequalities. For example, the total inside $Y_F$ at each
label is preserved, even though the count of a particular
inside part may change. The algorithm guesses the quotas and
never needs to construct the table of the optimum or its flow.

\subsection{Two scores for an unresolved label}\label{sec:metric-two-lists}

Fix the guesses of a request for $i$. In both lists below,
each candidate facility marks the \emph{entire} ball
$\Ball{f}{r_i}$, independently of its witness. Thus hitting
a mark of $o_i$ gives an anchor even if the witness chosen
by the algorithm at $o_i$ differs from $C_i$.

\subparagraph*{The first list.}
For each $f$ admitting a witness, maximize $s(f,B)$ over
all its witnesses. Apply Lemma~\ref{lem:lists} with this
maximum as score, keeping a maximizing witness with the
entry. If the list is complete, let $m_i$ be its minimum
score. Keep the list and allow the following second requests.

\subparagraph*{The second lists.}
Use $[0,0]$ and the nonempty sets of integers $z\in[1,n]$
satisfying $(1+\xi)^j\le z<(1+\xi)^{j+1}$, for $j\ge0$.
Stop when $(1+\xi)^j>n$. For a guessed interval, including
$[0,0]$, let $u$ be its largest integer. At each $f$ consider
the witnesses of the original request that satisfy
\begin{equation}\label{eq:one-sided}
                         s(f,B)\ge m_i-u .
\end{equation}
Among those witnesses maximize $\sum_{T\in\mathcal D_i'}|B\cap T|$.
Apply Lemma~\ref{lem:lists} with this score to the facilities
admitting such a witness. Again keep a maximizing witness with
each entry. If $\mathcal D_i'$ is empty the score is zero.

Suppose that $m_i\ge N_i$. We will use the interval containing
$\sigma_i=m_i-N_i$. Its upper endpoint satisfies
$\sigma_i\le u\le(1+\xi)\sigma_i$, so the original witness
$C_i$ at $o_i$ passes~\eqref{eq:one-sided}. This explains
why we impose the lower bound on the score of the very
witness used for the second list. Maximizing the two scores
independently could give two different witnesses.

\subparagraph*{Finding a witness in polynomial time.}
Fix $f$ and try each possible integer value $w$ of $\Phi(G)$
from $0$ to $n$. Process the parts one by one. In a part $T$
try each size $b$ from its quota to $|\Ball{f}{r_i}\cap T|$,
retaining the first $b$ clients in input order. Then
$|G\cap T|=|\widehat B\cap T|-b$. For an outside part,
check~\eqref{eq:replaceable} using $w$ and reject a choice
inconsistent with $\mathcal D_i'$. Keep the attainable
quadruples of partial sums for $|B|$, the second score,
$\Phi(B)$ and $\Phi(G)$. Start with four zeros. At each part
add its four contributions to every attainable quadruple.
They depend only on $b$ and the part, so by induction the
table contains precisely all feasible partial sums for the
tests made so far. Each coordinate is at most $n$. At the
end check the guessed dyadic interval, equality $\Phi(G)=w$
and, for the second list,~\eqref{eq:one-sided}. Maximize the
required score over all surviving tuples and recover a witness
by backtracking. This takes polynomial time per facility,
including the loop over $w$. This loop gives no recursive calls.

\subsection{A search step}\label{sec:branches}

At the end of a batch, guess the intervals for the $a_H$.
For each old type the interval level may stay the same or
decrease, since the type can only shrink. The requests at an
unresolved label can now be made without knowing the guesses
at the other unresolved labels. Let $\mathcal B_i$ denote the
entries of all complete lists that can be requested for $i$,
each with its facility and witness. In intersections we identify
an entry with its retained set. Write
$\mathcal B=\bigcup_{i\in\unresolved}\mathcal B_i$.

We describe two choices. The first starts a new batch and needs
lists for at most two unresolved labels. The second tries to
complete the solution. We construct only the lists needed for
the current choice. As we guess the vectors of quotas one at a
time, we keep the sequence of vectors on the current path and
apply the test of Section~\ref{sec:metric-encoding} after each
guess. Each branch keeps only its own requests. We show
there that the test preserves a successful path.

\subparagraph*{1. Find an anchor.}
For any request at $i$, try every client of its hitting set as
$p_i$ to start a new batch. This includes requests with incomplete
lists.
We also try to find anchors in nonempty sets
\begin{equation}\label{eq:witness-sets}
 S=B\cap D,\quad B\in\mathcal B,\quad
 D\in\mathcal B\cup\{Y_J:J\in\resolved\}
                 \cup\{T_H^-:H\in\mathcal J\}.
\end{equation}
Taking $D=B$ includes $B$ itself. We include the outside parts
separately because an owner of many clients in $B\cap Y_J$
may own none of the clients in $B\cap T_J^-$.

For each such $S$ and each $H\in\unresolved$, find a greedy
hitting set for
\[
 \mathcal A_H(S)=\{S\cap\Ball{f}{r_H}: f\in\fac,\
                               |S\cap\Ball{f}{r_H}|\ge |S|/k\}.
\]
Give weight one to the clients of $S$ and zero to the others.
Section~\ref{sec:lists} gives a hitting set of size $O(k\log n)$.
Try each of its clients as $p_H$ and recurse. If $|C_H\cap S|\ge
|S|/k$, the family contains $S\cap\Ball{o_H}{r_H}$, giving a
correct anchor for $H$. For each proposed anchor, keep the old
anchors and start the next batch with this one. Extend the
batch and update the types as in Section~\ref{sec:metric-types}
before making further list requests. A request for a second
list includes the first list with the same quotas. Thus a call
using one hitting set or one intersection needs at most two
vectors of quotas.

\subparagraph*{2. Complete the solution.}
Keep $c_F=o_F$. For each $i\in\unresolved$ try an entry of
$\mathcal B_i$, with facility $c_i=f_i$ and retained set $B_i$.
Put $X=\bigcup_{i\in\unresolved}B_i$. Try all budgets
in~\eqref{eq:budgets}, requiring $b_H\ge3r_H$ for every
$H\in\resolved\setminus\{F\}$.

For each $H\in\resolved\setminus\{F\}$ guess a set
$\mathcal D_H\subseteq\unresolved$ of labels that $H$ must help.
A facility $f$ is eligible for $H$ if $d(f,p_H)\le r_H$ and
\begin{equation}\label{eq:help}
  |(\Ball{f}{b_H}\setminus X)\cap T|\ge L|B_i\cap T|
       \qquad (i\in\mathcal D_H,\ T\in\mathcal T).
\end{equation}
The counts are tested separately for each $i$. With
$\mathcal D_H=\varnothing$ only the anchor condition matters.
Keep the $k$ eligible facilities of largest capacity, or all of
them if there are fewer. Try one retained facility per such $H$.
Skip a trial if any required choice is missing or two facilities
have the same identifier. Empty index sets give empty tuples.
Test the remaining trials by matching as in Section~\ref{sec:hall-test}.

For each initial guess start the first batch with $F$.
Among all successful trials, including the one-facility trials,
return an assignment of minimum actual cost.

\smallskip
\noindent\begin{minipage}{\linewidth}
\small\hrule\smallskip
\textsc{Search} \emph{(old types, anchors, new batch and previous requests)}\par
\smallskip
\begin{tabularx}{\linewidth}{@{}r@{\hspace{.65em}}X@{}}
1 & Try ending the batch or adding an anchor from a membership class
as in Section~\ref{sec:metric-types}. After an addition repeat
this step.\\
2 & At the end of the batch guess its order and the subsets $P_j$.
Update the types and guess the intervals for the $a_H$.\\
3 & To continue, use a hitting set from a request or
from~\eqref{eq:witness-sets}. Start a new batch with the
resulting anchor and recurse.\\
4 & To finish, try one entry per unresolved label, the budgets
and the sets of labels to help. Complete the tuple with eligible
facilities and test it by matching.\\
\end{tabularx}
\smallskip\hrule
\end{minipage}

\section{Why the search succeeds}\label{sec:analysis}

Fix a consistent state. Use the correct intervals for the $a_H$,
the quotas of Section~\ref{sec:metric-quotas} and the remaining
guesses at $(o_i,C_i)$. When we use a second list we take the
interval of $\sigma_i=m_i-N_i$ once $m_i\ge N_i$ is known.
Consider only these requests and their entries in Choice~1.
If one of the resulting calls finds a correct anchor, use it
to start the next batch. Section~\ref{sec:metric-types} shows
how to reach another consistent state. Otherwise we show that
Choice~2 succeeds with the same requests. For now we ignore the
test on the sequence of quota vectors. In
Section~\ref{sec:metric-encoding} we prove that every sequence
used by this argument passes the test.

\subsection{Which lists do we use?}\label{sec:finish-state}

At every unresolved label $i$, $C_i$ is a witness at $o_i$
for the first list. Its full marked ball misses the hitting set,
since a common client would give a consistent anchor. Hence
Lemma~\ref{lem:lists} gives a complete list and $m_i\ge N_i$.
The original witness also passes~\eqref{eq:one-sided} for the
indicated interval. The same argument gives a complete second
list of score at least that of this witness.

We also know the following about every nonempty intersection
$S$ in~\eqref{eq:witness-sets} for these requests. Some owner
has at least $|S|/k$ clients in $S$. An unresolved owner of that many clients would
give a consistent call, so
\begin{equation}\label{eq:anchored-owner}
       \max_{H\in\resolved}|S\cap C_H|\ge |S|/k .
\end{equation}

Let $\sigma_i=m_i-N_i$. We first set aside the labels for which
the first list has enough spare places to pay for all overlaps
that we will charge to $F$. More precisely, put
\[
        \mathcal L=\{i\in\unresolved:\sigma_i\ge k^2P_i\},
        \qquad \unresolved_0=\unresolved\setminus\mathcal L .
\]
For each $i\in\mathcal L$ use the first list. In particular,
if $P_i=0$ we will never decrease the load of $i$. If any
$\sigma_i$ in $\unresolved_0$ is positive, choose a label $p$
maximizing $\sigma_i$ over $\unresolved_0$ and use its first list.
Call $p$ the \emph{receiver}. Otherwise there is no receiver.
Write $\mathcal S$ for the remaining labels of $\unresolved_0$.
At every $i\in\mathcal S$ use the second list for the interval
containing $\sigma_i$. By~\eqref{eq:one-sided}, $o_i$ is eligible.

We choose the lists before choosing the entries. For an
entry of the chosen list at $i$, let $f_i$ be its facility,
$B_i$ its retained set and $s_i'=s(f_i,B_i)$. The set of outside
parts $\mathcal D_i'$ is the same for the original witness
$C_i$ and the selected witness $B_i$. At $i\in\mathcal S$,
the score of $C_i$ is exactly the sum of the demands in
these parts. The second score and~\eqref{eq:one-sided} give
\begin{equation}\label{eq:second-list}
  \sum_{T\in\mathcal D_i'} |B_i\cap T|
       \ge \sum_{T\in\mathcal D_i'}d_i(T),
  \qquad s_i'\ge N_i-\xi\sigma_i \qquad(i\in\mathcal S).
\end{equation}
At every other unresolved label, $s_i'\ge N_i+\sigma_i$.

\subparagraph*{Why limit the decrease in a load?}
Suppose two groups of centers serve two distant regions.
Decreasing a load in one group and increasing a load in the
other by one preserves the total. It may still leave the second
group one client short. Here we allow a decrease at $i$ only
to the extent that $F$ already reaches clients of $C_i$.
The next lemma records both this restriction and the capacity
available at the receiver.

\begin{lemma}\label{lem:metric-loads}
For any entries of the chosen lists we can choose integral loads
$\ell_i$ summing to $|\clients|$. They equal $N_i$ for
$i\in\resolved\cup\mathcal L$ and satisfy $0\le\ell_i\le s_i'$
for $i\in\unresolved$. Put $\Delta_i=\ell_i-N_i$. Then
\begin{equation}\label{eq:donor-bound}
        0\le-\Delta_i\le \xi\sigma_i,\qquad
        -\Delta_i\le |C_i\cap Y_F| \qquad (i\in\mathcal S).
\end{equation}
Only the receiver can have a positive change. If it exists, then
\begin{equation}\label{eq:receiver-bound}
       0\le\Delta_p\le k\xi\sigma_p,\qquad
       0<\sigma_p< k^2P_p,\qquad B_p\cap Y_F\ne\varnothing .
\end{equation}
\end{lemma}
\begin{proof}
For $i\in\mathcal S$ set $\ell_i=\min\{N_i,s_i'\}$.
By~\eqref{eq:second-list} the decrease is at most $\xi\sigma_i$.
Since $i\notin\mathcal L$, we have
\[
  \xi\sigma_i<\xi k^2P_i
       \le 2\xi k^2|C_i\cap Y_F|\le |C_i\cap Y_F|
\]
by~\eqref{eq:transfer-cap} and~\eqref{eq:metric-parameters}.
If there is no receiver, all these decreases are zero. Otherwise
increase $N_p$ by their sum. This sum is at most
$\sum_{i\in\mathcal S}\xi\sigma_i\le k\xi\sigma_p\le\sigma_p$,
and the first list gives $s_p'\ge N_p+\sigma_p$. Leave all other
loads unchanged. This proves the assertions about the loads.

Finally, $0<\sigma_p<k^2P_p$ implies $P_p>0$. Since
$P_p\le2\Phi(B_p)$ by~\eqref{eq:two-caps}, the retained
set $B_p$ meets $Y_F$.
\end{proof}

\subsection{Choosing the entries together}\label{sec:metric-reserves}

We choose the entries so that their union contains only a small
fraction of the clients in each of several sets. In particular,
if a set contains all of $B_i\cap T$, we want many more clients
of that set outside the union. Put
\[
 X=\bigcup_{i\in\unresolved}B_i,\qquad
 X_{-i}=\bigcup_{j\in\unresolved\setminus\{i\}}B_j,\qquad
 \widehat B_i=\Ball{f_i}{3r_i},\qquad G_i=\widehat B_i\setminus B_i .
\]

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:main-balls}
We can choose one entry per list selected in
Section~\ref{sec:finish-state} so that the facilities $f_i$ are
distinct and avoid every $o_H$ with $H\in\resolved$. Moreover,
\begin{equation}\label{eq:sparse}
                  L|S\cap X'|\le |S\setminus X'|
\end{equation}
holds for all the following choices, with $T\in\mathcal T$,
$H\in[m]$, $J\in\resolved$ and $i\in\unresolved$.
\begin{itemize}
\item For $X'=X$, use $S=C_H\cap T$, $C_H\cap Y_J$,
      $Y_J\cap T$ or $\Ball{o_J}{r_J+2r_i}\cap T$.
\item For $X'=X_{-i}$, use $S=C_H\cap B_i$, $C_H\cap G_i$,
      $B_i\cap T$ or $G_i\cap T$.
\end{itemize}
\end{lemma}
\begin{proof}
Choose a position independently and uniformly from each selected
list. We use this experiment only to average over tuples that
the algorithm tries. Since every retained client is marked
in the full ball, a fixed client belongs to any one $B_i$
with probability at most $1/M$ by~\eqref{eq:frequency}.
For each fixed nonempty $S$ in the first group, averaging over
its clients gives $\E[|S\cap X|/|S|]\le k/M$. For a set in the
second group, first fix the entry at $i$. The set is now fixed
and the other choices are still independent and uniform. This
gives the same estimate with $X_{-i}$. Use a fraction of zero
for an empty set.

Within a list a fixed facility always marks the same nonempty
set, so the probability that it is chosen is at most $1/M$.
This bounds the probability of choosing any specified $o_H$.
For two lists, condition on the entry of the first to get the
same bound on a coincidence.

There are at most $2(k+1)$ parts. The two groups together give
fewer than $50k^3$ fractions, and there are at most $k^2$
possible coincidences. The expected sum of the fractions and
the number of coincidences is at most
$(50k^4+k^2)/M<1/(L+1)$ by~\eqref{eq:metric-parameters}.
Some tuple has sum below $1/(L+1)$. It has no coincidence and
each fraction is at most $1/(L+1)$, giving~\eqref{eq:sparse}.
\end{proof}

Fix such a tuple and the loads of Lemma~\ref{lem:metric-loads}.
Choice~2 tries this tuple. At each unresolved label set $c_i=f_i$.
Recall that we remove only the retained set $B_i$ from
$\widehat B_i$ to form $G_i$. In particular
$G_i\setminus X_{-i}=\widehat B_i\setminus X$.

\subsection{Which centers can help?}\label{sec:metric-support}

If $x\in B_i\cap C_H$, then $d(f_i,o_H)\le r_i+r_H$.
The triangle inequality gives the two inclusions illustrated
in Figure~\ref{fig:two-ways}.
\begin{equation}\label{eq:reach-owner}
 C_H\subseteq\Ball{f_i}{r_i+2r_H}
 \qquad\text{and}\qquad
 B_i\subseteq\Ball{o_H}{r_H+2r_i}.
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \node[anchor=east,align=right] at (2.85,1.68) {From $f_i$ to any\\client of $C_H$};
  \node[cap vertex,cap blue] (y) at (3.58,1.68) {$f_i$};
  \node[cap vertex,draw=capink] (x) at (6.28,1.68) {$x$};
  \node[cap vertex,cap red] (oh) at (8.98,1.68) {$o_H$};
  \node[cap vertex,draw=capink] (w) at (11.68,1.68) {$w$};
  \draw[cap arrow] (y) -- node[above] {$\le r_i$} (x);
  \draw[cap arrow] (x) -- node[above] {$\le r_H$} (oh);
  \draw[cap arrow] (oh) -- node[above] {$\le r_H$} (w);
  \node[below=1pt of x] {$x\in B_i\cap C_H$};
  \node[below=1pt of w] {$w\in C_H$};
  \node[anchor=east,align=right] at (2.85,-.06) {From $o_H$ to any\\client of $B_i$};
  \node[cap vertex,cap red] (o2) at (3.58,-.06) {$o_H$};
  \node[cap vertex,draw=capink] (x2) at (6.28,-.06) {$x$};
  \node[cap vertex,cap blue] (y2) at (8.98,-.06) {$f_i$};
  \node[cap vertex,draw=capink] (v) at (11.68,-.06) {$v$};
  \draw[cap arrow] (o2) -- node[above] {$\le r_H$} (x2);
  \draw[cap arrow] (x2) -- node[above] {$\le r_i$} (y2);
  \draw[cap arrow] (y2) -- node[above] {$\le r_i$} (v);
  \node[below=1pt of x2] {$x\in B_i\cap C_H$};
  \node[below=1pt of v] {$v\in B_i$};
\end{tikzpicture}
\caption{The same client $x$ gives both inclusions
in~\eqref{eq:reach-owner}. From $f_i$ we can reach every
client of the original cluster $C_H$ at radius $r_i+2r_H$.
From $o_H$ we can reach every client of the retained set $B_i$
at radius $r_H+2r_i$.}
\label{fig:two-ways}
\end{figure}

The second inclusion also holds for $H=F$ if $B_i$ meets
$Y_F$ at a client of any owner. In this case use a client in
$B_i\cap Y_F$ in the path from $o_F$ to $B_i$.

\subparagraph*{Help from an anchored center.}
Suppose $J\in\resolved$, $B_i\cap C_J\ne\varnothing$ and
$b_J\ge r_J+2r_i$. For $J=F$ it is enough that $B_i\cap Y_F$
is nonempty. Since $B_i\subseteq X$, the second inclusion
in~\eqref{eq:reach-owner} and~\eqref{eq:sparse} for
$\Ball{o_J}{r_J+2r_i}\cap T$ give
\begin{equation}\label{eq:outside-original}
   |(\Ball{o_J}{b_J}\setminus X)\cap T|\ge L|B_i\cap T|
                          \qquad (T\in\mathcal T).
\end{equation}
This is precisely the requirement in~\eqref{eq:help} at $o_J$.

\subparagraph*{Help at the chosen facility itself.}
If $b_i=r_i+2R$, the first inclusion in~\eqref{eq:reach-owner}
shows that $f_i$ reaches all of $C_H$ for every owner $H$ meeting
$B_i$, including unresolved owners. By~\eqref{eq:sparse} for
$C_H\cap T$, at least $L|B_i\cap C_H\cap T|$ clients of $C_H\cap T$
remain outside $X$. Summing over these disjoint clusters gives
\begin{equation}\label{eq:self-count}
  |(\Ball{f_i}{b_i}\setminus X)\cap T|\ge L|B_i\cap T|
                            \qquad (T\in\mathcal T).
\end{equation}

\subsection{Choosing the budgets and the anchored facilities}\label{sec:budgets}

Begin with budget $R$ at $F$ and $3r_j$ at every other label $j$.
We first decide how much of the saving $2R$ to spend on the
receiver, if there is one.

\begin{itemize}
\item If $r_p\le R/2$, give $F$ budget $R+2r_p$.
By~\eqref{eq:receiver-bound} the retained set $B_p$ meets $Y_F$,
so~\eqref{eq:outside-original} applies to $J=F$ and $i=p$.
\item If $r_p>R/2$, give $p$ budget $r_p+2R$. Now
\eqref{eq:self-count} applies to $p$.
\end{itemize}
If there is no receiver, make neither change. All remaining
changes will preserve or decrease the sum of the budgets.

\subparagraph*{Choosing one anchored label to help $i$.}
For each $i\in\unresolved$ let
\[
  \anchored_i=\{H\in\resolved:B_i\cap C_H\ne\varnothing\},
  \qquad W_{iH}=(\widehat B_i\setminus X)\cap C_H
                     \quad(H\in\anchored_i).
\]
The set $\anchored_i$ is nonempty by~\eqref{eq:anchored-owner}
applied to $B_i$. The clients in $W_{iH}$ have owner $H$ and
are available at $f_i$ at radius $3r_i$. If we can reach such
a set and its owner is absent from a collection in Hall's
condition, the set will give us additional clients.

With one exception we will choose a helper different from $F$.
For this purpose put
\[
 v_i=\max\bigl(\{0\}\cup
       \{|W_{iH}|:H\in\anchored_i\setminus\{F\}\}\bigr),
 \qquad w_i=w(f_i,B_i)=\Phi(G_i).
\]
By~\eqref{eq:transfer-cap}, $|W_{iF}|\le w_i$ whenever
$F\in\anchored_i$. Make the following choices before considering
any collection of centers.

\begin{itemize}
\item For $i\in\mathcal L$, choose $h_i$ attaining $v_i$
among the labels other than $F$, if there is one. The first
list has already provided $k^2P_i$ spare places for overlaps
charged to $F$.
\item For $i\in\mathcal S$, if $v_i>w_i$, choose $h_i\ne F$
attaining $v_i$. If $v_i\le w_i$, choose no helper and keep
$b_i=3r_i$. In the latter case the center reaches all of $G_i$.
\item If $p$ exists and $r_p\le R/2$, choose $h_p$ maximizing
$|W_{pH}|$ over \emph{all} $H\in\anchored_p$, including $F$ if
it belongs to this set. We have already given $F$ enough budget
to help $p$. If $r_p>R/2$, choose no helper and keep $b_p=r_p+2R$.
\end{itemize}

\subparagraph*{Paying for an increase.}
For every $i$ with a chosen $h_i$, set
\begin{equation}\label{eq:two-budgets}
   e_i=2\max\{0,r_i-r_{h_i}\},\qquad
   b_i=3r_i-e_i=r_i+2\min\{r_i,r_{h_i}\}.
\end{equation}
The center $f_i$ still reaches $W_{i,h_i}$. Indeed, if $e_i=0$
it reaches $\widehat B_i$. Otherwise it reaches all of $C_{h_i}$
by~\eqref{eq:reach-owner}. If $h_i=F$, then $i=p$, $e_i=0$ and
$b_F=R+2r_p$. For each $H\in\resolved\setminus\{F\}$ set
\[
   b_H=3r_H+\max\bigl(\{0\}\cup\{e_i:h_i=H\}\bigr).
\]
Consequently $b_{h_i}\ge r_{h_i}+2r_i$. When several labels
choose $H$, only the largest increase is needed, as illustrated
in Figure~\ref{fig:paired-radii}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=.401cm,y=1cm]
  \node[anchor=east] at (-.8,1.46) {Before};
  \node[anchor=east] at (-.8,0) {After};
  \path[cap blue] (0,1.14) rectangle (6,1.78);
  \path[cap red] (6,1.14) rectangle (18,1.78);
  \path[draw=capink,fill=capink!5,line width=.75pt]
       (18,1.14) rectangle (27,1.78);
  \path[cap blue] (0,-.32) rectangle (10,.32);
  \path[cap red] (10,-.32) rectangle (18,.32);
  \path[draw=capink,fill=capink!5,line width=.75pt]
       (18,-.32) rectangle (25,.32);
  \draw[draw=capgray,dashed] (25,.32)--(27,.32)--(27,-.32)--(25,-.32);
  \node at (3,1.46) {$3r_H=6$};
  \node at (12,1.46) {$3r_i=12$};
  \node at (22.5,1.46) {$3r_j=9$};
  \node at (5,0) {$b_H=10$};
  \node at (14,0) {$b_i=8$};
  \node at (21.5,0) {$b_j=7$};
  \node[font=\footnotesize\bfseries,text=capblue] at (3,2.10) {Anchor $H$};
  \node[font=\footnotesize\bfseries,text=capred] at (12,2.10) {Label $i$};
  \node[font=\footnotesize\bfseries] at (22.5,2.10) {Label $j$};
  \foreach \xx in {6,10,25,27}
     \draw[capgray,dashed] (\xx,1.14)--(\xx,.32);
  \draw[cap arrow] (6,.59)--node[above,inner sep=1pt] {$+4$} (10,.59);
  \draw[cap arrow] (27,.59)--node[above,inner sep=1pt] {$-2$} (25,.59);
\end{tikzpicture}
\caption{Suppose $h_i=h_j=H$, $r_H=2$, $r_i=4$ and $r_j=3$.
 Labels $i$ and $j$ save $4$ and $2$, respectively.
Moving the first boundary to the right by $4$ gives $H$ budget
$10$, enough for both labels. We keep the saving of $2$ at the
right end. The total drops from $27$ to $25$.}
\label{fig:paired-radii}
\end{figure}

Every budget is among the choices in~\eqref{eq:budgets}. Each
decrease pays for at most one increase. Since the receiver, if
present, used only the smaller of $2r_p$ and $2(R-r_p)$ from
our saving of $2R$, we have
\begin{equation}\label{eq:metric-prefix-savings}
  \sum_{i=1}^m b_i\le 3\sum_{i=1}^m r_i-\Gamma,\qquad
  \Gamma=
  \begin{cases}
    2R &\text{if there is no receiver},\\
    2\max\{r_p,R-r_p\} &\text{otherwise}.
  \end{cases}
\end{equation}

\subparagraph*{Choosing the anchored facilities.}
For $H\in\resolved\setminus\{F\}$ let $\mathcal D_H$ consist of all
$i\in\unresolved$ with $H\in\anchored_i$ and $b_H\ge r_H+2r_i$.
For $F$ use the same budget condition and require only that
$B_i$ meet $Y_F$. Thus $i\in\mathcal D_{h_i}$ whenever $h_i$
was chosen. In addition, every $H\in\anchored_i\setminus\{F\}$
with $r_H\ge r_i$ has $i\in\mathcal D_H$.

For $H\ne F$ the search tries this set for $H$. The original
facility $o_H$ is eligible by consistency and
\eqref{eq:outside-original}. Begin with the distinct facilities
$f_i$ for unresolved labels and $o_H$ for resolved labels, as
guaranteed by Lemma~\ref{lem:main-balls}. Process the resolved
labels other than $F$ in turn. Keep $o_H$ if it is on the retained
list for $H$. Otherwise all $k$ retained facilities have capacity
at least $U_{o_H}\ge N_H$, and at most $m-1\le k-1$ of them
are in use. Choose an unused one as $c_H$.

Choice~2 tries the resulting tuple. Each $c_H$ reaches $Y_H$,
since $c_F=o_F$ and the remaining facilities are within $r_H$
of their anchors and have budgets at least $3r_H$. By
\eqref{eq:help} and~\eqref{eq:outside-original}, including at $F$,
\begin{equation}\label{eq:anchor-count}
 |(\Ball{c_H}{b_H}\setminus X)\cap T|\ge L|B_i\cap T|
      \qquad (H\in\resolved,\ i\in\mathcal D_H,\ T\in\mathcal T).
\end{equation}
In particular, an anchored facility need not reach the whole of
$B_i$ to help $i$. Each chosen facility has capacity at least
its load in Lemma~\ref{lem:metric-loads}. It remains to show
that the clients can be assigned with these loads.
\FloatBarrier

\subsection{Counting the clients a collection of centers can reach}
\label{sec:hall-count}\label{sec:metric-assignment}

We use the counting argument of Section~\ref{sec:commonhall} with
one change. If the collection includes $F$, it can count all the
clients in $Y_F$ even when their types belong to other regions.
This is what allows us to decrease several loads and increase one.

Fix a collection $S\subseteq[m]$ and put $A=S\cap\resolved$ and
$I=S\cap\unresolved$. Let $V=\bigcup_{i\in S}\Ball{c_i}{b_i}$.
Recall that $C(J)$ denotes the clients owned by labels in $J$.
Define
\[
 Q_A=
 \begin{cases}
    \types{A}\cup Y_F &\text{if }F\in A,\\
    \types{A} &\text{if }F\notin A,
 \end{cases}
 \qquad
 P'_A=C(A)\cup\bigl(C(\unresolved)\cap Q_A\bigr).
\]
These two sets satisfy $\types{A}\subseteq Q_A\subseteq\region{A}$
and $P'_A\subseteq\region{A}$. Also $Q_A$ is a union of parts of
$\mathcal T$. Order the unresolved labels by nondecreasing $r_i$,
breaking ties by label.

As in Section~\ref{sec:commonhall}, put
\[
 E_i=B_i\setminus\left(\region{A}\cup
                   \bigcup_{\substack{j\in I\\j\prec i}}B_j\right)
          \quad(i\in I),\qquad
 Z=V\setminus\left(P'_A\cup\bigcup_{i\in I}E_i\right),
 \qquad z=|Z|.
\]
The sets $E_i$ are pairwise disjoint and avoid $P'_A$. Hence
$|V|=|P'_A|+\sum_{i\in I}|E_i|+z$.
In particular, when $F\in A$ we have counted every client in
$Y_F$. Those owned by a label of $A$ or by any unresolved label
belong to $P'_A$. The others belong to $Z$, since $Y_F$ is
disjoint from every $E_i$. We keep these last clients in $Z$
to use Lemma~\ref{lem:incremental}.

\subparagraph*{The effect of changing the loads.}
For a union $Q$ of parts write
$\widetilde d_i(Q)=\sum_{T\subseteq Q}\widetilde d_i(T)$
and let $\overline Q=\clients\setminus Q$. Empty parts have
zero count. Lemma~\ref{lem:quotas} gives
\begin{equation}\label{eq:quota-margins}
 \begin{aligned}
 \widetilde d_i(\clients)&=N_i,&
 \widetilde d_i(Y_F)&=|C_i\cap Y_F|,\\
 \sum_{i\in\unresolved}\widetilde d_i(Q)
     &=|C(\unresolved)\cap Q|.&
 \end{aligned}
\end{equation}
The first line uses the row sums and the second uses the
column sums. In particular the last equality is an identity
after summing over \emph{all} unresolved labels.

For $i\in I$ put
\begin{equation}\label{eq:metric-demand}
 t_i(A)=
 \begin{cases}
   \widetilde d_i(\overline{Q_A}) &\text{if }F\in A,\\
   \widetilde d_i(\overline{Q_A})+\Delta_i &\text{if }F\notin A.
 \end{cases}
\end{equation}
In the second case we keep the sign of $\Delta_i$. For example,
if $A$ is empty, then $t_i(A)=\ell_i$. Replacing a negative
change by zero could require the candidate to reach $N_i$ clients
even when its new load is smaller. The quantity $t_i(A)$ may be
negative. We use it only in a sum.

\begin{lemma}\label{lem:metric-cut}
For every $S$ the following two inequalities hold.
\begin{align}
 \sum_{i\in S}\ell_i &\le |P'_A|+\sum_{i\in I}t_i(A),
                                         \label{eq:metric-load-cut}\\
 \left|(\region{A}\setminus Q_A)\cup
          \bigl(V\setminus(X\cup Q_A)\bigr)\right|&\le c_k z .
                                         \label{eq:metric-incoming}
\end{align}
In particular, to prove Hall's condition it suffices to show that
\begin{equation}\label{eq:metric-one}
                     t_i(A)\le |E_i|+z/k\qquad(i\in I).
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:quota-margins}, $|P'_A|$ equals $|C(A)|$ plus
the modified counts in $Q_A$ of all unresolved labels.
Subtract the counts in $Q_A$ of the omitted labels and
use the preserved total $N_i$ at each included label to get
\[
 \sum_{i\in S}\ell_i
   = |P'_A|+\sum_{i\in I}\widetilde d_i(\overline{Q_A})
      +\sum_{i\in I}\Delta_i
      -\sum_{j\in\unresolved\setminus I}\widetilde d_j(Q_A).
\]
If $F\notin A$, drop the last, nonpositive term. If $F\in A$,
use $\sum_{i\in I}\Delta_i=-\sum_{j\in\unresolved\setminus I}\Delta_j$.
Then for each omitted label $j$,
$\widetilde d_j(Q_A)\ge\widetilde d_j(Y_F)=|C_j\cap Y_F|
\ge-\Delta_j$ by Lemma~\ref{lem:metric-loads}. This proves
\eqref{eq:metric-load-cut}, even if $S$ contains the receiver
and omits every label whose load decreased.

For~\eqref{eq:metric-incoming}, no client on the left belongs
to an $E_i$. Such a client is in $Z$ unless it belongs to
$C(A)\setminus Q_A$, a subset of $C(A)\setminus\types{A}$.
Every client in $C(\resolved\setminus A)\cap\region{A}$
belongs to $Z$. Lemma~\ref{lem:incremental} therefore bounds
the exceptional set by $2|\resolved|z\le(c_k-1)z$. This proves
the second inequality. Finally, sum~\eqref{eq:metric-one} over $I$ and
use $|I|\le k$ and the expression for $|V|$.
\end{proof}

We will use two consequences. A client in $V$ whose owner
is in $\resolved\setminus A$ belongs to $Z$ whenever it
lies in $\region{A}$ or outside $X$. Also, if $F\notin A$,
then for every set $Q$ of clients,
\begin{equation}\label{eq:phi-cut}
 \Phi(Q)\le B_*z+|Q\setminus Q_A|,\qquad
 P_i\le 2B_*z+2|B_i\setminus Q_A|.
\end{equation}
Indeed, in~\eqref{eq:phi} the terms with $H\in A$ sum to
at most $\sum_{H\in A}a_H\le B_*|C_F\cap\types{A}|\le B_*z$
by~\eqref{eq:fixed-caps}. The remaining terms count only
clients outside $Q_A=\types{A}$. Apply the first bound to
$B_i$ and use~\eqref{eq:two-caps} for the second.

\subparagraph*{When a center reaches many clients of every part.}
Fix $i\in I$. Suppose $b_i=r_i+2R$ or $i\in\mathcal D_H$
for some $H\in A$. By~\eqref{eq:self-count} or~\eqref{eq:anchor-count},
$|(V\setminus X)\cap T|\ge L|B_i\cap T|$ for every part $T$.
Summing outside $Q_A$ gives $L|B_i\setminus Q_A|\le c_kz$
by~\eqref{eq:metric-incoming}. Thus~\eqref{eq:part-count} yields
\begin{equation}\label{eq:metric-helped}
  \widetilde d_i(\overline{Q_A})\le2B_*|B_i\setminus Q_A|
            \le 2B_* c_k z/L .
\end{equation}
Only when $i=p$ and $F\notin A$ can $t_i(A)$ exceed the
first quantity. Then~\eqref{eq:phi-cut} gives
$P_p\le2B_*z+2c_kz/L\le3B_*z$. Consequently
$\Delta_p\le k\xi\sigma_p\le k^3 P_p/L\le 3k^3 B_*z/L$.
In all cases $t_i(A)\le B_*(2c_k+3k^3)z/L\le z/k$
by~\eqref{eq:metric-parameters}.

\subparagraph*{When we count the retained clients.}
For the remainder of the proof of~\eqref{eq:metric-one} assume
$b_i\ne r_i+2R$ and $i\notin\mathcal D_H$ for all $H\in A$.
Each $H\in\anchored_i\cap A$ other than $F$ has $r_H<r_i$.
Also, if we chose $h_i$, it lies outside $A$. The facility $f_i$
reaches $W_{i,h_i}$ by~\eqref{eq:two-budgets}, so
\begin{equation}\label{eq:chosen-help}
                         |W_{i,h_i}|\le z .
\end{equation}
We first record a bound on a single overlap. The proof will
also apply when the budget at $i$ has been reduced.

\begin{lemma}\label{lem:single-loss}
Let $D$ be $Y_J$ for some $J\in A$ or $B_j$ for some
$j\in I$ with $j\prec i$. If $B_i\cap D\ne\varnothing$, choose
$H\in\resolved$ owning at least $|B_i\cap D|/k$ of its clients.
Such an $H$ exists by~\eqref{eq:anchored-owner} and belongs to
$\anchored_i$. Then
\begin{align}
  (L/k)|B_i\cap Y_J|&\le z
                     &&\text{if }D=Y_J,\ H\notin A,\label{eq:loss-outer}\\
  (L/k)|B_i\cap Y_J|&\le |W_{iH}|
                     &&\text{if }D=Y_J,\ r_H\le r_i,\label{eq:loss-inner}\\
  (L^2/k)|B_i\cap B_j|&\le |W_{iH}|
                     &&\text{if }D=B_j.\label{eq:loss-earlier}
\end{align}
If $H=F$, we also have $|B_i\cap D|\le kP_i$.
\end{lemma}
\begin{proof}
For $D=Y_J$, apply~\eqref{eq:sparse} to $C_H\cap Y_J$ to obtain
\[
 (L/k)|B_i\cap Y_J|\le L|B_i\cap C_H\cap Y_J|
                      \le |(C_H\cap Y_J)\setminus X|.
\]
If $H\notin A$, the last set lies in $Z$. If $r_H\le r_i$,
then $C_H\subseteq\widehat B_i$ by~\eqref{eq:reach-owner},
so the last set lies in $W_{iH}$.

For $D=B_j$, first use~\eqref{eq:sparse} on $C_H\cap B_j$
with $X_{-j}$. Since $B_i\subseteq X_{-j}$,
\[
        (L/k)|B_i\cap B_j|\le |(C_H\cap B_j)\setminus X_{-j}|.
\]
The two retained sets meet and $r_j\le r_i$. Thus
$B_j\subseteq\widehat B_i$ by~\eqref{eq:meeting} applied to the
full balls. The clients on the right lie outside $B_i$ and in
$B_j$, hence in $(C_H\cap G_i)\cap X_{-i}$. Applying
\eqref{eq:sparse} to $C_H\cap G_i$ with $X_{-i}$ bounds their
number by $|W_{iH}|/L$. Finally, if $H=F$, the owner's share is
at most $|B_i\cap C_F|\le P_i$, proving the last assertion.
\end{proof}

\subparagraph*{Labels using the first list.}
If $i\in\mathcal L$, each $H\in\anchored_i\setminus\{F\}$
has $|W_{iH}|\le z$ by the maximizing choice of $h_i$
and~\eqref{eq:chosen-help}. Lemma~\ref{lem:single-loss}
bounds an overlap charged to such an $H$ by $kz/L$.
An overlap charged to $F$ costs at most $kP_i$. There are
at most $|A|+|I|-1\le k$ overlaps. Thus
\[
   |E_i|\ge |B_i|-k^2P_i-k^2z/L\ge N_i-k^2z/L,
\]
since $|B_i|\ge N_i+\sigma_i$ and $\sigma_i\ge k^2P_i$.
This proves~\eqref{eq:metric-one} for these labels.

If $i=p$, we must have $r_p\le R/2$, since otherwise we used
\eqref{eq:self-count}. Moreover, $F\notin A$ because $F$ helps
$p$ when $r_p\le R/2$. We chose $h_p$ over all of $\anchored_p$,
so every $|W_{pH}|\le z$. Now Lemma~\ref{lem:single-loss} gives
$|E_p|\ge |B_p|-k^2z/L$. Since $F\notin A$, we have
$t_p(A)=\ell_p-\widetilde d_p(Q_A)\le\ell_p\le |B_p|$, as required.

\subparagraph*{Second list, with $F$ absent.}
Fix $i\in\mathcal S$ and suppose $F\notin A$. We claim that
$|W_{iH}|\le (B_*+2c_k)z$ for all $H\in\anchored_i$.
If $v_i>w_i$, then $v_i=|W_{i,h_i}|\le z$. This also
bounds $|W_{iF}|$ when defined, since $|W_{iF}|\le w_i<v_i$.
If $v_i\le w_i$, we have $b_i=3r_i$. For every part $T$
outside $Q_A$, apply~\eqref{eq:sparse} to $G_i\cap T$
with $X_{-i}$. Summing these estimates and
using~\eqref{eq:metric-incoming} gives
\begin{equation}\label{eq:outside-extra}
 |G_i\setminus Q_A|
    \le (1+1/L)|V\setminus(X\cup Q_A)|\le 2c_k z .
\end{equation}
Consequently $w_i=\Phi(G_i)\le (B_*+2c_k)z$
by~\eqref{eq:phi-cut}. This proves the claim. Notice that
\eqref{eq:outside-extra} itself holds whenever $b_i=3r_i$,
whether or not $F$ belongs to $A$.

In each region overlap the chosen owner is outside $A$ or
has radius less than $r_i$. By Lemma~\ref{lem:single-loss}
the loss at each overlap is at most $k(B_*+2c_k)z/L$.
Keeping the sign of the load change gives
\[
   t_i(A)\le\ell_i\le |B_i|
       \le |E_i|+k^2(B_*+2c_k)z/L\le |E_i|+z/k .
\]

\subparagraph*{Second list, with $F$ present.}
This is the case for which we chose a second list. Here $Q_A$
contains all of $Y_F$. Thus $t_i(A)$ is the sum of
$\widetilde d_i(T_H^-)$ over $H\notin A$, including $\bot$.
We first account for the replaceable parts. We then use
\eqref{eq:second-list} for the other parts together.

\emph{1. Replaceable parts outside $Q_A$.}
Consider such a part $T$ and put $q=|B_i\cap T|$.
If $v_i>w_i$, then $w_i<v_i\le z$ by~\eqref{eq:chosen-help},
and $Kq\le w_i$. If $v_i\le w_i$, the center keeps radius $3r_i$.
By~\eqref{eq:replaceable} and~\eqref{eq:outside-extra},
$Kq\le |G_i\cap T|\le 2c_k z$.
In both cases $\widetilde d_i(T)\le2B_*q\le4B_*c_kz/K$ by
\eqref{eq:part-count}. There are at most $k+1$ outside parts,
so the sum of these modified counts is at most
$4(k+1)B_*c_kz/K$.
\emph{2. Other parts whose type belongs to $A$.}
The second score counts all parts in $\mathcal D_i'$, including
parts $T=T_H^-$ with $H\in A$. Such a part lies in $Y_H$ and
so contributes nothing to $E_i$. We show that
$q=|B_i\cap T|\le kz/L$.

Suppose $q>0$. Apply~\eqref{eq:anchored-owner} to $B_i\cap T$
to find an owner $J\in\anchored_i$ of at least $q/k$ of its
clients. Since $T$ is disjoint from $Y_F$, we have $J\ne F$.
By~\eqref{eq:sparse} for $C_J\cap T$,
\[
                    (L/k)q\le |(C_J\cap T)\setminus X| .
\]
If $J\notin A$, the last set lies in $Z$ since $T\subseteq Y_H$.
Otherwise $r_J<r_i$, so the set is contained in both $W_{iJ}$
and $G_i\cap T$. When $v_i>w_i$, $|W_{iJ}|\le v_i\le z$.
When $v_i\le w_i$, we would have
\[
                 Kq\le (L/k)q\le
                      \min\{w_i,|G_i\cap T|\},
\]
since $L\ge kK$ and $|W_{iJ}|\le v_i$. This would make $T$
replaceable, contrary to $T\in\mathcal D_i'$. Thus $q\le kz/L$
in every possible case. The total loss here is at most $k^2z/L$.

\emph{3. Other parts outside $Q_A$.}
A retained client of such a part can still be lost to a region
in $A$ or to an earlier retained set. For losses to regions,
apply~\eqref{eq:sparse} to $Y_J\cap T$ for each $J\in A$
and sum over the disjoint parts $T$ outside $Q_A$. By
\eqref{eq:metric-incoming} we lose at most
\[
    \frac1L\sum_{J\in A}|Y_J\setminus Q_A|
            \le \frac{kc_k}L z .
\]

If $v_i>w_i$, all $|W_{iH}|\le z$, including $|W_{iF}|$
when defined. Lemma~\ref{lem:single-loss} bounds the loss to
earlier sets by $k^2z/L^2$. Otherwise $b_i=3r_i$. For any
earlier $B_j$ meeting $B_i$ we have $B_j\subseteq\widehat B_i$.
Apply~\eqref{eq:sparse} to $B_j\cap T$ with $X_{-j}$ to get
\[
   L|B_i\cap B_j\cap T|
       \le |(B_j\cap T)\setminus X_{-j}|
       \le |G_i\cap T| .
\]
Summing over the parts outside $Q_A$ and then over the at most
$k$ earlier sets, we lose at most $2kc_kz/L$ by
\eqref{eq:outside-extra}. This last bound suffices in both cases.

The row for $\mathcal D_i'$ has the same sum before and after
Lemma~\ref{lem:quotas}. Hence, by~\eqref{eq:second-list},
\[
 \sum_{T\in\mathcal D_i'}\widetilde d_i(T)
  =\sum_{T\in\mathcal D_i'}d_i(T)
  \le\sum_{T\in\mathcal D_i'}|B_i\cap T|.
\]
In particular the right side bounds the modified counts of
just the parts of $\mathcal D_i'$ outside $Q_A$. After the
losses in steps 2 and 3, each retained client that remains
belongs to $E_i$. Adding the bound from step 1 gives
\[
 t_i(A)\le |E_i|+
      \left(\frac{4(k+1)B_*c_k}{K}
            +\frac{k^2+3kc_k}{L}\right)z
           \le |E_i|+z/k .
\]
For the last inequality use $k\le c_k\le B_*$, $K=B_*^{30}$
and $L=K^2$.

This finishes~\eqref{eq:metric-one} for every $i\in I$.
The choices of facilities, budgets and loads were independent of
$S$. Thus Lemma~\ref{lem:metric-cut} and Hall's theorem give a
feasible assignment. The argument also applies to $z=0$, and
when $I$ is empty the first inequality of the lemma suffices.

\subsection{The approximation guarantee}\label{sec:runtime}

Starting with the correct initial guesses and $F$, we can
finish the first batch in a consistent state. From each such
state either we reach another consistent state with at least
one more anchor or Choice~2 finds a feasible solution within
the budget in~\eqref{eq:metric-prefix-savings}. There are at
most $m-1$ anchor additions, including those within batches.

\subparagraph*{Paying for rounding.}
If there is no receiver, $\Gamma=2R$. Otherwise, all optimal
radii are at most $R$ and the optimal radius of $p$ is at most
$r_p$. Hence $\OPT\le(k-1)R+r_p$. In particular,
\[
 \Gamma-\frac{\OPT}{k}
 \ge 2\max\{r_p,R-r_p\}-\frac{(k-1)R+r_p}{k}
 = |2r_p-R|+\frac{R-r_p}{k}
 \ge \frac{R}{2k}.
\]
The expression before the last inequality is minimized at $r_p=R/2$.
The same lower bound on $\Gamma-\OPT/k$ holds without a receiver,
since $\OPT\le kR$. Using~\eqref{eq:rounded-cost}, we conclude that
the cost is at most
\[
   3\sum_i r_i-\Gamma
       \le 3\OPT+\frac{R}{2k}-\Gamma
       \le (3-1/k)\OPT .
\]
This also covers $R=0$. The one-facility trials cover $m=1$,
and the search returns the least actual cost over all successful
trials.

\subsection{Counting the requests on a search path}\label{sec:metric-encoding}

At the start of a new batch we use at most two vectors of quotas,
one for each list needed to find the first anchor. Extending the
batch uses none. At completion we need one vector for each
unresolved label. A request for a second list reuses the vector
of its first list. Thus at most $3k$ vectors occur along a path.
There are $O(k)$ entries in each vector. We now show why the
number of possible sequences is small.

\subparagraph*{When can a quota increase?}
Put $D=1+\lfloor\log_{B_*}n\rfloor$. Give quota zero level
zero and quota $B_*^{x-1}$ level $x$ for $1\le x\le D$.
Write the vectors, in order of their requests, as the rows
of a matrix $A$. Its columns are indexed by the possible parts
$T_H^+,T_H^-$, including both parts of $\bot$. Use zeros for
types not yet created. A column index $t$ always refers to the
same label and sign, although the set of clients in the part
can shrink. Order requests made at the same state by the order
in which the search tries them.

For two rows $a<b$ put $L_{ab}=\{A_{at}:0<A_{at}<A_{bt}\}$.
Many columns may increase. We show that the increases from
positive entries start at only a few distinct levels.

\begin{lemma}\label{lem:levels}
Fix an optimum and a consistent search path. If every request
uses the quotas of Section~\ref{sec:metric-quotas} for this
optimum, then $|L_{ab}|\le5$ for every $a<b$.
\end{lemma}
\begin{proof}
Let $i$ and $j$ be the labels queried at $a$ and $b$.
Consider the table of Section~\ref{sec:metric-quotas} at the
time of $a$. Both labels are unresolved then. If column $t$
increases from a positive level $x$, its part already exists
at $a$. At that time the count of $i$ in the part is less
than $B_*^x$, whereas the count of $j$ is at least $B_*^x$.
Indeed, even the later quota of $j$ is at least $B_*^x$,
and the part can only shrink. In particular $i\ne j$.

Group the increasing columns by the pair of rows $u,v$ in
which $i,j$ have their counts, respectively, in the table
at $a$. We use the classification at $a$ for \emph{both}
labels, even if a part changes from replaceable to
nonreplaceable or conversely. There is one possible pair for
an inside part and at most four for an outside part.

Suppose two columns in one group increase from different
levels $x<x'$. Let $T,T'$ be their parts at $a$, in that
order. Since the cell $(u,T)$ has a positive quota, there
are $J,Q$ with $\delta(J,Q)>0$ for which this cell was
marked. In particular $u\in J$, $T\notin Q$ and every
original entry of $J\times\overline Q$ is less than $B_*^x$.
Now $d_{vT}\ge B_*^x$ forces $v\notin J$, and
$d_{uT'}\ge B_*^{x'-1}\ge B_*^x$ forces $T'\in Q$.
The increase in the second column gives
\[
 d(\overline J,Q)\ge d_{vT'}\ge B_*^{x'}
       \ge B_*^{x+1}>d(J,\overline Q),
\]
where the last inequality holds because there are fewer than
$B_*$ positive entries in the table. This contradicts
$\delta(J,Q)>0$. Thus each pair contributes at most one
level to $L_{ab}$.
\end{proof}

The search appends one vector at a time and discards a branch
as soon as $|L_{ab}|>5$ for a pair of rows. This test uses
only guessed quotas. Lemma~\ref{lem:levels} ensures that the
choices used to prove the approximation guarantee survive.
We next count \emph{all} matrices that pass this test, including
those describing only an initial part of a path.

\begin{lemma}\label{lem:pathcode}
Let $A$ have $r\le3k$ rows, $c\le2(k+1)$ columns and entries
in $\{0,\ldots,D\}$. If $|L_{ab}|\le5$ for all $a<b$, then
$A$ can be described in $O(k^2+\log n)$ bits.
\end{lemma}
\begin{proof}
Call a pair of cells in the same column an \emph{inversion}
if the earlier entry is positive and the later entry is
strictly larger. For each pair of rows at most five levels
occur as the earlier values of its inversions. Storing a list
for every pair could still cost too much. We store lists for
a few pairs and then describe the entries that remain.

\subparagraph*{Selecting pairs of rows.}
In this proof put $p=\lceil k^{1/3}\rceil$ and $w=p^2$.
A selected pair $(a,b)$ covers the cells $(a,t)$ for which
$0<A_{at}<A_{bt}$. Fix a row $a$ and scan the later rows
$b$ in order. Select $(a,b)$ if $b-a\le w$ or if the pair
would cover more than $p$ new cells of row $a$. For each
selected pair store $b$ and the entire sorted list $L_{ab}$,
including levels of cells already covered.

There are at most $w+c/p$ selected pairs for row $a$.
Indeed, each selection after the first $w$ later rows covers
more than $p$ new cells. For an unselected pair, at most
$p$ uncovered earlier cells formed inversions when the
pair was examined. The number can only decrease as the scan
continues.

\subparagraph*{Describing the covered cells.}
Use a constant number of bits per cell to distinguish zeros,
covered cells and uncovered positive cells. For a covered
$(a,t)$, among the selected partners $b$ of row $a$ choose
one maximizing $A_{bt}$, breaking ties by row index.
At least one partner has a larger entry, so $A_{at}\in L_{ab}$
for the maximizing partner. Store just the position of $A_{at}$
in that list. Once we know the later rows, we can identify
the partner without storing its index at the cell. Thus we can
recover the covered entries from the last row upwards.

\subparagraph*{Counting inversions among the remaining cells.}
For now consider only the uncovered positive cells. For such a
cell $(a,t)$ define its rank to be the number of strictly larger
remaining entries below it in column $t$. Each inversion among
the remaining cells contributes exactly one to the sum of
these ranks. Selected pairs contribute none, and any other pair
contributes at most $p$. Thus
\[
 \sum_{(a,t)\ \text{remaining}}\operatorname{rank}(a,t)
       \le p\binom r2 .
\]
At most $p\binom r2/(w+1)=O(k^{5/3})$ ranks can exceed $w$.
We can afford to record each of these ranks explicitly.

It remains to describe the small ranks. In each column read
the remaining cells from top to bottom. Start a new run when
the gap between successive original row indices exceeds $w$.
Within a run the values are nonincreasing. Otherwise two
successive cells would form an inversion in a selected pair.
The ranks are therefore nondecreasing within a run. Indeed,
if $a<b$ are successive in the run, every remaining entry
below $a$ strictly larger than $A_{at}$ must lie below $b$
and be strictly larger than $A_{bt}$.

For each run, write the multiplicities of ranks $0,\ldots,w$
in unary with separators, followed by the ranks greater than
$w$ in order. These larger ranks form a suffix. The cell flags
determine the runs and their lengths, so we know how many
explicit ranks to read. Each new run after the first requires
a gap of more than $w$ rows. Thus a column has at most
$1+r/w$ runs. The unary descriptions therefore take
$O(rc+c(1+r/w)(w+1))=O(k^2)$ bits altogether.

\subparagraph*{Recovering the entries.}
For each column store the multiplicities of the remaining
levels $1,\ldots,D$ in unary with separators. Read the remaining
cells from top to bottom. At a cell of rank $h$, take the
$(h+1)$st largest level in the current multiset and remove
one copy. Exactly $h$ of the unused entries are strictly
larger than the required level, so this works also for
repeated levels. Now fill the covered cells in reverse row
order as described above. This recovers the whole matrix.

\Needspace{7\baselineskip}
\subparagraph*{Length of the description.}
The dimensions, flags and positions cost $O(k^2)$ bits. The column
multiplicities cost $O(rc+cD)$ bits. There are at most
$r(w+c/p)=O(k^{5/3})$ selected pairs and $O(k^{5/3})$
explicit ranks. Their total cost, including row indices and
the lists of at most five levels, is $O(k^{5/3}\log(k+D))$
bits. We store the number of partners per row, then each
partner's index and its list of at most five levels, padded
with zeros. Indices, levels and ranks have fixed widths.
Since $\log(k+D)=O(\log k+D/k)$ and $\log k=O(k^{1/3})$,
this cost is $O(k^2+kD)$. Finally, $\log_2 B_*=10k$ gives
$kD=O(k+\log n)$. This proves the claimed bound.
\end{proof}

\subsection{Implementing the search}\label{sec:gm-time}

The description in Lemma~\ref{lem:pathcode} is only for counting.
The algorithm simply tries the next vector of quotas and checks
it against all preceding vectors. At completion it does this for
one unresolved label at a time, in increasing order of the labels.
If a vector fails the test, the search discards the branch
before trying any request at the next label.

By Lemma~\ref{lem:pathcode}, at most $2^{O(k^2)}n^{O(1)}$
different sequences of vectors pass the tests, counting also
all prefixes. From a given prefix there are at most
$(D+1)^{2(k+1)}=2^{O(k+\log n)}$ trials for the next vector,
since $\log_2(D+1)\le D$. This additional factor accounts for
all rejected extensions as well. The test itself compares
entries in two rows at a time. By Lemma~\ref{lem:levels} the
search still tries the path from Section~\ref{sec:runtime}.
Every assignment it returns passes the matching test.

\subparagraph*{The remaining choices.}
There are at most $k$ choices for $m$, at most $n^2$ choices
of $o_F$ and $R$ together and at most $(6k^2+1)^k$ rounded
vectors. For each extension within a batch we choose one of
at most $2^k$ membership classes, a label and one of
$O(k^2\log n)$ clients in the hitting set. We also allow
ending the batch. There are at most
$k$ batches and at most $k-1$ anchor additions. The product of
the numbers of orders within the batches is at most $k!$.
For a batch of $b$ new labels after $s$ old ones, the subsets
$P_j$ use $sb$ bits. Each pair of labels contributes at most
one such bit over the whole path. Thus the total for these
subsets is at most $\binom{k}{2}$ bits.

For each type, including $\bot$, the levels of the intervals
for $a_H$ are nonincreasing after the type is created. The
algorithm enforces this restriction. Record the first level
and all subsequent drops in unary with separators. Their sum
is at most $2D$ per type, so these guesses cost $O(k^2+kD)$
bits in all.

For each of $O(k)$ requests the outside classification needs
$O(k)$ bits. The interval for $P_i$ has $O(1+\log n)$ choices
and the interval of the gap has $O(L\log n)$ choices, since
$\ln(1+1/L)\ge1/(2L)$. A position or a hitting object has
$O(M\log n)$ choices by Lemma~\ref{lem:lists}. The kind of
call, the labels and the kind of intersection require
$O(\log k)$ bits per step. A hitting set from an intersection
has size $O(k\log n)$. In the final trial there are at most
$(k+1)^k$ budget vectors, $2^{k^2}$ choices of the sets
$\mathcal D_H$, and $k^k$ tuples of retained anchored
facilities. Since $M,L=2^{O(k)}$, multiplying the bounds gives
at most $2^{O(k^2)}(\log_2 n)^{O(k)}n^{O(1)}$ trials, including
partial paths.

\subparagraph*{Work at a trial.}
We find the nonempty membership classes by grouping clients
that lie in exactly the same regions. There are at most $n$
such classes. Scanning the facilities and using the
greedy procedure of Section~\ref{sec:lists} suffices to find
all the hitting sets for extending a batch. Updating the types
for a given order and subsets $P_j$ requires only membership
tests. The witness tables, list construction and matching take
time polynomial in $M$, $k$ and $|\mathcal I|$.

The budgets are integer multiples of $R/(6k^2)$ with
multipliers at most $18k^2$. We can compute the endpoints
for the second requests using integer powers of $L$ and
$L+1$ with exponents $O(L\log n)$. Their bit lengths are
$O(L\log(L+1)\log n)$, within the same time bound. The
list weights have $O(\log n)$ bits by Lemma~\ref{lem:lists}.
Truncate capacities at $|\clients|$. To compare costs, add
at most $k$ rational distances, whose product of denominators
has $O(k|\mathcal I|)$ bits.

Finally, put $v=\lceil\log_2 n\rceil$. There are $v^j$
functions from $[j]$ to $[v]$ for any positive integer $j$.
There are at most $2^v$ choices for the image and at most
$j^j$ functions per image, since it has at most $j$ elements.
Thus
\begin{equation}\label{eq:logpower}
             (\log_2 n)^j\le v^j\le 2^v j^j\le 2n j^j .
\end{equation}
Taking $j=O(k)$ and using $n=O(|\mathcal I|)$ proves the
time bound $2^{O(k^2)}|\mathcal I|^{O(1)}$. This completes
the proof of Theorem~\ref{thm:metric-upper}.
\FloatBarrier

\section{The search in Euclidean space}\label{sec:esearch}

We now turn to Theorem~\ref{thm:eu-upper}. We are given clients
and facilities in $\RR^d$, a hard capacity at each facility and
a budget of $k$ centers. We seek a minimum sum of radii. We use
the notation of Section~\ref{sec:common} and allow the two sets
to be specified separately. We distinguish facilities by their
identifiers throughout the search.

There are two reasons why we cannot simply run the previous
algorithm with smaller radii. An anchor in a cluster of radius
$r$ may be at distance $2r$ from another client of the cluster.
Also, two centers may both need a client in the intersection
of their balls. We address the first difficulty by moving a
reference point closer to an unknown center and the second by
counting how many other clients become available when two balls
intersect. Table~\ref{tab:proofs} describes what changes in
the argument of Section~\ref{sec:common}.

\begin{table}[!htbp]
\centering
\caption{Both searches test the final centers and budgets by
matching. For the proof, we need to count the clients reached by
every collection of centers.}
\label{tab:proofs}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.225\linewidth}
 >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
 & General metrics & Euclidean space\\
\midrule
Initial guesses & Fix one center of largest radius. &
 Fix one center of largest radius.\\
Progress in a call & Find a client near the unknown center. &
 Find a reference point, move it closer, or fix the center.\\
Types & Update types at the end of each batch of regions. &
 Use the first region in a suitable order.\\
Loads $\ell_i$ & One label absorbs decreases at the others. &
 Allow fractional loads satisfying~\eqref{eq:balance}.\\
Sets $B_i$ & Retain clients by type, separating those inside and outside
 the fixed region. &
 At a regular label, save clients of recorded types. At a remote
 label, save the whole native ball. At direct and fixed labels,
 $B_i=\varnothing$.\\
Loss at an intersection & Count additional clients using the triangle
 inequality. & Find additional clients by averaging squared distances.\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Radii, reference points, and regions}\label{sec:eprox}

First apply the feasibility test of Section~\ref{sec:common}.
We also check whether the optimum is zero. At each location
occupied by clients, take the facilities there in decreasing
order of capacity until their total capacity is at least the
number of clients at that location. This uses the fewest
facilities possible there. A solution of cost zero exists
exactly when we can do this at every such location using at
most $k$ facilities in total. Indeed, at radius zero each client
must be served at its own location.

Next try each facility that can serve all clients on its own.
This covers $k=1$ and $m=1$. For the remaining trials assume
$k\ge2$ and $\OPT>0$. Guess $m\ge2$, the largest optimal radius
$\Delta=r_1^*$ and its center $o_1$. It suffices to try each
facility and each client at positive distance from it as
$o_1$ and a farthest client of $C_1$, respectively.

Measure lengths in units of $\Delta$ until the end of
Section~\ref{sec:eend}. We use three precisions. The first controls
the rounding of the radii, the second leaves room in the distance
estimates and the third controls the movements of the proxies.
\[
  \delta=\frac{1}{10^5 k},\qquad \mu=10^{-6},\qquad
  \tau=10^{-24}.
\]
Guess each $s_i$ from $\{\delta,2\delta,\ldots,1\}$, with $s_1=1$.
The correct choice rounds $r_i^*/\Delta$ up to this grid, rounding
zero to $\delta$. Put $r_i=(1+\mu)s_i$. We have
\begin{equation}\label{eq:eround}
   \sum_i s_i\le \OPT/\Delta+k\delta,\qquad
   1\le\OPT/\Delta\le k .
\end{equation}
A client $x$ is \emph{native} at a candidate $c$ for $i$ if
$\norm{x-c}\le s_i$. We use the slightly larger radius $r_i$
in geometric estimates. This distinction will allow the
precision $\tau$ to be independent of $k$.

\subparagraph*{What the search remembers.}
A label can be fixed, located, or still without a reference point.
At a fixed label we know the facility $o_i$ and put $a_i=o_i$.
At a located label we keep a point $a_i$, called its
\emph{proxy}, with $\norm{o_i-a_i}\le100r_i$ on the branch that
we follow. Initially only label $1$ is fixed and no other
label has a proxy. We use the word \emph{remote} for a label
still without a proxy. Fixing a label is permanent.

At the beginning of a step, for every remote label $i$ and
every existing proxy $a_j$ we try a recursive call locating
$i$ at $a_j$. We also continue the current step without
changing any proxy. Thus if no such call is consistent, every
remote $o_i$ has distance greater than $100r_i$ from every
existing proxy. Here and below consistency means that the
initial guesses describe the chosen optimum, every fixed
facility is correct, and all proxy bounds hold. We will
bound the number of calls by measuring the progress at each
label.

For a label with a proxy, guess the \emph{height} $h_i$ by
rounding $\norm{o_i-a_i}/r_i$ down to a multiple of $\tau$.
A candidate $c$ must satisfy
\begin{equation}\label{eq:height}
  h_i\le \norm{c-a_i}/r_i<h_i+\tau,\qquad
  \norm{c-a_i}\le100r_i .
\end{equation}
A fixed label has $h_i=0$. We distinguish three ranges.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Label & Height & Use in the proof\\
\midrule
Compact & $0\le h_i\le1$ & Can supply a region of clients\\
Medium & $1<h_i<1.87$ & Can cover the loss at an intersection\\
Tall & $1.87\le h_i\le100$ & May need help from a region\\
\bottomrule
\end{tabular}
\end{center}

The compact labels form $\resolved$. They include the fixed
labels. A remote label has no height and does not belong to
$\resolved$. For $H\in\resolved$ define
\begin{equation}\label{eq:regions}
 z_H=\sqrt{1-h_H^2},\qquad q_H=r_H z_H,\qquad
 Y_H=\{x\in\clients:\norm{x-a_H}^2\le r_H^2(1-\mu-h_H^2)\}.
\end{equation}
A negative right side gives the empty region. The quantity $q_H$
is an upper bound on its radius about $a_H$. If $H$ is fixed,
$C_H\subseteq Y_H$ since $(1+\mu)^{-2}<1-\mu$. Give the other
labels empty regions. We call a client \emph{far} at $i$ if it
is outside $Y_i$. This definition is relative to $i$.

\subsection{How a marked client improves a proxy}\label{sec:emark}

For uniform capacities and unrestricted centers, Bandyapadhyay
et al.~\cite{BandyapadhyayLS23} use the minimum enclosing ball
of a small sample, following the work of B\u{a}doiu, Har-Peled,
and Indyk~\cite{BadoiuHI02} on coresets. A related way to
approximate a minimum enclosing ball is to move a tentative
center towards a farthest point~\cite{BadoiuC03}. In our search
we do not know which clients belong to the cluster. For a
located label, any client marked by the optimal facility gives
us a line along which we can move the proxy. We try both
directions and show that one of the two moves brings us closer
to that facility.

For a located label $i$, a candidate $c$ marks the client $x$ if
\begin{equation}\label{eq:mark}
  |\ip{c-a_i}{x-a_i}|>\tau r_i\norm{x-a_i}.
\end{equation}
A remote candidate must have distance greater than $100r_i$ from
all current proxies. It marks every client within $3r_i$ of it.
Every candidate also marks its facility identifier. We keep
these identifiers separate from clients.

\begin{lemma}\label{lem:far}
Every native client far at an unfixed label is marked by its
candidate. If a client is marked by the optimal facility of a
located label, we can try two new proxies, one of which decreases
$\norm{o_i-a_i}^2/r_i^2$ by at least $\tau^2/2$.
\end{lemma}
\begin{proof}
For a remote label the first claim follows from $s_i\le3r_i$.
Otherwise write $a=a_i$, $r=r_i$, $h=h_i$, and let $x$ be
native and far. We have $\norm{x-a}\le101r$. By~\eqref{eq:regions}
and~\eqref{eq:height}, also when $h>1$,
\[
 2\ip{c-a}{x-a}
 =\norm{c-a}^2+\norm{x-a}^2-\norm{x-c}^2
 >\bigl(1-\mu-(1+\mu)^{-2}\bigr)r^2
 > 2\mu r^2/3 .
\]
This implies~\eqref{eq:mark}.

More generally, suppose that a nonzero direction $u$ satisfies
$|\ip{o_i-a}{u}|>\tau r\norm{u}$. Choose $\lambda=2^j$ with $j\in\mathbb Z$
such that $\tau r/2<\lambda\norm u\le\tau r$.
Try $a+\lambda u$ and $a-\lambda u$. For the sign towards
$o_i$, the decrease in squared distance is
\[
 2\lambda|\ip{o_i-a}{u}|-\lambda^2\norm u^2
 >\lambda\norm u(2\tau r-\lambda\norm u)\ge\tau^2r^2/2 .
\]
Apply this with $u=x-a$. The choice of a power of two keeps
the update rational in the original coordinates.
\end{proof}

We use the same test for the directions to other proxies.
For each located $i$ and each $H\in\resolved$ with $a_i\ne a_H$,
try the two moves with $u=a_H-a_i$. In the continuation in
which we make no move, retain only candidates satisfying
\begin{equation}\label{eq:proxytest}
  |\ip{c-a_i}{a_H-a_i}|\le\tau r_i\norm{a_H-a_i}
                     \qquad(H\in\resolved).
\end{equation}
If the optimal facility fails a test, one of the calls gives
the progress in Lemma~\ref{lem:far}. This test involves only
the current proxies.

If some client $x$ belongs to no region, take the first such
client and try each unfixed label as its owner. For a remote
owner locate it at $x$. For a located owner try both moves
with $u=x-a_i$, skipping a zero direction. The true owner
cannot be fixed. Lemma~\ref{lem:far} and the native radius of
the true owner show that one call is consistent and makes
progress. We stop the current step after these calls. Hence,
in any step at which we still have to complete the solution,
$T_\bot=\varnothing$.

\subsection{The choices at a search step}\label{sec:echoices}

We describe the rest of a step. The list requests are specified
in Section~\ref{sec:ecount}. We first explain when we use them
and how we limit the number of recursive calls. Recall that
fixed labels have known centers. We call an unfixed label with
a proxy a located label.

Let $\mathcal D$ be the medium labels of height at least $6/5$,
and put
\begin{equation}\label{eq:outside-mass}
 W=\sum_{i\notin\mathcal D}s_i .
\end{equation}
In particular, $W\ge1$ since label $1$ is fixed. A located
label is \emph{small} if $s_i\le W/k^{3/4}$ and \emph{large}
otherwise. There is one more choice at a small label. We can
give it a radius that reaches a large set of clients of every
required type. We call such a label \emph{direct}. We will
use this choice only at labels of small total radius. Three
bounds will be useful,
\[
 \zeta=10^{-8},\qquad g_*=\lceil\zeta k^{3/4}\rceil,\qquad
 b_*=30005 .
\]
In the proof we use direct labels of total native radius at
most $3\zeta W$. The number $g_*$ tells us when to move
several proxies together. The constant $b_*$ bounds the
number of rows of counts we use at one label.

\subparagraph*{List lengths.}
Put $L=100k^4$, $\xi=L^{-6}$,
$u_*=\lceil\log_2(k+1)\rceil$ and
$J_n=2+\lfloor\log_2 n\rfloor$. As in the general-metric
search, $L$ leaves room for the losses in Hall's inequalities.
The accuracy of the individual counts that we need to protect
is $\xi$. Use
\begin{equation}\label{eq:eparams}
 \begin{split}
 t&=\lceil 2/\delta\rceil,\qquad
 t'=\lceil 2/(u_*\delta)\rceil,\\
 M&=2^{k+16}k J_n^{6u_*} L^{12}(1+4Lk)t^4
                                     4^t(4kJ_n)^{t'} .
 \end{split}
\end{equation}
Section~\ref{sec:egrid} explains the two side lengths $t,t'$
of the arrays. The important bound is
$M=2^{O(k)}(kJ_n)^{O(k/\log k)}$, since $t=O(k)$,
$t'=O(k/\log k)$ and $u_*=O(k/\log k)$.

\subparagraph*{Candidates.}
Exclude the identifiers of fixed facilities at all other
labels. Use the height and proxy tests for located labels
and the distance test from all proxies for remote labels.
For each unfixed label separately we guess which of the sets
$Y_H$ meet the native ball of $o_i$. Require the native ball
of a candidate to meet exactly the same sets. This takes just
one bit per compact label and does not require any order of the
regions. Use the markings of Section~\ref{sec:emark} throughout.
All lists are obtained by Lemma~\ref{lem:lists} with parameter $M$.

If we use an order of the compact labels, $T_H$ is the set
whose first region is $Y_H$, and we call $H$ its \emph{supplier}.
The search can try an entire order when it finishes the
solution. Guessing an entire order at each of $O(k)$ recursive
steps, however, would already give a factor of $(k!)^{O(k)}$.

\subparagraph*{Single moves.}
The requests for remote labels, for a direct choice, for a
single type, and for the counts at a large label are specified
below. Each can be made without knowing an entire order.
For each object in its hitting set, try the following move at
the requesting label $i$. A facility identifier fixes that
facility at $i$. A client $x$ locates a remote label at $x$.
At a located label try both moves of Lemma~\ref{lem:far} with
direction $x-a_i$, skipping a zero direction. Recurse after
one such move.

\subparagraph*{Several moves in one call.}
The remaining requests concern the counts at small labels
that are not direct. They use a common order and a common
weighted graph on the compact labels. For every subset of at
least $g_*$ small labels, try one such request and one move
from its hitting set at each label of the subset. Guess the
order and the graph only once. Use the old proxies and marks
for all these moves, and then recurse once with all the
changes. Do not guess any lists or counts for the other
labels in this call. Discard conflicting fixings. In
Section~\ref{sec:forest} we show that either a call of this
form makes progress at each of its labels or the remaining
difficult labels can be made direct.

\subparagraph*{Completing a solution.}
Independently of the recursive calls, try all orders, common
graphs and choices of direct labels. Use one entry from a
complete list at each unfixed label, keeping the fixed
facilities. Use the native list at a remote label, the
capacity list at a direct label, and any of the saved lists
of counts at each other label. Skip tuples with repeated
identifiers. Try budgets that are multiples of $\delta$ in
$[0,4k]$ at each label and test the assignment by matching.
Among all successful trials return an assignment of smallest
total budget in the original units. Comparing budgets avoids
the need to compare sums of Euclidean distances.

\smallskip
\noindent\begin{minipage}{\linewidth}
\small\hrule\smallskip
\textsc{Euclidean Search} \emph{(fixed facilities and current proxies)}\par
\smallskip
\begin{tabularx}{\linewidth}{@{}r@{\hspace{.65em}}X@{}}
1 & Try locations at existing proxies. Guess heights and try the
moves between proxies. If a client is uncovered, try the moves
from that client and end the step.\\
2 & Try the single moves from the hitting sets of the requests
that do not require the common graph.\\
3 & For each set of at least $g_*$ small labels, try a common
order and graph and one hitting object per label in the set.
Recurse after making the moves together.\\
4 & Try the complete tuples of centers and budgets and test
each by matching. This step makes no recursive calls.\\
\end{tabularx}
\smallskip\hrule
\end{minipage}

\subparagraph*{Why the search terminates.}
Every call retains only the initial guesses, the fixed centers
and the proxies, together with counters for the following
limits. Allow one location, one fixing and at most
$\lceil20000/\tau^2\rceil$ proxy moves per label. Initially
the squared distance to the optimum center, divided by $r_i^2$,
is at most $100^2$ when the label is located. In particular,
locating a remote label at a client marked by $o_i$ starts it
within $3r_i$. Every required move of a located label decreases
the squared distance in these units by at least $\tau^2/2$.
In a call involving several labels these decreases hold
separately, since all directions are computed before making
any move. Thus the limits allow a consistent continuation
whenever the proof asks for one. Along any branch the
\emph{total number of labels changed}, counting repetitions,
is $O(k)$.

Fix a consistent step with the correct heights. We may assume
that none of the calls in Section~\ref{sec:emark} or the single
moves above gives a consistent continuation with this progress.
In particular, the regions cover all clients. In the analysis
use the order of Lemma~\ref{lem:order}. If an optimal facility
is eligible for any single-move request, its marks miss the
hitting set. Hence the list is complete and every entry scores
at least as well as that facility. We will need a separate
argument for requests used in a call involving several labels.

\section{The Euclidean list requests}\label{sec:ecount}

We continue the proof of Theorem~\ref{thm:eu-upper}. The task
at an unfixed label is to choose a center of sufficient capacity
and to count the clients it can reach outside the regions of a
collection. We use two kinds of lists for different purposes.
One supplies the center we open. The other shows that many
clients of a given type are native at \emph{some} eligible
center. The second list will let us increase a count even when
the center we open has few native clients of that type.

\subsection{Which counts do we record?}\label{sec:rows}

Fix a located label $i$. Recall that a client is far at $i$
if it lies outside $Y_i$. Put
\[
  U_i^0=\bigcup_{H\in\resolved:\ q_H<r_i/10} Y_H .
\]
For each supplier $H$, the far clients of $T_H$ in $U_i^0$
form a \emph{free type}. We will be able to reach many such
clients at the initial radius of $i$, without any payment
from another label. The remaining far clients of $T_H$ form
a recorded type, with the following further division at
compact labels only. A remaining client $x$ is \emph{cheap} if
\begin{equation}\label{eq:cheap}
 \norm{x-a_i}^2+h_i^2r_i^2\le (1.8r_i)^2 .
\end{equation}
It is \emph{costly} otherwise. Make these two sets separate
recorded types. At any label there are at most three types
per supplier. Write $H(T)$ for the supplier of $T$ and
$d(T)=|C_i\cap T|$ for its demand. The demands at $H$ sum to
$d_{iH}$ of Section~\ref{sec:commonhall}. At a remote label
use just $T=T_H$ with demand $d_{iH}$.

Here is the advantage of removing $U_i^0$ before recording
counts. Outside this set, the first region containing a client
is determined by the relative order of just the suppliers
with $q_H\ge r_i/10$. There are at most
$10(1+\mu)W/r_i=10W/s_i$ such suppliers. At a large label
this is at most $10k^{3/4}$. The union of the free types
is $U_i^0\setminus Y_i$, independently of the order. Hence
a request that uses only their total does not have to name
their individual suppliers. To specify one type, including
a free one, it is always enough to name $H$, the set of
suppliers preceding $H$, and which part to take. Indeed,
$T_H$ is $Y_H$ minus the union of the preceding regions.

For a type at a located label define its \emph{reach} by
\begin{equation}\label{eq:reach}
 v(T)=\min\{h_i+1,q_{H(T)}/r_i\}.
\end{equation}
We will show that $r_i\sqrt{1+2h_i v(T)}$ suffices to reach
a large set of clients of this type. For a free type we can
use the smaller region containing each client instead.

We first note a consequence of the proxy test that does
not require any choice of lists. If a candidate $c$ for $i$
has a native client in $Y_H$, put $g=\norm{a_i-a_H}/r_i$
and $q=q_H/r_i$. We have $s_i\le (1-\mu/2)r_i$ and the
radius of $Y_H$ is at most $(1-\mu/2)q_H$ by~\eqref{eq:regions}. Expand
$\norm{c-a_H}^2$ using~\eqref{eq:height} and~\eqref{eq:proxytest}
to get
\begin{equation}\label{eq:early-touch}
 h_i^2+(g-\tau)^2
 \le (1-\mu/2)^2(q+1)^2+\tau^2\le(q+1)^2 .
\end{equation}
In particular $h_i\le1+q$. This holds also for $o_i$.
Thus a positive free demand implies $h_i<1.1$, and no tall
label or label in $\mathcal D$ has positive free demand.

\subparagraph*{Grouping the demands into rows.}
Use only types of positive demand. For compact and medium
labels divide the interval of possible reaches into the
intervals $[j/10^4,(j+1)/10^4)$, $j\ge0$.
At tall labels call a recorded type \emph{high} if
$v(T)>\theta(h_i)=1.5h_i-0.75$ and \emph{low} otherwise.
Use the following rows in order, omitting empty rows except
for the flexible row.
\begin{center}
\begin{tabularx}{.96\linewidth}{@{}lX@{}}
\toprule
Label & Rows from first to last\\
\midrule
Compact & One row per occupied interval of costly types, in
decreasing order of reach, followed by a flexible row.\\
Medium & One row per occupied interval of recorded types, in
decreasing order of reach, followed by one row of free types
if needed.\\
Tall & One row of high types, followed by one row of low types.\\
\bottomrule
\end{tabularx}
\end{center}
The flexible row contains the cheap types, the free types
and the local clients of $i$. All other rows are
\emph{ordinary}. Write $d_j$ for the total demand of row $j$,
including the local clients in the flexible row. Thus
$\sum_{j=1}^b d_j=N_i$, where $b$ is the number of rows.
Since $v(T)\le2.87$ at a compact or medium label, we have
$b\le b_*=30005$. Also $b\le k+1$, since at most one
recorded type per supplier occurs in the ordinary rows.
The small width of the intervals will be used only in
Section~\ref{sec:short}.

In an ordinary row $j$ choose a type of largest demand as its
\emph{hub}. Write $H_j$ for the supplier of the hub.
In the flexible row use $H_j=i$ as the hub supplier. All
its recorded cheap types are nonhub types. Their suppliers
differ from $i$ since all these clients are outside $Y_i$.

We use the term
\emph{recorded row} when there is a positive recorded type
in the row. In particular, the last row of free types at a
medium label is not recorded. We use its hub only in the proof.
Each recorded row has at most one \emph{recorded} type per
supplier.

\subsection{Requests that use no vector of counts}\label{sec:reserves}

For a remote label use the entire native ball as its saved
set. Request a list with score $\min\{U_c,|\Ball{c}{s_i}|\}$.
We call it the native list. For a direct choice at a small
label request a list with score $U_c$. We call it the
capacity list and save no clients there. In both requests
use the candidate tests of Section~\ref{sec:echoices}.
On the correct guesses, both scores at $o_i$ are at least
$N_i$. Since no consistent single move makes progress
at the step under consideration, Lemma~\ref{lem:lists} gives complete lists and
every entry has capacity at least $N_i$. At a remote label it
also saves at least $N_i$ clients.

Independently, for each unfixed label and each possible
single type $T$, request a list with score
$|\Ball{c}{s_i}\cap T|$. Call this the \emph{reserve list}
for $T$. Use the same guessed sets of regions meeting the
native ball as for the other requests at this label. The
description of a single type above shows that all these
requests are single-move requests. For a positive demand the
correct list is complete and every entry has at least $d(T)$
native clients of this type. Let $U_{iT}$ be the union of
these clients over all its entries. Each occurrence marks the
client, by Lemma~\ref{lem:far}. Counting the occurrences
using~\eqref{eq:frequency} gives
\begin{equation}\label{eq:manynative}
                 |U_{iT}|\ge M d(T).
\end{equation}
Different reserve lists can use different centers. The search
does not open a center merely because it is on such a list.
In particular a capacity list requires no guesses of individual
demands.

\subsection{The constraints on a candidate}\label{sec:raw}

The remaining requests are for located labels that are not
direct. We describe the correct guesses by referring to the
optimum. All choices will be enumerated.

\subparagraph*{Individual counts.}
Use the singleton interval $[0,0]$ and the nonempty integer
intervals formed by
\[
 \{u\in\{1,\ldots,n\}:(1+\xi)^a\le u<(1+\xi)^{a+1}\},
 \qquad a=0,1,\ldots .
\]
Stop once $(1+\xi)^a>n$. Call these intervals \emph{bins}.
If a real number $x$ and an integer $d$ lie between the
endpoints of one bin, then $|x-d|\le\xi d$.

Guess which recorded types have positive demand and the bin
of each row total $d_j$. This includes the total of all free
types in the last row of a medium label when present.
Individual free demands are never needed. Guess a hub in
each recorded ordinary row, and the bin of its demand.
At a large label also guess the bin of every recorded
nonhub demand. Use the restricted order of the regions
described in Section~\ref{sec:rows}. At a small label we
will specify individual bins for a few \emph{protected}
nonhub types. Over the small labels of a trial at most $k$
such bins may be specified in all. In Section~\ref{sec:forest}
we show how to choose the protected types before making
the requests.

\subparagraph*{A vector for each recorded row at a small label.}
The search uses a common weighted graph $\Gamma$ on
$\resolved$. Try the graphs with at most
$16\lceil k^{3/2}\rceil$ edges and positive weights $2^a$
for integers $|a|\le200\lceil\log_2(2kn)\rceil$.
Choose any orientation of the edges. An edge from $H$ to $J$
has vector $b_e=\mathbf e_J-\mathbf e_H$, where $\mathbf e_H$
is the unit vector at $H$. For a graph $G$ with weights $w_e$
write
\[
 \mathcal Z(G)=\left\{\sum_e t_e b_e: |t_e|\le w_e\right\}.
\]
This is the set of imbalances we can realize by sending
amounts along edges in either direction. Gale's criterion for
feasible demands~\cite{Gale57} gives a cut test for this set.
Writing $z(A)=\sum_{H\in A}z_H$, we have
\begin{equation}\label{eq:graph-cut-test}
 z\in\mathcal Z(G)\quad\Longleftrightarrow\quad
 |z(A)|\le\sum_{e\ {\rm crossing}\ A} w_e
                   \quad\text{for every }A\subseteq\resolved .
\end{equation}
Necessity follows by summing the imbalances on $A$.
Conversely the test for the whole set gives total zero.
Give both directions of each edge capacity $w_e$. Connect
a source to the vertices with $z_H<0$ with capacities $-z_H$
and the vertices with $z_H>0$ to a sink with capacities $z_H$.
The cut inequalities say precisely that each source--sink cut
has capacity at least the sum of the positive entries of $z$.
A maximum flow of this value gives the required signed amounts
by taking the difference of the two directions on each edge.

Write $x^0(T)$ for the number we plan to count at a candidate
before removing overlaps. It may be fractional. For the
recorded nonhub types of row $j$ put
\[
       u_j(x^0)=\sum_{T\ {\rm recorded\ nonhub\ in}\ j}
             x^0(T)(\mathbf e_{H(T)}-\mathbf e_{H_j}).
\]
For example, moving two units from the hub to supplier $H$
changes this vector by $2(\mathbf e_H-\mathbf e_{H_j})$.
Set $\omega=1000b_*k$. For each recorded row $j$ at a small
label, the hub $H_j$ and the suppliers of the recorded types
with positive demand in that row must lie in one connected
component of $\Gamma$. Free types in a flexible row do not
enter $u_j(x^0)$ and impose no such requirement.

Choose one vector $\mathbf c_j$ from the list in
Lemma~\ref{lem:cover} below, and impose
\begin{equation}\label{eq:raw-graph}
                    \omega u_j(x^0)-\mathbf c_j\in\mathcal Z(\Gamma).
\end{equation}
There is a choice of the common graph and the vectors for
which the demands themselves satisfy~\eqref{eq:raw-graph},
apart from labels of small total radius that we make direct.
Section~\ref{sec:ecoding} proves this assertion. For any
such choice the difference $u_j(x^0)-u_j(d)$ belongs to
$(2/\omega)\mathcal Z(\Gamma)$ by symmetry and convexity.
This last fact explains why we impose one condition on the
whole row.

\subparagraph*{Raw witnesses.}
At a candidate $c$, require $0\le x^0(T)\le|\Ball{c}{s_i}\cap T|$
for every recorded type. Set counts of omitted recorded types
to zero. Require each specified individual count to lie in its
guessed bin, and impose~\eqref{eq:raw-graph} where required.
For a recorded ordinary row let $x_j$ be the sum of these
counts. In the flexible row and in a row consisting of free
types choose $x_j$ independently of the individual counts.
For all rows require $x_j$ to be an integer in the bin of
$d_j$, and require $\sum_j x_j\le U_c$. Call the resulting
choices a raw witness. At $o_i$ the demands give a raw
witness on the correct guesses. In every raw witness,
$|x_j-d_j|\le\xi d_j$.

Save $\lceil x^0(T)\rceil$ native clients of each recorded
type, in input order. Save none of the free types. The
saved sets help us count clients in Hall's inequalities.
There is no requirement that all these clients be assigned
to this center. In particular, rounding up in the saved
sets does not change the load used in the capacity test.

\subsection{The list requests}\label{sec:pivots}

We first try to find candidates of large total load. After
that we try to leave as few places as possible for the last
rows. The reason is that a candidate that already has a large
count in an early, expensive row can tolerate a small decrease
there. We now make this precise.

For $0\le p\le b$ write $S_p(x)=\sum_{u>p}x_u$.
Start at $p=0$. We call each visited index a \emph{pivot}.
At a pivot $p<b$, call Lemma~\ref{lem:lists}. For each
candidate admitting a witness subject to all current constraints,
its score is the maximum, over these witnesses, of
\[
 f_p(x)=
 \begin{cases}
    S_0(x) &\text{if }p=0,\\
    -S_p(x)&\text{if }p>0 .
 \end{cases}
\]
Keep a maximizing witness with each entry. Use a hitting
object for a single move at a large label or for one of
the simultaneous moves at small labels, as described in
Section~\ref{sec:echoices}. For a complete list, save the
list and let $m_p$ be its smallest score. For purposes of the
proof put $\sigma_p=m_p-f_p(d)$. If the demands are admissible
at $o_i$ and none of its marks is hit, then $\sigma_p\ge0$.
Guess the bin of $\sigma_p$ and require every later witness
to have $m_p-f_p(x)$ in that bin. This retains the optimum
witness. It also gives
\begin{equation}\label{eq:pin}
  |S_p(x)-S_p(d)|\le \xi\sigma_p
             \qquad\text{on each later list}.
\end{equation}

In the analysis we take the next pivot to be the first $j>p$
with $d_j\ge\sigma_p$.
The algorithm tries indices in $\{p+1,\dots,b\}$. For a guessed
zero gap it suffices to try $j=p+1$.
Such a pivot always exists on the correct branch. Indeed, the
entry attaining $m_p$ has row errors at most $\xi d_u$, so
$\sigma_p\le\xi S_p(d)$. If $\sigma_p>0$ and all the remaining
$d_u$ were smaller than $\sigma_p$, this would imply
$\sigma_p<b\xi\sigma_p$, whereas $b\xi<1$.
On reaching $b$, request a final list with constant score
and all the constraints. An incomplete request ends the
current sequence of guesses after trying its hitting objects.
There are at most $b+1$ lists on each sequence. Inductively,
if no hitting set in the sequence meets the marks of $o_i$,
the correct guesses give complete lists throughout.

\subparagraph*{Computing a score.}
We first find the possible integer totals of each row, before
imposing restrictions on suffixes. Each type count has a
rational interval given by its individual bounds and the
available native clients. At a large label only these intervals
matter. For an ordinary recorded row add the intervals and
intersect with the row bin. At any label, in a flexible row the
cheap counts must be feasible but the total is independent
of them. In a row of free types only the row bin matters.

Here is how to impose~\eqref{eq:raw-graph} at a small label
using maximum flow. Fix a recorded row $j$ with hub supplier
$h=H_j$. For an ordinary row try each integer total $t$ in
its bin. Write $[l_T,u_T]$ for the individual interval of
type $T$ and $T_0$ for the hub type. Introduce a new vertex
$v$. For each recorded nonhub type $T$ add an arc from $v$
to $H(T)$ with flow in $[\omega l_T,\omega u_T]$. Its flow
will be $\omega x^0(T)$. Add an arc from $h$ to $v$ with
flow in
\[
       [\omega(t-u_{T_0}),\,\omega(t-l_{T_0})]\cap[0,\omega t].
\]
For a flexible row use the same construction on the cheap
types with interval $[0,\omega n]$ on the arc from $h$ to
$v$. In that case we do the test just once.

Require zero net inflow at $v$. The new arcs then contribute
exactly $\omega u_j(x^0)$ to the vector of net inflows at the
suppliers. For an ordinary row the omitted hub count is $t$
minus the flow into $v$ divided by $\omega$, so the interval
on that arc enforces its bounds. Give both directions of
every edge of $\Gamma$ capacity equal to its weight and
prescribe total net inflow $\mathbf c_j$ at the suppliers. Feasibility
is exactly~\eqref{eq:raw-graph}, since the graph can supply
any vector in $\mathcal Z(\Gamma)$ and this set is symmetric.
Conversely, given counts satisfying the constraint, put their
scaled values on the new arcs and realize the remaining
imbalance on $\Gamma$. Subtract the lower bounds on the arcs,
adjust the required net inflows, and use the source and sink
construction of Section~\ref{sec:raw}. An empty interval
always means rejection.

Thus a row needs at most $n+1$ flow tests per facility. The feasible
integer totals form an interval. Indeed, interpolating two
feasible flows and counts gives every intermediate real total,
so in particular each intervening integer is feasible. Reject
an infeasible row. Keep a witness for each feasible total.

Start with $S_b=0$ and work from right to left. Add the
interval of the next row and intersect with all constraints
on the new suffix, including capacity at $S_0$. At each step
we have precisely the attainable integer suffix sums, since
the sum of two integer intervals is an integer interval.
A trial bound on a score adds just one more interval constraint.
Binary search and backtracking give a maximizing witness.
We keep one such witness per candidate in a request. Notice
that the scores, and hence the gaps $\sigma_p$, are integral
even though the individual counts can be fractional.

\subsection{A tree on the rows}\label{sec:rowtree}

We describe the information retained by these requests. The
tree, its edge weights and the subsequent corrections are
used only in the proof. Add an index $0$ to the rows. For a step from
$p$ to $j$, join $p$ to every $u$ with $p<u\le j$. Give
the edge $(p,j)$ weight $\sigma_p$ and each edge $(p,u)$
with $p<u<j$ weight $d_u$. We call such a $u$ a skipped row.
The resulting graph is a tree rooted at $0$. Its pivots lie
on one path and all skipped rows are leaves.

We use two facts about its weights. For the step $p$ to $j$,
each later witness satisfies
\begin{equation}\label{eq:step}
 |S_{j-1}(x)-S_{j-1}(d)|
 \le \xi\sigma_p+\xi\sum_{p<u<j}d_u
 \le (b+1)\xi\sigma_p .
\end{equation}
Indeed, subtract the skipped rows from~\eqref{eq:pin} and
use $d_u<\sigma_p$. Applying~\eqref{eq:step} to the list
at $j<b$ and subtracting its row $j$ gives
$\sigma_j\le(b+2)\xi d_j$. Thus the weight of every edge
is at most the demand at each endpoint other than $0$.
Also, every edge from $p$ has weight at most $\sigma_p$.

\subparagraph*{Writing the row errors on edges.}
Give each row its raw error $x_u-d_u$ and row $0$ the
negative of the sum of these errors. For an edge directed
from $p$ to $u$, let its coefficient be the sum of the
errors in the subtree rooted at $u$. Explicitly,
\begin{equation}\label{eq:rowcoef}
  a_{pu}=
  \begin{cases}
    x_u-d_u &\text{if }u\text{ was skipped},\\
    S_{u-1}(x)-S_{u-1}(d)&\text{if }u\text{ is the next pivot}.
  \end{cases}
\end{equation}
Adding $a_{pu}$ to $u$ and subtracting it from $p$ on every
edge reproduces the errors. At each nonroot row the incoming
subtree sum less the sums at its children is its own error.
The same holds at the root since the errors sum to zero.
This elementary identity lets us use just the first part of
the tree when choosing a list.

\section{Recording the counts at small labels}\label{sec:ecoding}

We continue the proof of Theorem~\ref{thm:eu-upper}. At this point
the regions, their order and the demands refer to a fixed consistent
step. We must justify two choices made in the search. Why can the
same graph $\Gamma$ be used at all small labels? Why do we need
only $2^{O(k)}$ choices for the vector in each row?

Consider a row with two suppliers $H,J$. A change of $u$ in the
count at $H$, offset by a change of $-u$ at $J$, has no effect on
the row total. A second row containing both suppliers could undo
the change. It can do so only if it has enough clients of the type
whose count has to decrease. We will set aside a few labels where
we can afford to cover all the required types directly. Their
demands determine how much error the other rows can tolerate.
The graph records this information.

\subsection{A graph for the demands of a row}\label{sec:rowgraphs}

We use the following notation for weighted undirected graphs on
the suppliers $\resolved$. Edge weights are nonnegative. We omit
edges of weight zero and add weights on parallel edges. Write
$G+G'$ for the sum of two such graphs and $cG$ for the graph
obtained by multiplying all weights by $c\ge0$. For an edge $e$
oriented from $H$ to $J$, put $b_e=\mathbf e_J-\mathbf e_H$.
Recall that $\mathcal Z(G)$ consists of the vectors
$\sum_e a_e b_e$ with $|a_e|\le w_e$, where $w_e$ is the
weight of $e$ in $G$. In particular,
$\mathcal Z(G+G')=\mathcal Z(G)+\mathcal Z(G')$. Indeed, a
signed amount on an edge of the sum can be divided between its
two copies in proportion to their weights.

For a row with a recorded vector of counts, let $d$ be the
vector of its positive demands, indexed by their suppliers and
extended by zeros. In an ordinary row use the actual demands.
In a flexible row at $i$ use the demands of the recorded cheap
types and give its hub $i$ an \emph{auxiliary} demand equal to
their sum. This coordinate lets us express a change in a cheap
count as a transfer from $i$. It places no restriction on the
number of local clients. Ignore rows with no recorded types.
In both cases the hub $h$ has largest demand. Here $h$ denotes
a supplier, independently of the heights $h_i$.

Put $D=\sum_H d_H$. The graph $F(d)$ has weight
$d_Hd_J/D$ between distinct suppliers $H,J$. Its weighted
degree at $H$ is $d_H(D-d_H)/D\le d_H$. Consequently every
vector in $\mathcal Z(F(d))$ has coordinate sum zero and
absolute value at most $d_H$ at $H$. This is the reason for
our choice of weights.

For a small label $i$ let $G_i$ be the sum of $F(d)$ over
its recorded rows. For a set $\mathcal A$ of small labels put
\begin{equation}\label{eq:reservegraph}
 G_0=\xi\sum_{i\ {\rm small}}G_i,\qquad
 G=G_0+\sum_{i\in\mathcal A}G_i .
\end{equation}
We will use the second sum to correct most of the error. The
small positive coefficient in $G_0$ keeps every relevant pair
of suppliers connected. It leaves a small error to be corrected
by the forest in Section~\ref{sec:forest}.

\subparagraph*{Matrices of the graphs.}
The Laplacian of $G$ is $\sum_e w_e b_e b_e^{\mathsf T}$.
Its quadratic form at $x$ is $\sum_{HJ}w_{HJ}(x_H-x_J)^2$.
Delete one coordinate in each connected component of $G$,
including each isolated vertex. Write $L_G$ for the resulting
matrix, and use the same deletions on the other graphs in a
comparison. Equivalently, set the deleted coordinates of $x$
to zero. The quadratic form shows that $L_G$ is positive
definite. On vectors of coordinate sum zero in each component,
we recover the deleted coordinates by summation. All determinants
and inverses below use this convention. In dimension zero the
determinant is one and the trace is zero. In particular if
$G_0$ has no edges, all the recorded rows of small labels
have just their hub and the guess $\Gamma=\varnothing$
with the zero vectors suffices.

Write $P\preceq Q$ if $x^{\mathsf T}Px\le x^{\mathsf T}Qx$ for
all $x$. We recall two elementary facts we will use. If
$0\prec P\preceq Q$, the eigenvalues of $P^{-1/2}QP^{-1/2}$
are at least one. Thus $\det P\le\det Q$ and
$Q^{-1}\preceq P^{-1}$. Further, if $L_{G'}\preceq cL_G$,
then $\mathcal Z(G')\subseteq c\mathcal Z(G)$, provided $G'$
has no edge between different components of $G$. Indeed, apply
the quadratic form inequality to the indicator of each cut,
subtracting a constant in each component to make the deleted
coordinates zero. The cut test in~\eqref{eq:graph-cut-test}
gives the assertion.

\subsection{Which labels do we set aside?}\label{sec:reserve-set}

Put $\omega=1000b_*k$, where $b_*$ bounds the number of rows
at one label. In a row of hub $h$, let $S(d)$ be the star
joining $h$ to each $J\ne h$ with weight $d_J$. We will use
the following determinant bound to describe the counts in
that row. The constants in this part of the proof are deliberately
loose.

\begin{lemma}\label{lem:activation}
There are disjoint sets $\mathcal A,\mathcal E$ of small labels
with $\sum_{i\in\mathcal A\cup\mathcal E}s_i\le 2\zeta W$
such that the following holds. Let $G$ be given
by~\eqref{eq:reservegraph}. For every graph $\Gamma$ with the
same components and $\tfrac14 L_G\preceq L_\Gamma\preceq 2L_G$,
every recorded row of a small label outside
$\mathcal A\cup\mathcal E$ satisfies
\begin{equation}\label{eq:det-budget}
 \log_2\frac{\det(L_\Gamma+\omega L_{S(d)})}{\det L_\Gamma}
       \le C_* k,\qquad C_*=10^{30}.
\end{equation}
\end{lemma}

\begin{proof}
Include each small label $i$ independently in $\mathcal A$
with probability $p_i=\min\{1,\zeta W/(k s_i)\}$.
Then $\E\sum_{i\in\mathcal A}s_i\le\zeta W$.
The components of $G$ are those of $G_0$ for every outcome.
For $i\notin\mathcal A$ put
$\nu_i=\operatorname{tr}((L_G+L_{G_i})^{-1}L_{G_i})$.
We first show that
\begin{equation}\label{eq:exposure}
 \E\sum_{i\notin\mathcal A}p_i\nu_i
 =\E\sum_{i\in\mathcal A}(1-p_i)
       \operatorname{tr}(L_G^{-1}L_{G_i})\le k .
\end{equation}
Fix all choices except that for $i$. Adding $i$ changes the
matrix on the left, $L_G+L_{G_i}$, into the matrix $L_G$ used
on the right. Each trace therefore occurs with the same multiplier
$p_i(1-p_i)$ in the two conditional expectations. This proves
the equality. For the inequality, the sum of the matrices
$L_G^{-1/2} L_{G_i} L_G^{-1/2}$ over $i\in\mathcal A$ is at most
the identity in the matrix order. Their traces are nonnegative
and sum to at most the dimension, which is at most $k$.

Put every $i\notin\mathcal A$ with $\nu_i>1/p_i^2$ in
$\mathcal E$. For such an $i$ we have
$s_i=\zeta W/(kp_i)<(\zeta W/k)p_i\nu_i$.
By~\eqref{eq:exposure}, $\E\sum_{i\in\mathcal E}s_i\le\zeta W$.
Fix an outcome with the asserted bound on the sum for the two
sets.

Fix $i$ outside these sets. Let $\lambda_j$ be the positive
eigenvalues of $L_G^{-1/2}L_{G_i}L_G^{-1/2}$ and let $r$ be
their number. Since $G$ contains $\xi G_i$, we have
$\lambda_j\le1/\xi$. Diagonalizing the matrix also gives
\[
   \sum_j\frac{\lambda_j}{1+\lambda_j}=\nu_i\le p_i^{-2}.
\]
The graph $G_i$ uses only the suppliers with $q_H\ge r_i/10$
and possibly $i$ itself. Since $\sum_{H\in\resolved}q_H
\le(1+\mu)W$ and $s_i\le W$, we have
$r\le 11W/s_i=11kp_i/\zeta$. Also $p_i\ge\zeta k^{-1/4}$
by the definition of a small label.

We next bound $\sum_j\log_2(1+4\omega\lambda_j)$.
At most $2/p_i^2$ of the eigenvalues exceed one. Their
contribution is at most
$2\sqrt{k}\,\zeta^{-2}\log_2(1+4\omega/\xi)$.
The other eigenvalues sum to at most $2/p_i^2$. Using
$\ln(1+x)\le3x^{1/3}$ for $x\ge0$ and concavity of the cube
root, their contribution is at most
\[
  \frac{3}{\ln 2}(4\omega)^{1/3}r^{2/3}(2/p_i^2)^{1/3}
   \le \frac{3}{\ln 2}(8\omega)^{1/3}(11k/\zeta)^{2/3}.
\]
The first estimate is $O(k)$ since $\log_2 k\le 2\sqrt{k}$
for $k\ge2$. The second is $O(k)$ since $\omega=1000b_*k$.

For a row at this label, $L_{F(d)}\preceq L_{G_i}$.
It follows that
\[
 \frac{\det(L_\Gamma+\omega L_{F(d)})}{\det L_\Gamma}
 \le \frac{\det(L_G+4\omega L_{G_i})}{\det L_G}
 =\prod_j(1+4\omega\lambda_j).
\]
Indeed, the ratio $\det(P+B)/\det P$ increases with the
positive semidefinite matrix $B$ and decreases with the
positive definite matrix $P$. For the latter assertion use
$\det(I+B^{1/2}P^{-1}B^{1/2})$, which equals this ratio by
$\det(I+UV)=\det(I+VU)$.

It remains to pass from the graph $F(d)$ to the star. Put
$u=d-D\mathbf e_h$. Before deleting coordinates the two
Laplacians satisfy
\[
 L_{F(d)}=\operatorname{diag}(d)-dd^{\mathsf T}/D,\qquad
 L_{S(d)}=L_{F(d)}+uu^{\mathsf T}/D .
\]
The identities continue to hold on restricting the matrices
and vectors to the retained coordinates. By Cauchy--Schwarz,
\[
  (u^{\mathsf T}x)^2
  =\left(\sum_{J\ne h}d_J(x_J-x_h)\right)^2
  \le (D-d_h)x^{\mathsf T}L_{S(d)}x .
\]
Hence $L_{S(d)}\preceq(D/d_h)L_{F(d)}\preceq kL_{F(d)}$.
The change in the matrix has rank at most one. After multiplying
on both sides by $(L_\Gamma+\omega L_{F(d)})^{-1/2}$,
the matrix for the star is the identity plus a matrix of rank
at most one. Its largest eigenvalue is at most $k$. Thus the
ratio of the two determinants is at most $k$. Adding $\log_2 k$
to the preceding two estimates gives~\eqref{eq:det-budget}.
For instance, with $b_*=30005$ and $\zeta=10^{-8}$ we have
$\log_2(1+4\omega/\xi)\le 80+25\log_2 k$, which suffices
for the stated $C_*$.
\end{proof}

\subsection{A short description of the graph}\label{sec:shortgraph}

The graph $G$ depends on the optimum. Trying an independent
weight for each of its $\binom{k}{2}$ possible edges would
cost too much. The following argument lets the search try a
shorter description. Random choices in the proof are used only
to show that one of the descriptions tried by the deterministic
search works.

We use the edge sampling rule of Spielman and
Srivastava~\cite{SpielmanS11}. An edge is sampled with probability
proportional to its weight times the effective resistance between
its endpoints. We give the argument since we also need to bound
the number of possible values of each weight.

\begin{lemma}\label{lem:sparse-laplacian}
For the graph in~\eqref{eq:reservegraph}, there is a graph
$\Gamma$ with the same components and at most
$16\lceil k^{3/2}\rceil$ edges such that
$\tfrac14 L_G\preceq L_\Gamma\preceq 2L_G$.
Its positive weights can be chosen to be powers $2^a$ with
integer $|a|\le 200\lceil\log_2(2kn)\rceil$.
\end{lemma}
\begin{proof}
Let $r$ be the dimension of $L_G$. For $r=0$ take the empty
graph. Otherwise, for a positive edge $e$ of weight $w_e$ put
$v_e=\sqrt{w_e}L_G^{-1/2}b_e$. Since
$\sum_e v_e v_e^{\mathsf T}=I_r$, the numbers
$p_e=\norm{v_e}^2/r$ sum to one. In our reduced coordinates the
effective resistance is $b_e^{\mathsf T}L_G^{-1}b_e$, so
$p_e=w_e b_e^{\mathsf T}L_G^{-1}b_e/r$. Sample an edge with these
probabilities and put $X=v_e v_e^{\mathsf T}/p_e$. Then
$\E X=I_r$ and $X$ has one nonzero eigenvalue, equal to $r$.

Take $m'=16\lceil k^{3/2}\rceil$ independent samples, and
write $Y_j=X_j-I_r$. We show that some outcome has
$\norm{\sum_j Y_j/m'}_{\rm op}<1/2$, where the norm is the
largest absolute eigenvalue. We have $\E Y_j=0$,
$\E Y_j^2=(r-1)I_r$ and
$\operatorname{tr}(Y_j^4)=(r-1)^4+r-1\le r^4$.
On expanding the trace of the fourth power of the sum, a term
with an index appearing just once has expectation zero.
For two distinct indices occurring twice each, every ordering
has expected trace at most $r^3$. Indeed,
$\E\operatorname{tr}(Y_i^2Y_j^2)=r(r-1)^2$ by independence.
Cyclic permutation under the trace and
$|\operatorname{tr}(ABAB)|\le\operatorname{tr}(A^2B^2)$ for
symmetric matrices give the other orders. The last inequality
is Cauchy--Schwarz for the entries of $AB$ and its transpose.
Consequently
\[
 \E\operatorname{tr}\left(\left(\frac1{m'}\sum_jY_j\right)^4\right)
 \le\frac{r^4}{(m')^3}+\frac{3r^3}{(m')^2}<\frac1{16}.
\]
Some outcome has the required norm, since the trace is the
sum of the fourth powers of the eigenvalues.

Give each sampled copy of $e$ weight $w_e/(m'p_e)$ and add
the weights of repeated edges. Undoing the multiplication by
$L_G^{-1/2}$ shows that the new Laplacian lies between
$L_G/2$ and $3L_G/2$. The lower bound keeps each component
connected. Round each positive weight down to a power of two,
losing at most a factor of two. Every positive weight of $G$
was at least $\xi/(2n)$, since the demands are integers and
each row including its auxiliary coordinate has sum at most $2n$.
Thus a sampled copy had weight at least $\xi/(2nm')$.
The sum of all weights of $G$ is at most $2n$, by summing
the row demands. The upper comparison applied to single-vertex
cuts bounds each sampled edge weight after addition by $3n$.
These bounds give the stated range of exponents.
\end{proof}

\subsection{Enumerating the vectors for one row}\label{sec:rowcover}

The search now knows a trial graph $\Gamma$, the suppliers in
one row and its hub $h$. We prove that the determinant estimate
gives a short list of guesses for the vector of this row. Two
steps are needed. We first describe a box containing the vector.
The sides of this box can have very different lengths. We then
cover the box by translates of $\mathcal Z(\Gamma)$ so that
the error is small on every cut simultaneously.

\begin{lemma}\label{lem:cover}
Given a graph $\Gamma$ of the form in
Lemma~\ref{lem:sparse-laplacian}, a hub $h$ and a set of
other suppliers in its component, we can construct a list
of $2^{O(k)}$ rational vectors in time
$2^{O(k)}|\mathcal I|^{O(1)}$. For every demand vector on
these suppliers satisfying~\eqref{eq:det-budget}, some vector
$c$ on the list satisfies
\begin{equation}\label{eq:cover}
        \omega\sum_{J\ne h}d_J(\mathbf e_J-\mathbf e_h)-c
              \in\mathcal Z(\Gamma).
\end{equation}
The construction does not use the demands.
\end{lemma}

\begin{proof}
Work in the reduced coordinates. We restore the deleted ones
by requiring sum zero in each component. If there are no other
suppliers, use just the zero vector. Otherwise, order them
as $J_1,\ldots,J_l$ and put $b_j=\mathbf e_{J_j}-\mathbf e_h$.

\subparagraph*{Describing the box.}
Start with $A_0=L_\Gamma$. At step $j$ let $u_j$ be the largest
power of two at most $1/(b_j^{\mathsf T}A_{j-1}^{-1}b_j)$.
Guess a nonnegative integer $m_j$ and put
$A_j=A_{j-1}+m_j u_j b_jb_j^{\mathsf T}$.
For the correct guess take $m_j=\lfloor\omega d_{J_j}/u_j\rfloor$.
The determinant is multiplied by
$1+m_j u_j b_j^{\mathsf T} A_{j-1}^{-1}b_j$. This follows by
factoring out $A_{j-1}^{1/2}$ and using the one possible
nonzero eigenvalue of a rank-one matrix. Thus
\[
 \prod_{j=1}^l(1+m_j)
 \le 2^l\frac{\det A_l}{\det A_0}
 \le 2^{(C_*+1)k}
\]
on the correct guesses, since $A_l\preceq
L_\Gamma+\omega L_{S(d)}$. Enumerate just the tuples satisfying
this product bound. They have descriptions of $O(k)$ bits.
For example, write the length of the binary expansion of $m_j+1$
in unary and then write the expansion. This also accounts for
zero guesses.

For each tuple put $a=\sum_j m_j u_j b_j$ and
$B=\{\sum_j t_j b_j:0\le t_j\le u_j\}$.
The vector on the left of~\eqref{eq:cover} before subtracting
$c$ belongs to $a+B$ for the correct tuple. Rounding its
coordinates separately and using $a$ alone could give too much
error on a cut. We next show how to refine this choice.

\subparagraph*{How many translates suffice?}
Write $Z=\mathcal Z(\Gamma)$ in the reduced coordinates and
let $r$ be its dimension. For any graph $J$ with these
components the volume of $\mathcal Z(J)$ is $2^r\det L_J$.
We include the verification. The set is the sum of the line
segments $[-w_e b_e,w_e b_e]$. By the volume formula for
zonotopes~\cite[Corollary~3.4]{GoverK10}, the volume of a sum
of segments is the sum, over all choices of $r$ segments, of
the absolute determinants of their displacement vectors. Here
the displacement of each segment is $2w_e b_e$, which accounts
for the factor $2^r$. To see the formula directly,
add the segments one by one. Adding a segment of length $l'$
increases the volume by $l'$ times the $(r-1)$-dimensional
volume of the orthogonal projection of the previous sum onto
the perpendicular hyperplane. This follows by looking at the
interval along each line parallel to the segment. Induction
on the dimension and the number of segments now gives the
formula, starting with lengths in dimension one. The terms
from the projection are precisely the determinants using the
new segment, by expanding in its direction.

Every square minor of the oriented incidence matrix is zero,
one or minus one. Expand at a column with at most one nonzero
entry, or observe that the rows sum to zero if every column
has two nonzero entries. Hence the absolute determinants for
the columns $b_e$ equal their squares. Applying the
Cauchy--Binet formula to the matrix with columns
$\sqrt{w_e}b_e$ and its transpose proves the volume identity.

Add to $\Gamma$ a star of weights $u_j$ along $b_j$.
The set of possible imbalances in this graph contains $B+Z$.
Moreover,
\[
 \det\left(L_\Gamma+\sum_j u_j b_jb_j^{\mathsf T}\right)
 \le \det\left(A_l+\sum_j u_j b_jb_j^{\mathsf T}\right)
 \le 2^l\det A_l
 \le 2^{(C_*+2)k}\det L_\Gamma .
\]
For the second inequality, when adding the $j$th term to
$A_l$ and the previously added terms, the current matrix is
at least $A_{j-1}$. Thus its determinant increases by a
factor of at most two. The last inequality uses
$\det A_l/\det A_0\le\prod_j(1+m_j)$, which holds for every
enumerated tuple. It follows that if points of $B$ have
pairwise differences outside $Z/4$, their number is at most
$8^r 2^{(C_*+2)k}$. Indeed, the translates of $Z/8$ at these
points are disjoint and are contained in $B+Z$.

\subparagraph*{Constructing the cover.}
Use the norm with unit ball $Z$. This is a norm since $Z$
is convex, centrally symmetric and full dimensional in the
reduced coordinates. Let $V_B$ consist of the at most $2^l$
sums using either $0$ or $u_j b_j$ at each index. Start with
$D_0=\{0\}$. From $(D_{a'}+V_B)/2$ greedily keep a maximal
set $D_{a'+1}$ of points whose pairwise differences lie outside
$Z/4$. We can test this by~\eqref{eq:graph-cut-test}.
All points stay in $B$, so the preceding bound applies at
every step.

If every point of $B$ has distance at most $R_{a'}$ from
$D_{a'}$, we may take $R_{a'+1}=R_{a'}/2+1/4$. Indeed every
point of $B$ has the form $(v+x)/2$ with $v\in V_B$ and
$x\in B$, by considering the two halves of each interval.
Approximate $x$ by a point of $D_{a'}$ and use maximality in
the greedy choice. We can start with
$R_0=(\sum_j u_j)/w_{\min}$, where $w_{\min}$ is the least
positive weight of $\Gamma$. To see this, send each amount
$t_j$ from $h$ to $J_j$ on a path in $\Gamma$. The total
absolute amount on any edge is at most $\sum_j u_j$.

It takes $O(1+\log(1+R_0))$ steps to get $R_{a'}\le1$.
Return $a+D_{a'}$ for each enumerated tuple. This gives
\eqref{eq:cover}.

\subparagraph*{Bit lengths.}
Each $u_j$ is at most the weighted degree of $J_j$ in $\Gamma$.
Indeed, by Cauchy--Schwarz for $A_{j-1}$,
$1/(b_j^{\mathsf T}A_{j-1}^{-1}b_j)\le x^{\mathsf T}A_{j-1}x$
for any $x$ with $b_j^{\mathsf T}x=1$. Use the indicator of
$J_j$, translated by a constant on its component if needed.
No earlier star edge meets $J_j$. For the reverse bound, a
path from $h$ to $J_j$ in $\Gamma$ gives
$(b_j^{\mathsf T}x)^2\le(k/w_{\min})x^{\mathsf T}A_{j-1}x$
by Cauchy--Schwarz. Take $x=A_{j-1}^{-1}b_j$ to get
$u_j\ge w_{\min}/(2k)$. The range of weights gives
$\log(1+R_0)=O(\log(2kn))$. The matrices have dyadic entries
of bit length polynomial in $k$ and $\log(2n)$. Exact
elimination, or computing ratios of minors, suffices to choose
the powers of two. The repeated halvings add only
$O(\log(2kn))$ bits. The bounds on the numbers of tuples and
kept points give the claimed time.
\end{proof}

\section{Balancing the counts at all suppliers}\label{sec:forest}

We now finish choosing the lists for Theorem~\ref{thm:eu-upper}.
We first explain which individual counts to protect. We then
show how to choose one request per label so that we can restore
the balance equations~\eqref{eq:balance}. We will use the same
forest to keep track of the payments for the radii in
Section~\ref{sec:epay}.

\subsection{The changes that preserve a row total}\label{sec:typeforest}

For now fix a located label $i$. In an ordinary row the
hub receives the row total less the sum of the nonhub counts.
In the flexible row each counted far client subtracts one
from the contribution at $i$ and adds one at its supplier.
Thus, if row $j$ has total $m$ and nonhub counts $m_T$,
it contributes
\begin{equation}\label{eq:rowprojection}
 m\mathbf e_{H_j}+
   \sum_{T\ {\rm nonhub\ in}\ j}
      m_T(\mathbf e_{H(T)}-\mathbf e_{H_j})
\end{equation}
to the supplier totals. Here all far types in a flexible row
are nonhub types. This formula includes the free types.
With the original demands it counts exactly the clients
associated with each supplier in Section~\ref{sec:commonhall}.

Write $y(T)$ for a corrected count of a far type, taking it
to be zero if the demand is zero. In an ordinary row the
corrected total is the sum of the corrected counts. In a
flexible row the difference between its total and its far
counts contributes at $i$ as in~\eqref{eq:rowprojection}.
Let $\ell_i$ be the sum of the corrected row totals at $i$
and $y_{iH}$ the sum of the far counts with supplier $H$. At fixed and remote
labels keep $\ell_i=N_i$ and $y_{iH}=d_{iH}$. Fixed labels
have no far clients. After including these unchanged
contributions, the coordinate at a supplier $H$ is
$\ell_H-y_H+\sum_i y_{iH}$. Preserving it gives exactly
\eqref{eq:balance}, since all clients have a type. We do
not require the contribution $\ell_H-y_H$ of the local
clients alone to be nonnegative.

\subparagraph*{The protected counts.}
For every recorded nonhub type $T$ with positive demand, draw
an edge from $H_j$ to $H(T)$ of weight $d(T)$. Call it a
\emph{type edge} and remember the label and row it belongs to.
Its unit change increases that count by one, leaving the row
total fixed. It has precisely the effect of its directed
edge in~\eqref{eq:rowprojection}. Include the type edges of
\emph{all} located labels, even those we may make direct.
We never change a free nonhub count, so we draw no edge for
it. The graph here records one possible correction per type.
It is different from the guessed graph $\Gamma$, which
describes the combined error that we can tolerate.

Scan the type edges in nonincreasing order of weight,
ignoring directions. Keep an edge when its endpoints are
in different components of the edges already kept. Break
ties by a fixed order of the edge identifiers. Protect the
nonhub types of the kept edges. There are at most $k-1$ of
them. In a small-label request we guess these flags for the
labels involved and the corresponding individual bins. The
other labels' flags need not be known. The search only checks
that at most $k$ nonhub bins are requested at small labels
in the whole trial. At large labels all recorded counts
already have bins.

We will add more edges to this graph later. In a new scan,
using the same relative order of type edges, a previously
rejected type edge is still rejected. Its endpoints were
joined by a path of earlier type edges. When the new scan
reaches this edge, the endpoints of each edge of that path
are already connected, whether the edge itself was kept
or rejected. This proves that all the type edges used by
the final forest have been protected. In particular the
choice of the protected counts does not depend on the
outcome of a list request.

\subsection{When can we complete the solution?}\label{sec:batch}

Recall that we are following the consistent step of
Section~\ref{sec:echoices} at which none of the single moves
gives the required progress. Use the sets $\mathcal A,\mathcal E$
of Lemma~\ref{lem:activation},
and the graph $\Gamma$ of Lemma~\ref{lem:sparse-laplacian}
for the resulting $G$. Make the labels in
$\mathcal A\cup\mathcal E$ direct. At each remaining small
label choose for every recorded row a vector satisfying
\eqref{eq:cover}. These choices occur in the search by
Lemmas~\ref{lem:activation} and~\ref{lem:cover}. Together
with the correct protected bins, they admit the original
demands at $o_i$. Use the correct individual bins at the
large labels. Fix the same region choices for every request
at a label, including all its reserve lists. These choices
require only the native ball to meet the same regions as
the original ball. They do not require the intersection sizes
to agree.

Follow the requests of Section~\ref{sec:pivots} separately
at each of these labels. Stop at the first hitting set
containing an object marked by $o_i$, if such a set occurs.
Until then the requests are complete and the pivot choices
and correct gap bins preserve the original witness. This
follows inductively from Lemma~\ref{lem:lists} and
\eqref{eq:pin}. A stopped label must be small, by the
assumption about single moves. Let $\mathcal B$ be the
set of stopped labels.

If $|\mathcal B|\ge g_*$, take one such object at every
label in $\mathcal B$. All these requests use the same
order and graph. Each sequence of requests at a label uses
only the guesses of that label once the order and graph
are given. Thus the search tries these objects together without
guessing requests at any other label. In particular a hit
on an early list needs only the prefix ending at that list,
even if it is incomplete. At each
label choose the correct move from the object. Fixings
are consistent since the original facilities are distinct,
and all proxy improvements hold for the old proxies. This
gives a consistent call making progress at every label
of $\mathcal B$.

Otherwise make the labels of $\mathcal B$ direct as well.
Since $|\mathcal B|<\zeta k^{3/4}$ and each has
$s_i\le W/k^{3/4}$, the final set $\mathcal A^+$ of
direct labels satisfies
\begin{equation}\label{eq:direct-cost}
           \sum_{i\in\mathcal A^+}s_i\le3\zeta W .
\end{equation}
Their capacity lists are complete. We keep $G$ and all type
edges unchanged. In particular only the original set
$\mathcal A$ contributes the second sum in
\eqref{eq:reservegraph}. For the remainder of the proof
assume this completion case. Call the located labels outside
$\mathcal A^+$ \emph{regular labels}. They have complete
sequences of requests.

\subsection{The forest that also accounts for row totals}
\label{sec:jointforest}

Take the graph of type edges and add a vertex $\bot$, for
the dummy row $0$ at every regular label. Put $H_0=\bot$.
At a regular label add each positive-weight edge $(p,u)$
of the tree in Section~\ref{sec:rowtree} as an edge from
$H_p$ to $H_u$ with the same weight. Call it a \emph{row
edge}. Its unit change increases the total at $u$ by one
and decreases the total at $p$ by one. Keep the nonhub
counts fixed. Ignore row $0$ in the actual load and give
$\bot$ the negative of the sum of the other supplier
coordinates. As for a type edge, a unit change adds one
at the head and subtracts one at the tail. There are no
row edges at a direct label.

Scan all edges in nonincreasing order of weight as before,
keeping the relative order of type edges. This gives a
maximum-weight spanning forest. Call its edges selected.
For every edge $e$ its endpoints are joined in the forest
by a path of edges of weight at least its own. Indeed, this
holds when we scan $e$, whether we select it or not.
The path of a loop is empty.

Root the component of $\bot$ at $\bot$ and each other
component at any vertex. Call the child of a selected edge
its \emph{payer}. All payers are compact labels and each pays
for at most one edge. These roots are independent of the
directions used to describe the changes in counts.

\subparagraph*{Which list do we use?}
At each regular label order its row edges $(p,u)$ by
increasing $u$. If none was selected, use the final list.
Otherwise let $(p,t_0)$ be the first selected row edge and
use the list saved at $p$. We make this choice before
choosing entries. Figure~\ref{fig:tree} illustrates the rule.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={circle,draw,inner sep=1.5pt,minimum size=14pt,font=\small},
  lab/.style={draw=none,rectangle,font=\small}]
\node (n0) at (0,0) {0};
\node (n2) at (3,0) {2};
\node (n5) at (7,0) {5};
\node (n6) at (9.5,0) {6};
\node (n1) at (1.5,-1) {1};
\node (n3) at (4.2,-1) {3};
\node (n4) at (5.6,-1) {4};
\draw (n0) -- node[lab,above] {$\sigma_0$} (n2);
\draw (n2) -- node[lab,above] {$\sigma_2$} (n5);
\draw[emphasisred,line width=1.6pt] (n5) -- node[lab,above] {$\sigma_5$} (n6);
\draw (n0) -- node[lab,below left] {$d_1$} (n1);
\draw[emphasisred,line width=1.6pt] (n2) -- node[lab,left] {$d_3$} (n3);
\draw (n2) -- node[lab,above right] {$d_4$} (n4);
\end{tikzpicture}
\caption{A count tree with pivots $0,2,5,6$ and skipped rows $1,3,4$.
The thick edges $(2,3)$ and $(5,6)$ are selected. Since $(2,3)$
comes first, we use the list saved at pivot~2. Relative to the raw
witness, the load and the total of row~1 stay the same. The total
of row~2 may decrease. Only rows~3 and later can exceed their raw
totals. Individual type counts may change even when the row total
stays the same.}
\label{fig:tree}
\end{figure}

\subsection{Correcting the counts simultaneously}\label{sec:joint-correction}

Consider any entries of the chosen lists. At a regular label
put $x(T)=x^0(T)$ in an ordinary recorded row and
$x(T)=(1-\xi)x^0(T)$ for a recorded cheap type. Section~\ref{sec:egrid}
will show that we can keep at least this many clients of each
cheap type without any overlap with the other chosen entries.
Use $x(T)=0$ for free types and at direct labels. The numbers
$x_j$ at a regular label remain the raw row totals.

It is important to bound the right quantity here. For example,
a row of demands $(4,1,1)$ and a row of counts $(4,0,2)$ have
the same total and the same hub count. Only one additional
client of the second type would be needed to restore the
first vector. More generally, the individual counts can be
far from their demands. If $x(T)$ clients are already
available, we need to pay only for a positive difference
$y(T)-x(T)$. The next lemma bounds these differences.

\begin{lemma}\label{lem:forest}
There are nonnegative loads and far counts satisfying
\eqref{eq:balance}, with $\ell_i=N_i$ at direct, remote
and fixed labels. At each regular label the load is at most
the raw total. The following properties hold.
\begin{enumerate}
\item At a regular label with no selected row edge all row
totals are the raw totals. If $(p,t_0)$ is its first selected
row edge, only rows $u\ge t_0$ can exceed their raw totals.
Each earlier positive index except $p$ keeps its raw total.
If $p>0$, row $p$ can only decrease and the load is the raw total.
\item For each recorded type at a regular label,
$|y(T)-x(T)|\le d(T)$. A recorded nonhub type whose edge is
not selected keeps its count $x(T)$.
\item At a direct label and for every free type we have
$0\le y(T)\le 2d(T)$.
\end{enumerate}
The loads and counts need not be integral. The matching
argument in Section~\ref{sec:hall-test} is why this suffices.
\end{lemma}
\begin{proof}
We start with the demands. We first correct the changes inside
the rows, then include changes in the row totals and restore
all supplier coordinates. Finally we verify the loads and the
bounds on individual counts.

\subparagraph*{The error inside a row.}
At every regular label change each recorded nonhub count
from $d(T)$ to $x(T)$, keeping the row total fixed. At large
labels this is a change of absolute value at most $2\xi d(T)$
by the individual bins. At small labels we split the change
into two parts. For an ordinary recorded row the change in
the supplier vector is $u_j(x^0)-u_j(d)$. For a flexible
row the change is
\[
   (1-\xi)\bigl(u_j(x^0)-u_j(d)\bigr)-\xi u_j(d).
\]
Set the last term aside. It contributes a coefficient
$-\xi d(T)$ per recorded cheap type. Using the same fraction
$1-\xi$ at every cheap type is useful even if the number of
clients we can actually keep is larger.

Sum the remaining vector changes over the recorded rows
of the small regular labels and call the sum $z^*$. There
are at most $b_* k$ such rows. By~\eqref{eq:raw-graph},
\eqref{eq:cover} and the cut comparison for $\Gamma$,
\begin{equation}\label{eq:joint-error}
 z^*\in \frac{2b_* k}{\omega}\mathcal Z(\Gamma)
      \subseteq\frac{4b_* k}{\omega}\mathcal Z(G)
      \subseteq\frac1{100}\mathcal Z(G).
\end{equation}
This inclusion concerns the sum of the changes. In particular
we need only one choice of signed amounts on $G$.

\subparagraph*{Using the labels in $\mathcal A$.}
Split these signed amounts over the summands of
\eqref{eq:reservegraph} and then over their rows, in
proportion to the edge weights. For a row of demand vector
$d$, let $a$ denote the resulting imbalance from its copy
in the second sum of~\eqref{eq:reservegraph}, and let $a^0$
denote the imbalance from its copy in $G_0$. Take missing
copies to give zero. Both vectors have sum zero. The degree
bound for $F(d)$ and~\eqref{eq:joint-error} give
\begin{equation}\label{eq:row-share}
         |a_H|\le d_H/100,\qquad |a_H^0|\le\xi d_H/100 .
\end{equation}
The sum of $a+a^0$ over the rows is exactly $z^*$.
A zero-sum vector $v$ on a row of hub $h$ equals
$\sum_{H\ne h}v_H(\mathbf e_H-\mathbf e_h)$. Thus at each
label of $\mathcal A$ we can cancel its vector $a$ by
subtracting $a_{H(T)}$ from every recorded nonhub count in
the row. For an ordinary row this automatically changes the hub by
$\sum_{H\ne h}a_H=-a_h$, since the row total stays fixed. For a flexible row the coordinate
at $i$ is accounted for by~\eqref{eq:rowprojection}.

We have now made all changes inside the rows except for the
final forest correction. Their \emph{net} effect on the
supplier vector can be written as a sum of type edges with
coefficients $r_e$. Use $a^0_{H(T)}$ from the corresponding
row, and add the small changes set aside above, including the
changes at large labels. In particular
\begin{equation}\label{eq:tiny-type}
                       |r_e|\le 3\xi w_e
\end{equation}
on an edge of weight $w_e=d(T)$. We use this representation
only to cancel the remaining imbalance. We do not apply
$r_e$ as another change to the type.

\subparagraph*{Including the row totals.}
Fix a regular label. For each edge $e=(j,u)$ of its row tree,
let $a_{ju}$ be the raw coefficient in~\eqref{eq:rowcoef} and
let $r_e$ be the coefficient we apply. If $(p,t_0)$ is the
first selected row edge, set $r_e=a_{ju}$ for $u<t_0$ and
$r_e=0$ for $u\ge t_0$. If no row edge was selected, set
$r_e=a_{ju}$ on the whole tree.

Suppose we use $a_{ju}$. If $u$ was skipped, its bin gives
$|a_{ju}|\le\xi d_u=\xi w_e$. If $u$ is the next pivot after
$j$, the chosen list comes after the request at $j$. Indeed,
we use either the final list or the list at $p$. In the latter
case $j<u\le p$, since all rows strictly between $p$ and $t_0$
were skipped. Hence~\eqref{eq:step} gives
$|a_{ju}|\le(b+1)\xi w_e$.

Thus every edge of weight zero has $r_e=0$, which justifies
omitting these edges in Section~\ref{sec:jointforest}. For
$u\ge t_0$ we set $r_e=0$ even if the raw coefficient $a_{ju}$
is nonzero. Together with~\eqref{eq:tiny-type} this gives,
on every edge,
\begin{equation}\label{eq:smallcoef}
                         |r_e|\le L\xi w_e .
\end{equation}

\subparagraph*{Restoring balance.}
For each edge $e$ with coefficient $r_e$, send the opposite
change along the forest path joining its endpoints. Use the
sign on each path edge that accomplishes this change.
At internal vertices the changes cancel, and at the endpoints
they cancel the contribution of $r_e$. A loop needs no
correction. The resulting supplier vector is the original
one, so~\eqref{eq:balance} holds. We add all signed changes before interpreting the counts.
In particular, we do not need the intermediate vectors to
be feasible assignments.

There are fewer than $L$ edges, since a label has at most
$2k$ recorded types and at most $k+1$ rows. Every path using
a selected edge $f$ comes from an edge of weight at most
$w_f$. The sum of the absolute changes routed on $f$ is at
most $L^2\xi w_f$ by~\eqref{eq:smallcoef}. Write $\pi_f$
for the signed total of these changes, with $\pi_f=0$ on
unselected edges.

\subparagraph*{Verifying the loads.}
Type edges leave row totals unchanged. At a label with no
selected row edge the tree identity of Section~\ref{sec:rowtree}
therefore gives the raw row totals. If $(p,t_0)$ was the
first selected row edge, consider the totals just before
routing on the forest. Every row before $t_0$ other than
$p$ has kept all its incident coefficients. Each row from
$t_0$ onwards has kept none. At $p$, including the dummy
row when $p=0$, the change from the raw value is
\[
 S_{t_0-1}(x)-S_{t_0-1}(d)
 = S_p(x)-S_p(d)-\sum_{p<u<t_0}(x_u-d_u).
\]
The selected edge has positive weight, so $\sigma_p>0$.
The rows strictly between $p$ and $t_0$ were skipped and
have demand less than $\sigma_p$. The score of the chosen
entry is at least $f_p(d)+\sigma_p$. Hence the displayed
difference is at most $-(1-b\xi)\sigma_p$ for $p>0$ and
at least $(1-b\xi)\sigma_p$ for $p=0$.

The only selected row edges touching a row before $t_0$
leave $p$. Indeed, $t_0$ is a child of $p$, and every row
strictly between them is a skipped leaf. Earlier pivots have
all their children at or before $p$. By Section~\ref{sec:rowtree},
each selected row edge leaving $p$ has weight at most $\sigma_p$.
There are at most $b$ such edges, so routing changes the total
at $p$ by at most $bL^2\xi\sigma_p$ in absolute value.
This is less than $(1-b\xi)\sigma_p$. If $p>0$,
row $p$ can only decrease and the dummy row is unchanged.
If $p=0$, the dummy row increases, so the load decreases.
This proves the first assertion and the upper bound by
the raw load. At direct labels there were no changes in
row totals. At fixed and remote labels we have kept $N_i$.
The capacity lists, native lists and original capacities give
enough places at these labels. The constraint on the raw
total gives enough places at every regular label.

\subparagraph*{Checking individual counts.}
Each row edge has weight at most the demand of either nondummy
endpoint. Thus a corrected total $\widehat x_j$ differs from
$d_j$ by at most $2L^3\xi d_j$. In particular the totals and
loads are nonnegative. At a regular label a recorded nonhub
type has $y(T)=x(T)+\pi_e$. If the edge is selected, its
individual bin was required. Even after the reduction at a
cheap type we have
$x(T)\ge(1-\xi)^2d(T)\ge d(T)/2$.
Thus $y(T)\ge0$ and $|y(T)-x(T)|\le L^2\xi d(T)$.
For an unselected edge the count is unchanged, even when
$x(T)=0$.

For the hub type $T_0$ of a recorded ordinary row at a
regular label, subtract the nonhub counts from the row
total. This gives
\[
 y(T_0)-x(T_0)
   =\widehat x_j-x_j-\sum_{T\ne T_0\ {\rm in}\ j}\pi_{e(T)},
\]
where $e(T)$ is the type edge of $T$. Its absolute value is
at most $(2L^3+1+L^2)\xi d_j<d(T_0)/2$, since
$d_j\le k d(T_0)$. The hub had an individual bin, so the
corrected count is nonnegative. This is where we need to
protect the hub, even if no type edge of its row was selected.

At a direct label the first correction in a recorded row
changed each actual count by at most a hundredth of its
demand by~\eqref{eq:row-share}. Routing changes a nonhub by
at most $L^2\xi d(T)$ and an ordinary hub by at most
$L^2\xi d_j\le k L^2\xi d(T_0)$. Hence the resulting counts
are between zero and twice the demands. Free counts are
unchanged except possibly at the hub of a row of free types.
There the difference from its demand is at most
$2L^3\xi d_j\le 2kL^3\xi d(T_0)$. A flexible row has no
actual hub count to check. This proves the lemma.
\end{proof}

The search guesses $\Gamma$ and the list requests, including
the protected bins. It does not need $G$, the selected edges
of the final forest or the corrected counts. It tests the resulting centers
and budgets by matching.
\section{How many clients can two chosen centers share?}\label{sec:egrid}

We have chosen one complete list for each unfixed label.
The separate reserve lists are used for counting only. We
still have to choose an entry for each unfixed label. Suppose two
entries share $w$ saved clients supplied by $H$. If one of the
two centers reaches at least $Lw$ additional clients of $T_H$
outside $X$, then~\eqref{eq:incoming} will bound this loss
whenever we need to count it. We show how to choose entries
that have this property. The proof gives the constant
$\alpha=\sqrt{2+\sqrt2}$ of Theorem~\ref{thm:eu-upper}.
The rows below index entries of a list. They are unrelated to
the rows of counts in Section~\ref{sec:ecount}.

\subsection{An array of common clients}\label{sec:array}

Recall the example in Figure~\ref{fig:grid}. Each point in the
array is close to both its row center and its column center.
We need to know how far it can be from the other centers.
We allow different numbers of rows and columns. This freedom
will be important when one of the two radii can be increased
slightly. Figure~\ref{fig:array} illustrates the average on
the row side.

\begin{lemma}\label{lem:array}
Let $p_{ab}$, $a\in[l]$, $b\in[l']$, be an array of points.
Suppose each point is at distance at most $s$ from its row
center $u_a$ and at most $s'$ from its column center $v_b$.
For the rows write
\[
 D_R=\frac1{l^2l'}\sum_{a,b,j}\norm{p_{ab}-u_j}^2,\qquad
 P_R=\frac1l\sum_j\norm{u_j-\bar u}^2,\qquad
 \bar u=\frac1l\sum_j u_j .
\]
Define $D_C,P_C$ analogously on the column side. Either both
inequalities
\begin{equation}\label{eq:averages}
 D_R\le (2+\sqrt2)s^2,\qquad D_R\le s^2+2s\sqrt{P_R}
\end{equation}
hold or both hold for the columns with $s'$ in place of $s$.
\end{lemma}

\begin{proof}
Translate the points and centers so that the mean of the array
is zero. Let $u'_a,v'_b$ be the means of row $a$ and column
$b$. Write $V$ for the mean of $\norm{p_{ab}}^2$, and $R,C$
for the means of $\norm{u'_a}^2$ and $\norm{v'_b}^2$.
Expanding a sum of squares gives
\[
 0\le \frac1{ll'}\sum_{a,b}\norm{p_{ab}-u'_a-v'_b}^2=V-R-C .
\]
Indeed, the mean inner product of $u'_a$ and $v'_b$ is zero.
Averaging $p_{ab}$ first within its row or column gives the
two other cross terms.

Suppose $R\le V/2$. If this fails, $C\le V/2$ and we use the
same argument with the sides exchanged. Let $D_0$ be the mean
squared distance of the points to their own row centers. Then
$D_0\le s^2$ and $D_R=V+l^{-1}\sum_j\norm{u_j}^2\ge V+P_R$.
Since $\sum_a u'_a=0$, Cauchy--Schwarz gives
\begin{equation}\label{eq:arraycov}
 D_R-D_0=\frac2l\sum_a\ip{u'_a}{u_a-\bar u}
   \le2\sqrt{R P_R}\le\sqrt{2V P_R}\le D_R/\sqrt2 .
\end{equation}
Thus $D_R\le s^2/(1-1/\sqrt2)=(2+\sqrt2)s^2$.
The row mean minimizes the sum of squared distances within
its row, so $V-R\le D_0\le s^2$. Substituting
$R\le V-R\le s^2$ in the first inequality of~\eqref{eq:arraycov}
gives the second bound.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,x=.83cm,y=.71cm]
  \foreach \i in {0,1,2,3}{
   \node[cap vertex,cap blue,minimum size=5.1mm] (r\i) at (-.8,3.5-\i)
      {$u_{\the\numexpr\i+1\relax}$};
   \node[cap vertex,cap red,minimum size=5.1mm] (s\i) at (.5+\i,4.84)
      {$v_{\the\numexpr\i+1\relax}$};
  }
  \path[fill=capblue!10] (0,2) rectangle (4,3);
  \path[fill=capred!11] (2,0) rectangle (3,4);
  \draw[step=1,black!30] (0,0) grid (4,4);
  \foreach \x in {.5,1.5,2.5,3.5}
    \foreach \y in {.5,1.5,2.5,3.5} \node[cap dot] at (\x,\y) {};
  \draw[capblue,line width=.9pt] (0,2) rectangle (4,3);
  \draw[capred,line width=.9pt,dashed] (2,0) rectangle (3,4);
  \node[fill=white,draw=capink,rounded corners=1pt,inner sep=2pt] (p) at (2.5,2.5) {$p_{23}$};
  \draw[capblue,thick] (r1)--(p);
  \draw[capred,thick] (s2)--(p);
  \draw[capgray,dashed,thick] (r3)--(p);
  \node[anchor=west,align=left,text width=6.8cm] at (5.1,2.14)
   {The point $p_{23}$ is native at $u_2$ and $v_3$.
    The dashed segment joins it to a different row center $u_4$.\\[5pt]
    In $D_R$ we average over all row centers, including $u_2$.
    Thus a fraction $1/l$ of the terms use the point's own row.};
\end{tikzpicture}
\caption{An array of shared clients. The positions in the array
indicate membership in the saved sets. The lengths in the
diagram do not represent Euclidean distances.}
\label{fig:array}
\end{figure}

\subsection{Obtaining the array from the lists}\label{sec:badpairs}

We use the idea of dependent random choice~\cite{FoxS11}.
Suppose we sample rows and keep only columns joined to every
sampled row. If the density of the pairs we want is $p$, then
sampling $l$ rows leaves an expected fraction at least $p^l$
of the columns. The exponent is the number of sampled rows,
irrespective of the number of columns we want afterwards.
We exploit this in two ways. If one list permits a shorter
side of the array, we sample that side first. If both sides
have to be long, very few suppliers can occur on either list.
We will then count the bad pairs for all suppliers together.

Set $\beta=1.8455$. Recall that $\mathcal D$ consists of
the medium labels of height at least $6/5$. Define
$\mathcal D_1=\{i\in\mathcal D:s_i>W/u_*\}$.
Use side length $t$ for labels of $\mathcal D_1$ and $t'$
for all other labels, as in~\eqref{eq:eparams}. For a medium
label let
\begin{equation}\label{eq:medium-base}
 b_i^0=
 \begin{cases}
   \beta r_i & 1<h_i<6/5,\\
   (\alpha+u_*\delta)s_i & i\in\mathcal D\setminus\mathcal D_1,\\
   (\alpha+\delta)s_i & i\in\mathcal D_1 .
 \end{cases}
\end{equation}
Increasing the middle budget by up to $u_*\delta s_i$ above
$\alpha s_i$ costs at most $\delta W$ per label. This lets
us use the shorter side even when the height is at least $6/5$.

For a position $a$ of the chosen list for $i$, write $c(a)$
for its center and $\markset_a$ for its marked objects.
For each supplier $H$ put
$\gain_{a,H}=(T_H\cap\Ball{c(a)}{b_i^0})\setminus\markset_a$
at a medium label and $\gain_{a,H}=\varnothing$ otherwise.
These are additional clients available at this position.
For positions $a,b$ on two different lists let $S_{ab,H}$
be the clients in $T_H$ saved at both positions, omitting
any client saved as cheap at either one. Recall that all
saved clients are marked. Put $w_{ab,H}=|S_{ab,H}|$.
Call the pair bad for $H$ if
\[
  w_{ab,H}>0,\qquad |\gain_{a,H}|<2Lw_{ab,H},\qquad
                        |\gain_{b,H}|<2Lw_{ab,H}.
\]
A pair is bad if it is bad for at least one supplier.

\subparagraph*{Restricting the long lists.}
If $i\in\mathcal D_1$ and a native client at a position lies
in $Y_H$, then $q_H\ge(h_i-1)r_i\ge r_i/5$ by
\eqref{eq:early-touch}. Over the entire list there are at most
$5u_*$ such suppliers, since $s_i>W/u_*$ and
$\sum_{H\in\resolved}q_H\le(1+\mu)W$.
For each of these suppliers group the positions by the
largest power of two at most $|\gain_{a,H}|$, using a
separate value for zero. Keep a largest simultaneous group.
This retains a fraction at least $f_0=J_n^{-6u_*}$ of the
positions. At every other label retain the entire list.
This restriction is used only in the proof.

\begin{lemma}\label{lem:badpairs}
Let $f=f_0\,2^{-k-4}/k$. On any two sublists of these
restricted lists, each of size at least a fraction $f$ of
its original complete list, the fraction of bad pairs is
less than $1/4$.
\end{lemma}
\begin{proof}
Choose uniformly among the positions of each sublist, counting
repetitions. Each object occurs among the marks of at most
a fraction $1/m_0$ of its positions, where $m_0=Mf$.
Suppose that at least a quarter of all pairs are bad.

If at least one side has length $t'$, use such a side for
the rows. Among bad pairs choose one witnessing supplier per
pair. Keep a most frequent combination of supplier and
largest power of two at most the corresponding intersection
size. Join the pairs in this combination. Their density $p$
is at least $1/(4kJ_n)$. If both labels belong to
$\mathcal D_1$, join all bad pairs and choose one witnessing
supplier for each. Here $p\ge1/4$.
Let $l,l'$ be the prescribed side lengths, with $l$ on
the row side. In both cases~\eqref{eq:eparams} gives
\begin{equation}\label{eq:density}
          m_0 p^l>8(1+4Lk)t^3 .
\end{equation}
In the first case we use $l=t'$, and in the second we use
$l=t$. The prescriptions above apply also if $t=t'$.

On a joined cell write $H=H(a,b)$ for its chosen supplier,
$S_{ab}=S_{ab,H}$ and $w_{ab}=|S_{ab}|$. For the following
deletion argument put the gain sets of isolated positions
equal to the empty set. For any other row $a'$ and column
$b'$ we have
\begin{equation}\label{eq:crossgain}
        |\gain_{a',H}|\le4Lw_{ab},\qquad
        |\gain_{b',H}|\le4Lw_{ab}.
\end{equation}
In the first case all joined cells have the same supplier
and their sizes differ by a factor of at most two. Use a
joined cell incident to the position in question. In the
second case the preliminary restriction makes the gain
sizes for $H$ on a given list comparable within a factor
of two, including the separate class for zero. This proves
\eqref{eq:crossgain} even though the witnessing supplier
may now vary from cell to cell.

\subparagraph*{Choosing the rows.}
Sample $l$ rows independently with replacement. A column
joined to a fraction $p_b$ of the rows survives all choices
with probability $p_b^l$. Averaging and using convexity gives
an expected surviving fraction at least $p^l$.

In a joined cell delete the clients marked by each other
sampled row $a'$ and the clients of its gain set for the
supplier of the cell. We estimate the expected \emph{fraction}
lost. For independent row positions $a,a'$ and a column
position $b$, count a loss of zero in an unjoined cell.
Before restricting the columns, the expected fraction of
$S_{ab}$ in $\markset_{a'}$ is at most $1/m_0$ by fixing
$a,b$ first. For the gain sets, fix $a'$ first. By
\eqref{eq:crossgain} and $S_{ab}\subseteq\markset_b$, the
fraction lost on a joined cell is at most
\[
       4L\sum_{H:\,|\gain_{a',H}|>0}
          \frac{|\gain_{a',H}\cap\markset_b|}{|\gain_{a',H}|}.
\]
The expectation is at most $4Lk/m_0$. These estimates are
unconditional. In particular we did not condition on a
positive intersection or a particular witnessing supplier.

Discard a surviving column if any cell loses at least half
its clients. Summing over fewer than $l^2$ ordered pairs
of sampling indices bounds the expected fraction discarded
by $2l^2(1+4Lk)/m_0$. By~\eqref{eq:density} we can fix the
rows with a fraction $\rho\ge p^l/2$ of the columns remaining.

\subparagraph*{Choosing the columns.}
Sample $l'$ columns independently from those remaining.
Each object is marked on at most a fraction $1/(m_0\rho)$
of these columns. For a fixed row and two different column
sampling indices, apply the preceding estimates to the
original cell, now deleting the marks and the corresponding
gain set of the other column. For the gain estimate fix
the other column first and use $S_{ab}\subseteq\markset_b$.
The expected sum of the additional fractions lost over
all cells is at most
$l(l')^2(1+4Lk)/(m_0\rho)<1/2$ by~\eqref{eq:density}.
For some choice every cell therefore has a client left.
Choose one such $p_{ab}$ in each cell. A repeated position
on one side could not have survived, since each cell is
marked at its own position. For the same reason the chosen
clients are distinct.

\subparagraph*{Why this array is impossible.}
Apply Lemma~\ref{lem:array}. Suppose its two bounds hold on
the row side, interchanging the sides if necessary. Write
$i$ for the label on this side, $s=s_i$, $r=r_i$ and $l$
for its side length. For $x=p_{ab}$ consider any other row
center $c$. Only a fraction $1/l$ of the terms in $D_R$
use the point's own row. We have $l\ge t'\ge 200000$ since
$u_*\le k$.

If $i$ is medium, $x$ lies outside both the marks of $c$
and its gain set for $H(a,b)$. Hence $\norm{x-c}>b_i^0$.
For $h_i<6/5$ all row centers are within $(h_i+\tau)r$
of $a_i$. Their mean minimizes the sum of squared distances,
so $P_R\le(h_i+\tau)^2r^2$. By~\eqref{eq:averages},
$D_R\le(3.4+2\tau)r^2$, whereas
$D_R>(1-1/l)\beta^2 r^2>3.405r^2$. For $i\in\mathcal D$
write $b_i^0=(\alpha+\varepsilon_i)s$. The side length
gives $1/l\le\varepsilon_i/2$ in both cases of
\eqref{eq:medium-base}. Since $0<\varepsilon_i\le10^{-5}$,
\[
 D_R>(1-\varepsilon_i/2)(\alpha+\varepsilon_i)^2s^2
                                      >\alpha^2s^2 ,
\]
again a contradiction.

If $i$ is remote, $c$ does not mark $x$, so $\norm{x-c}>3r$,
contrary to the first bound. In the remaining cases $x$ is
native at its own row, so $\norm{x-a_i}\le101r$. Since $c$
does not mark $x$, we have
$\norm{x-c}^2\ge\norm{x-a_i}^2+h_i^2r^2-202\tau r^2$.
At a tall label $\norm{x-a_i}\ge(h_i-1)r$, giving
$\norm{x-c}^2>4.24r^2$ and $D_R>\alpha^2s^2$.
At a compact label $x$ was saved as costly. By~\eqref{eq:cheap}
the squared distance is greater than $3.23r^2$. The row
centers are within $(1+\tau)r$ of $a_i$, so the second bound
in~\eqref{eq:averages} gives $D_R\le(3+2\tau)r^2$, less
than $(1-1/l)3.23r^2$. This rules out all cases.
\end{proof}

\subsection{Choosing the entries simultaneously}\label{sec:ereps}

The bound of $1/4$ for a pair of lists would be too large
to sum over all pairs. The reason it suffices is that
Lemma~\ref{lem:badpairs} holds on sublists as well.

\begin{lemma}\label{lem:ereps}
We can select one entry per chosen list with distinct
identifiers. At each recorded cheap type of a regular
label we can keep $\lceil x(T)\rceil$ of its saved clients
outside the marks of all other chosen entries. Write $B_i$
for the resulting saved sets, with $B_i=\varnothing$ at
direct and fixed labels, and $X=\bigcup_i B_i$. The following
properties hold.
\begin{enumerate}
\item For all $H,J\in\resolved$,
$|X\cap T_H\cap Y_J|\le |T_H\cap Y_J|/L$.
\item For each positive demand $d(T)$ at an unfixed label
there is a set $P_{iT}\subseteq U_{iT}$ of at least
$Md(T)/2$ clients marked by none of the selected entries.
In particular, $P_{iT}\cap X=\varnothing$.
\item If $w=|B_i\cap B_j\cap T_H|>0$ for $i\ne j$, one of
the two labels, say $i$, is medium and reaches at least
$Lw$ clients of $T_H\setminus X$ at radius $b_i^0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Start with the restricted lists of Section~\ref{sec:badpairs}.
In each list remove a position if it marks more than a
$1/(kL)$ fraction of any $T_H\cap Y_J$, or more than a
$1/(2k)$ fraction of any of the sets $U_{iT}$ from the
reserve lists. All these sets are fixed before choosing
positions. Empty sets give no restriction. By the marking
frequency, the average fraction marked in a fixed nonempty
set is at most $1/(Mf_0)$. There are at most $4k^2$ sets.
Thus the fraction removed is at most $4k^3L/(Mf_0)<1/2$
by~\eqref{eq:eparams}.

Call two positions incompatible if they form a bad pair,
use the same identifier, or fail one of the following tests
in either direction. The second position may mark at most
a $1/(2k)$ fraction of each gain set of the first and at
most a $\xi/k$ fraction of each saved cheap type of the
first. On any two sublists of relative size at least $f$
as in Lemma~\ref{lem:badpairs}, the fraction of incompatible
pairs is less than half. Indeed, bad pairs account for less
than a quarter. Fixing one position, the marking frequency
on the other sublist is at most $1/(Mf)$. This bounds the
chance of a repeated identifier. For each of at most $2k$
sets of the fixed position, the expected fraction marked
is at most $1/(Mf)$. The two directions and the identifier
test together contribute at most
$(1+4k^2/\xi)/(Mf)<1/4$.

Process the lists in label order. At a step, fix one
remaining later list. Fewer than a fraction $f$ of the
\emph{original} current list can be positions incompatible
with more than half of this later list. Otherwise use
these positions and the remaining later list as the two
sublists in the preceding bound. Excluding these positions
for each later list still leaves a choice. Indeed, before
each step every remaining list has at least a fraction
$f_0 2^{-k-1}>kf$ of its original size. Choose one such
position and keep only compatible positions in every later
list. Each of those lists loses at most half its remaining
positions, proving the size bound inductively.

Let $X^+$ be the union of the clients marked by the chosen
entries. The first removals give the first assertion since
$X\subseteq X^+$. They also leave at least half of each
$U_{iT}$ outside $X^+$. Take $P_{iT}=U_{iT}\setminus X^+$
and use~\eqref{eq:manynative}. All fixed identifiers were
excluded and all other identifiers are distinct.

At a cheap type the other entries together mark at most a
fraction $\xi$ of its saved clients. This leaves at least
$(1-\xi)\lceil x^0(T)\rceil\ge x(T)$ clients, so we can
keep $\lceil x(T)\rceil$ of them. No remaining intersection
uses such a client. For a positive intersection in the
third assertion, compatibility gives a gain set of size
at least $2Lw$ at a medium endpoint. Its own position marks
none of that set, and the other positions together mark at
most half. This gives the last assertion.
\end{proof}

Fix these entries, and for them use the counts of
Lemma~\ref{lem:forest}. We use $P_{iT}$ only for counting.
Different labels need not have disjoint sets $P_{iT}$.

\section{Choosing the Euclidean radii}\label{sec:epay}

We now choose the radius budgets for Theorem~\ref{thm:eu-upper}.
The centers, loads and sets $B_i$ have already been fixed.
Each center must reach $B_i$, and every compact center must
reach its region. The medium centers must also reach the extra
clients in Lemma~\ref{lem:ereps}(3). It remains to deal with
a type $T$ for which $y(T)>x(T)$. Recall that $P_{iT}$ contains
at least $Md(T)/2$ clients of that type outside $X$.

The simplest choice is to increase the radius at $i$ enough to
reach $P_{iT}$. For a tall label this can cost too much. Suppose
instead that the count at one supplier increases and the count
at another decreases. We can sometimes let the latter supplier
reach the additional clients. We will specify all the budgets
before considering a collection of centers in Hall's theorem.

\subsection{How much can a compact label pay?}\label{sec:ebase}

With $\beta$ as in Section~\ref{sec:badpairs}, we use the constants
\[
 \beta=1.8455,\qquad \gamma=0.551,\qquad
 J=\beta-\gamma=1.2945,\qquad a=\beta-1=0.8455 .
\]
The budget of a compact label $H$ starts at
$b_H^0=r_H\max\{h_H+z_H,J\}$. This covers its native clients
and $Y_H$. Indeed, if the region is nonempty, its radius
about $a_H$ is $r_H\sqrt{z_H^2-\mu}\le r_H(z_H-\mu/2)$.
By~\eqref{eq:height} the possible error in the height is at
most $\tau<\mu/2$.

If $H$ pays for an edge of the forest, make $\gamma q_H$
available for that edge. Since $h_H^2+z_H^2=1$,
\begin{equation}\label{eq:compact}
 b_H^0+\gamma q_H
 \le r_H\max\{\sqrt{1+(1+\gamma)^2},J+\gamma\}
 \le\beta r_H .
\end{equation}
There is only one such payment at $H$. We will also use
\begin{equation}\label{eq:basecover}
 \sqrt{(Jq_H)^2+(h_Hr_H)^2}\le Jr_H\le b_H^0 .
\end{equation}
If the first coordinate $Jq_H$ in this norm increases by $u$,
the norm increases by at most $u$.

\subsection{Which other clients can a center reach?}\label{sec:distance}

Write $A(h,v)=\sqrt{1+2hv}$. We give the distance estimates
for both ways of covering an increase in a count. Fix a
located label $i$ and measure lengths for a moment in units
of $r=r_i$. Put $h=h_i$, $\lambda=s_i/r=(1+\mu)^{-1}$ and
$\eta=\mu/2$. For any type $T$ with positive demand,
a client $x\in P_{iT}$ is within $\lambda$ of a candidate
$c'$ on the reserve list for $T$. The selected center $c_i$
may be on another list. What matters is that $c_i$ does not
mark $x$.

\begin{lemma}\label{lem:dist}
Let $x\in P_{iT}$ and $v=v(T)$. Then
$\norm{x-c_i}\le r A(h,v)$, and for a cheap type the distance
is also at most $1.81r$. If $H$ supplies any positive demand
at $i$, write $q=q_H/r$ and $g=\norm{a_i-a_H}/r$. Then
$h^2+g^2\le(q+1)^2$, so in particular $v\ge h-1$ by taking
$H=H(T)$. The extra radius above $b_H^0$ needed at $H$ to
reach $x$ is at most $r\max\{0,\Lambda-Jq\}$, where
\begin{equation}\label{eq:lambda}
 \Lambda^2=\min\bigl\{(q+2)^2,\,
           (q+1)^2+1+2h(v-h)+2g\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
Write $R_H=r_H/r$ for the ratio of working radii. Throughout
the proof we divide lengths by $r$, so $r=1$. Let $b=a_i$
and $u=c'-b$. If $H$ supplies positive demand at $i$, then
the native ball of $o_i$ meets $Y_H$. By the common guesses
of Section~\ref{sec:echoices}, the native ball of $c'$ also
meets $Y_H$, even if $H$ is not the supplier of $T$.
Since $Y_H$ is nonempty,
$R_H\le q/\sqrt\mu=10^3q$. Its radius is at most
$(1-\eta)q$, since its square is $q^2-\mu R_H^2\le(1-\mu)q^2$.
Also $\lambda\le1-\eta$. Thus
\[
 \norm{c'-a_H}\le(1-\eta)(q+1),\qquad g\le101(q+1).
\]
By the proxy test~\eqref{eq:proxytest},
\begin{equation}\label{eq:offset}
 h^2+g^2\le (1-\eta)^2(q+1)^2+2\tau g
             \le(1-\eta)(q+1)^2.
\end{equation}
This proves the assertion about $h$ and $g$.

\subparagraph*{Distance from the selected center.}
Use first the supplier $H(T)$ and let $q'=q_{H(T)}/r$,
$g'=\norm{b-a_{H(T)}}$ in the local units. If $q'\le h+1$,
expand about $a_{H(T)}$ and use~\eqref{eq:proxytest} to get
$\ip{x-b}{u}\le (h+\tau)q'+\tau g'$. Otherwise use
$\ip{x-b}{u}\le(h+\tau)(h+\tau+\lambda)$.
Since $h\le100$ and $g'\le101(q'+1)$, in either case
$\ip{x-b}{u}\le hv+2\cdot10^4\tau$. Consequently
\begin{equation}\label{eq:xp}
 \norm{x-b}^2
 \le\lambda^2+2\ip{x-b}{u}-h^2
 \le1-\eta+2hv-h^2 ,
\end{equation}
using $\lambda^2\le1-\mu$. The chosen center has height less
than $h+\tau$, does not mark $x$, and $\norm{x-b}\le101$.
Expanding $\norm{x-c_i}^2$ therefore adds at most $h^2+404\tau$
to~\eqref{eq:xp}. Since $404\tau<\eta$, this proves the first bound. For a
cheap type the same expansion applied to~\eqref{eq:cheap}
gives $1.8^2+404\tau<1.81^2$.

\subparagraph*{Distance from a compact center.}
Return to any supplier $H$ of positive demand. The triangle
inequality gives $\norm{x-a_H}\le(1-\eta)(q+2)$.
For another bound, write $x-b=(x-c')+u$. It follows that
$\ip{x-b}{b-a_H}\le g+\tau g$. Using~\eqref{eq:xp}
and~\eqref{eq:offset}, we obtain
\[
 \begin{aligned}
 \norm{x-a_H}^2
 &\le 1-\eta+2hv-h^2+g^2+2g+2\tau g\\
 &\le (q+1)^2+1+2h(v-h)+2g-\tfrac{\eta}{2}(q+1)^2 .
 \end{aligned}
\]
The squared triangle bound also has room for the subtracted
term $\tfrac\eta2(q+1)^2$. The selected center $c_H$ either
equals $a_H$ or does not mark $x$. In expanding
$\norm{x-c_H}^2$, the error above
$\norm{x-a_H}^2+(h_H R_H)^2$ is at most
\[
 3\tau R_H^2+2\tau R_H(q+2)
 \le 4\cdot10^6\tau(q+1)^2\le\tfrac\eta2(q+1)^2 .
\]
Thus $\norm{x-c_H}^2\le\Lambda^2+(h_H R_H)^2$.
Use~\eqref{eq:basecover} and restore the unit $r$ to obtain
the required increase.
\end{proof}

\subparagraph*{Free types and direct labels.}
For a free client $x\in P_{iT}$, choose a region $Y_J$ containing
$x$ with $q_J<r_i/10$. Since $x$ is native at $c'$, we have
$h_i\le 1+q_J/r_i<1.1$ by~\eqref{eq:early-touch}. The proof
of~\eqref{eq:xp} uses only that $x$ belongs to the region
in question and is native at $c'$. Using $J$ in place of
$H(T)$ there gives
\[
       \norm{x-c_i}\le r_i A(h_i,q_J/r_i)
               \le r_i\sqrt{1+2(1.1)/10}<1.2945r_i .
\]
Thus the initial budget at a compact or medium label will
suffice for all its free types.

At a direct label $i$ use radius $150r_i$. By Lemma~\ref{lem:dist}
this reaches every $P_{iT}$, since
$A(h_i,h_i+1)\le\sqrt{20201}<150$. It also reaches $Y_i$
if $i$ is compact. We account for the entire radius separately
in Section~\ref{sec:ecost}. A direct compact label can still
make its one payment as a supplier.

\subparagraph*{Remote labels.}
Suppose $B_i$ meets $T_H$ at a remote label $i$. Its native
ball therefore meets $Y_H$. The guessed sets of regions are
the same on the native list and on each reserve list at $i$.
Thus every entry on each of these lists has a native client in
$Y_H$. All these facilities have distance greater than $100r_i$
from $a_H$, so $q_H>99r_i$. If $x\in P_{iT}$ for any positive
demand, an entry of the reserve list for $T$ has both $x$ and
a client of $Y_H$ in its native ball. Thus
$\norm{x-a_H}\le q_H+2r_i<1.021q_H$. The same expansion at
$c_H$ gives
\[
 \norm{x-c_H}^2\le (1.021q_H)^2+(h_H r_H)^2+
              4\cdot10^6\tau q_H^2\le (b_H^0)^2 ,
\]
using $r_H\le10^3 q_H$ and~\eqref{eq:basecover}. We have proved
\begin{equation}\label{eq:remote}
 B_i\cap T_H\ne\varnothing
 \ \Longrightarrow\ P_{iT}\subseteq\Ball{c_H}{b_H^0}
                   \quad\text{for every positive type at remote }i .
\end{equation}
A remote center itself uses just its native radius.

\subsection{Compact and medium labels}\label{sec:short}

The following inequalities leave room for the width of the
intervals in Section~\ref{sec:rows}. For $v\ge0$ we have
\begin{equation}\label{eq:linear}
 A(h,v)\le
 \begin{cases}
 J+\gamma (v-10^{-4})&\text{if }0\le h\le1,\\
 \beta+\gamma (v-10^{-4})&\text{if }1<h\le1.87 .
 \end{cases}
\end{equation}
Indeed, the left side increases with $h$. At $h=1$ and
$h=1.87$ use $b=J-10^{-4}\gamma$ and
$b=\beta-10^{-4}\gamma$, respectively.
The quadratic $(b+\gamma v)^2-1-2hv$ has positive leading
coefficient. Its discriminant divided by four is
$h^2-2b\gamma h+\gamma^2$, less than $-0.12$ and $-0.002$,
respectively.

Consider a regular label $i$. If it is medium, give it the
initial budget $b_i^0$ from~\eqref{eq:medium-base}. This is
at least $\beta r_i$ in all three cases, since
$\beta(1+\mu)<\alpha$. The budget covers the additional
clients of Lemma~\ref{lem:ereps}(3). If $i$ is compact, use
the base $b_i^0$ from Section~\ref{sec:ebase}. In both cases
the base suffices for all free types. We show how to reach
$P_{iT}$ for every recorded type with $y(T)>x(T)$.

\subparagraph*{Ordinary recorded rows.}
Suppose first that a type edge of the row of $T$ was selected.
Its payer $H$ supplies a type in the same row, possibly the
hub. The two reaches are in the same interval. Hence
$q_H/r_i\ge v(T)-10^{-4}$, and $\gamma q_H$ pays for the
increase at $i$ by Lemma~\ref{lem:dist} and~\eqref{eq:linear}.

If no type edge of this row was selected, all its nonhub
counts stay at their raw values by Lemma~\ref{lem:forest}.
Thus $T$ is the hub and the row total has increased. There
is a first selected row edge $(p,t_0)$ and the growing row
has index at least $t_0$. A flexible row or a row of free
types can occur only last. Consequently $t_0$, and also $p$
if $p>0$, are ordinary recorded rows. Their reaches are in
the same interval as $v(T)$ or an earlier, higher interval.
The payer $H$ supplies one of these rows, since the dummy
vertex never pays. Again $q_H/r_i\ge v(T)-10^{-4}$ suffices.
One payment covers every increase that uses this edge, since
we take the maximum of the required radii at $i$.

\subparagraph*{The flexible row.}
If a recorded cheap count exceeds $x(T)$, its type edge
was selected. If its supplier pays, use~\eqref{eq:linear}
and $q_{H(T)}\ge r_i v(T)$. If $i$ pays, raise its own
base to at least $1.81r_i$. By Lemma~\ref{lem:dist} this
suffices, it is within $\beta r_i$, and $i$ owes no other
payment. These rules cover all increases at regular compact
and medium labels.

\subsection{When a tall label needs help}\label{sec:transfercost}

Fix a regular tall label $i$ and use $r_i$ as the unit of length.
Write $h=h_i$, $\theta=1.5h-0.75$ and $B(h)=3.07h-3.74$.
There is just one type per supplier at $i$. For brevity
write $x_H,y_H',d_H$ for the raw count, corrected count and
demand of this type, and $P_H$ for $P_{iT_H}$. Use zero counts
when the demand is zero. Define
\begin{equation}\label{eq:excess}
 e_H=y_H'-x_H,\qquad
 \sum_{H\in\resolved}e_H\le0,\qquad |e_H|\le d_H .
\end{equation}
Both inequalities follow from Lemma~\ref{lem:forest}. There
is no free demand, so the sum of the raw counts is the raw
load and the sum of the corrected counts is the corrected
load. The latter is no larger than the former. We need no
individual bin for an unselected nonhub type.

For a collection of centers containing $i$, let $A$ be its
compact labels. If $E=\sum_{H\notin A}e_H>0$, we want some
center in the collection to reach many additional clients
of a type outside $A$. There is a positive $e_H$ outside
$A$ of size at least $E/k$, and at least one negative $e_H$
inside $A$. This suggests two choices. Either $i$ reaches the
sets $P_H$ for its positive counts $e_H$, or a compact center
with a negative $e_H$ helps it. The latter choice will require
care since we must choose the budgets independently of $A$.

\subparagraph*{The available payments.}
Let $\pay$ consist of the payers of the selected edges belonging
to this label. Each such payer supplies a positive demand at
$i$. For each supplier $H$ of positive demand put
$q(H)=q_H/r_i$ and $v_H=\min\{q(H),h+1\}$. Thus $q(H)\ge v_H\ge h-1$
by Lemma~\ref{lem:dist}. Write $Q=\sum_{H\in\pay}q(H)$.
We can spend $\beta+\gamma Q$ on the radius at $i$ and on
the increases above the bases of centers helping $i$.
If $i$ uses radius one, the remaining amount is $a+\gamma Q$.

We give the inequalities behind the choice of radii here and
verify them in Section~\ref{sec:scalar}. When $H$ helps by
reaching a set of reach $v$, use $q=q(H)$ and $\Lambda$
from~\eqref{eq:lambda}. The following bounds describe the
cost above its base in~\eqref{eq:basecover}.
\begin{align}
 \Lambda&\le Jq+\gamma v+a, &&\label{eq:t1}\\
 \Lambda&\le\beta q+a &&\text{if }v\le\theta,\label{eq:t2}\\
 \Lambda&\le\beta q &&\text{if }v+q\le B(h).\label{eq:t3}
\end{align}
For example, in~\eqref{eq:t3} it suffices to increase the
base at $H$ by $\gamma q$, precisely its own payment if
$H\in\pay$. For increasing the radius of $i$ itself, we use
\begin{align}
 A(h,h+1)&\le\beta+\gamma(\theta+h-1)
                 &&\text{if }1.87\le h\le3.5,\label{eq:r1}\\
 A(h,\min\{\theta,h+1\})&\le\beta+\gamma B(h)
                 &&\text{if }h\ge1.87.\label{eq:r2}
\end{align}

\begin{lemma}\label{lem:helper}
We can choose a radius of at least one at $i$ and increases
above the bases of compact centers, of total cost at most
$\beta+\gamma Q$ in these units, with the following property.
For every $A\subseteq\resolved$ with
$E=\sum_{H\notin A}e_H>0$, either $i$ or a center of $A$
reaches a set $P_H$ with $H\notin A$ and $d_H\ge E/k$.
\end{lemma}

\begin{proof}
If no edge of this label was selected, Lemma~\ref{lem:forest}
gives $e_H=0$ for all $H$. The same conclusion about the
required budgets holds whenever there is no positive excess.
In these cases leave $i$ at radius one and use no increase.
Otherwise we distinguish whether any payer has high reach.

\subparagraph*{Some payer is high.}
In this case $\theta<h+1$, hence $h<3.5$. If two or more
edges were selected, then $Q\ge\theta+h-1$. Increase the
radius at $i$ to $A(h,h+1)$. This covers every $P_H$ by
Lemma~\ref{lem:dist}, and~\eqref{eq:r1} pays for it.

If there is just one selected edge, at most two counts can
change. For a type edge, only the type and its hub can change
since all row totals stay fixed. For a row edge, only the
hubs of the at most two rows can change. Since some excess
is positive and their sum is nonpositive, there is one
positive and one negative excess. Keep $i$ at radius one.
Let the supplier of the negative excess reach the set of the
positive one. By~\eqref{eq:lambda} the required increase is
at most
\[
 \max\{0,2-(J-1)(h-1)\}\le a+\gamma\theta\le a+\gamma Q.
\]
Indeed, $(J-1)(h-1)+a+\gamma\theta$ is increasing in $h$ and
exceeds two at $h=1.87$. Whenever $E>0$, the negative supplier
is inside $A$ and the positive one is outside, as required.

\subparagraph*{All payers are low.}
We first show that only low types can have positive excess and
that at most one supplier with nonzero excess is outside $\pay$.
If the high row is present, no type edge in it can be selected,
since both endpoints would be high. An edge from the dummy
vertex to the high hub cannot be selected either, since the
dummy vertex never pays. If a row edge from the high to the
low hub is selected, the low hub pays and the high total can
only decrease by Lemma~\ref{lem:forest}. If an edge from the
dummy vertex to the low hub is selected instead, any earlier
high row is a skipped row and keeps its raw total. With no
selected row edge all totals stay unchanged. This proves
the first assertion, including the one-row case.

All selected type edges thus join the low hub to distinct
other low types. If a row edge was selected, the low hub
pays for it, so each selected type edge is paid for by its
nonhub endpoint. Only the high hub could then change without
paying. Otherwise the selected type edges form a star. Its
edges have distinct payers, leaving just one vertex of the
star without a payment. All counts outside the star stay
unchanged. This proves the second assertion.

If $Q\ge B(h)$, set the radius of $i$ to
$A(h,\min\{\theta,h+1\})$. This reaches all $P_H$ with
$e_H>0$ and~\eqref{eq:r2} gives the cost bound. Hence
suppose $Q<B(h)$ and keep $i$ at radius one.

For any distinct $H,K\in\pay$ we have
$v_K+q(H)\le Q<B(h)$. Give every negative payer $H$ enough
radius to reach $P_K$ for every other payer $K$. By~\eqref{eq:t3}
this costs at most $\gamma q(H)$ at $H$, since we need only
the largest radius. We have yet to deal with the one possible
supplier $Z_0$ outside $\pay$ of nonzero excess.

\smallskip
\noindent\emph{There is no exception, or $e_{Z_0}<0$.}
If the exception exists, give $Z_0$ enough radius to reach
every positive type. A positive supplier $K$ of largest reach
belongs to $\pay$ and has no increase to pay for at its own
center. Its payment and $a$ cover the increase at $Z_0$ by
\eqref{eq:t1}, since $q(K)\ge v_K$. Now every negative
supplier reaches all the positive types. For $E>0$ choose
a negative supplier inside $A$ and a positive supplier
outside $A$ of excess at least $E/k$. This gives the claim.

\smallskip
\noindent\emph{The exception satisfies $e_{Z_0}>0$.}
All negative suppliers are payers. Choose one, $Y$, maximizing
$-e_Y$. Give $Y$ enough radius also to reach $P_{Z_0}$.
The type of $Z_0$ is low. By~\eqref{eq:t2} the total increase
needed at $Y$, including the earlier requirements, is at most
$\gamma q(Y)+a$. This fixes all the radii.

To verify the choice, let $E>0$ and take an outside supplier
of positive excess at least $E/k$. If it is a payer, any
negative supplier inside $A$ reaches its set. If it is $Z_0$
and $Y\in A$, use $Y$. It remains to consider $Z_0,Y\notin A$.
A negative supplier in $A$ reaches $P_Y$, since both are
payers. By~\eqref{eq:excess} and the choice of $Y$,
\[
 E\le\sum_{e_H>0}e_H\le\sum_{e_H<0}(-e_H)
     \le k(-e_Y)\le k d_Y .
\]
Thus $P_Y$ itself has the required demand. This last case
explains why a single helper works for all collections.
Figure~\ref{fig:tallhelper} illustrates the two possibilities
when $Z_0$ lies outside $A$.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
\foreach \d/\a in {0/0,6.6/1}{
\begin{scope}[shift={(\d,0)}]
 \ifnum\a=0
  \path[cap blue,rounded corners=4pt] (-.66,-.63) rectangle (3.28,1.26);
  \node at (2.56,1.78) {When $Y$ belongs to $A$};
 \else
  \path[cap blue,rounded corners=4pt] (-.66,-.63) rectangle (1.03,1.26);
  \node at (2.56,1.78) {When $Y$ is outside $A$};
 \fi
 \node[cap vertex,cap blue,fill=white] (n) at (.1,0) {$H$};
 \node[cap vertex,draw=capink] (y) at (2.56,0) {$Y$};
 \node[cap vertex,cap red] (z) at (5,0) {$Z_0$};
 \node[above=2pt of n] {$e_H<0$};
 \node[above=2pt of y] {$e_Y<0$};
 \node[above=2pt of z] {$e_{Z_0}>0$};
 \node[anchor=west,text=capblue] at (-.58,.98) {$A$};
 \ifnum\a=0
  \draw[cap arrow,dashed,capgray] (n)--(y);
  \draw[cap arrow,capred,thick] (y)--(z);
 \else
  \draw[cap arrow,capred,thick] (n)--(y);
  \draw[cap arrow,dashed,capgray] (y)--(z);
 \fi
\end{scope}}
\end{tikzpicture}
\caption{The exceptional positive supplier $Z_0$ is outside
$A$. An arrow from $H$ to $K$ means that $H$ reaches the set
$P_K$. Both arrows are available before $A$ is specified.
The solid arrow shows which outside set is counted. On the
left, $Y$ alone suffices even if $H$ is absent.}
\label{fig:tallhelper}
\end{figure}

\subsection{Verification of the five inequalities}\label{sec:scalar}

We give the calculations for~\eqref{eq:t1}--\eqref{eq:r2}
so that the role of the cutoffs can be checked directly.
In~\eqref{eq:lambda} we have $h\ge1.87$, $h-1\le v\le h+1$,
$q\ge h-1$, and $h^2+g^2\le(q+1)^2$.
Write $q+1=h+w$, so $w\ge0$ and $g^2\le2hw+w^2$.

For~\eqref{eq:t1}, let $e=\gamma v+a-J$. Since $v\ge h-1\ge0.87$, we have
$e\ge0$. Also $Jh+e\ge h+v/2$, because $(J-1)h\ge J-a$ and $\gamma>1/2$. Using
$2g\le g^2/2+2$, $h^2\ge3$, and $J^2>3/2$, we get
\[
\begin{aligned}
\Lambda^2&\le\tfrac32\bigl((q+1)^2-h^2\bigr)+2hv\\
         &\le J^2\bigl((q+1)^2-h^2\bigr)+(Jh+e)^2\\
         &\le\bigl(J(q+1)+e\bigr)^2,
\end{aligned}
\]
where the middle step uses $2hv\le(h+v/2)^2$ and the last one uses $h\le q+1$.
Finally, $J(q+1)+e=Jq+\gamma v+a$.

For~\eqref{eq:t2} and~\eqref{eq:t3}, the bound $2g\le1.4g^2+0.72$ gives
\[
\Lambda^2\le h^2+1.72+2h(v-h)+4.8hw+2.4w^2.
\]
For~\eqref{eq:t2}, we insert $v-h\le0.5h-0.75$ and subtract the result from
$3.4(q+1)^2-3.7(q+1)+1\le(\beta q+a)^2$. For~\eqref{eq:t3}, we insert
$v-h\le1.07h-2.74-w$ and subtract the result from $3.4q^2\le\beta^2q^2$. The
differences are, respectively,
\[
\begin{aligned}
 &(1.4h^2-2.2h-0.72)+(2h-3.7)w+w^2,\\
 &(0.26h^2-1.32h+1.68)+(4h-6.8)w+w^2.
\end{aligned}
\]
Both expressions are positive for $h\ge1.87$ and $w\ge0$. The first constant
term is positive at $1.87$ and increasing thereafter. The second has positive
leading coefficient and discriminant $1.32^2-4\cdot0.26\cdot1.68=-0.0048$. Both
linear coefficients in $w$ are positive.

For~\eqref{eq:r1} and~\eqref{eq:r2}, let
$\theta=1.5h-0.75$ and $B(h)=3.07h-3.74$.
For $1.87\le h\le3.5$ we have
$\min\{\theta,h+1\}=\theta$. Subtract the squared left sides of~\eqref{eq:r1}
and~\eqref{eq:r2} from the squared right sides. Both differences are concave
quadratics, since $(2.5\gamma)^2<2$ and $(3.07\gamma)^2<3$. At both endpoints
the first difference exceeds $0.018$ and the second exceeds $0.004$. For
$h\ge3.5$ only~\eqref{eq:r2} remains, with $\min\{\theta,h+1\}=h+1$. Writing
$x=h-3.5$, its squared difference is
\[
  0.8614090649x^2+3.3016764007x+0.049934615025>0.
\]
\FloatBarrier

\section{Completing the Euclidean proof}\label{sec:eend}

We have fixed the representatives of Lemma~\ref{lem:ereps},
the counts of Lemma~\ref{lem:forest} and the radii of
Section~\ref{sec:epay}. Take the maximum of all requirements
at each center. We first prove that there is an assignment
with these radii. We then bound their sum and the running time.

\subsection{The same Hall inequalities}\label{sec:ehall}

Use the notation of Lemma~\ref{lem:hallcount}. The balance
equations hold, since $T_\bot=\varnothing$ in this step.
All centers reach their $B_i$ and each compact center reaches
its region. Use label order for $\prec$. Fix a collection $S$
and a label $i\in S$. We show that
$y_i(\bar A)\le |E_i|+z/k$. Write
$w_i=|B_i\setminus\types{A}|$. We bound separately the
shortfall of $w_i$ and the losses in passing from $w_i$ to
$|E_i|$.

\subparagraph*{When the corrected counts require more clients.}
Suppose $e=y_i(\bar A)-w_i>0$. We claim that some supplier
$H\notin A$ satisfies
\begin{equation}\label{eq:egain}
                |(V\setminus X)\cap T_H|\ge Me/(12k).
\end{equation}
A fixed label has no far demand and need not be considered.

At a located label, $B_i$ contains \emph{at least} $x(T)$
clients of each type. Consequently
\[
       e\le \sum_{T:\ H(T)\notin A}\bigl(y(T)-x(T)\bigr).
\]
This need not be equality, since we saved an integral number
of clients and the counts may be fractional.

Suppose $i$ is direct or is a regular compact or medium
label. There are at most $3k$ types. One of the differences on the
right is at least $e/(3k)$. By Lemma~\ref{lem:forest} this
difference is at most $2d(T)$, also for a free type. Thus
$d(T)\ge e/(6k)$. The budget at $i$ reaches $P_{iT}$ by
Sections~\ref{sec:distance} and~\ref{sec:short}. The set
lies outside $X$ and has size at least $Md(T)/2$ by
Lemma~\ref{lem:ereps}(2). This proves~\eqref{eq:egain}.

At a regular tall label the sum on the right is the number
$E$ in Lemma~\ref{lem:helper}. Since $E\ge e>0$, some
center of $S$ reaches an outside set of demand at least
$E/k\ge e/k$. Apply Lemma~\ref{lem:ereps}(2) again.
If $i$ is remote, $|B_i|\ge N_i=\sum_H y_{iH}$. Since
$w_i<y_i(\bar A)$, some $J\in A$ has $B_i\cap T_J\ne\varnothing$.
There is also an $H\notin A$ with $d_{iH}=y_{iH}\ge e/k$.
Equation~\eqref{eq:remote} shows that $c_J$ reaches
$P_{iT_H}$. This proves~\eqref{eq:egain} in the last case.

Since $H\notin A$, all the clients in~\eqref{eq:egain}
lie in $V\setminus(X\cup\types{A})$. By~\eqref{eq:incoming},
whether or not $e>0$, we have
\begin{equation}\label{eq:ew}
                y_i(\bar A)\le w_i+12k(k+1)z/M .
\end{equation}

\subparagraph*{Clients lost to regions.}
A client counted in $w_i$ that lies in $\region{A}$ belongs
to $T_H\cap Y_J$ for some $H\notin A$ and $J\in A$.
By Lemma~\ref{lem:ereps}(1) and~\eqref{eq:incoming}, the
number of such clients is at most
\[
 \frac1L\sum_{J\in A}\sum_{H\notin A}|Y_J\cap T_H|
 \le \frac{|A|}{L}|\region{A}\setminus\types{A}|
 \le \frac{k(k+1)}{L}z .
\]

\subparagraph*{Clients lost to earlier sets.}
Fix $j\in S$ with $j\prec i$. For each $H\notin A$,
Lemma~\ref{lem:ereps}(3) gives
\[
          L|B_i\cap B_j\cap T_H|\le |(V\setminus X)\cap T_H|.
\]
Either endpoint may supply the extra clients. Both centers
belong to $S$. Sum over the disjoint types outside $A$ and
use~\eqref{eq:incoming}. We lose at most $(k+1)z/L$ to this
earlier set. There are fewer than $k$ earlier sets.

The last two bounds account for every client counted by $w_i$
but omitted from $E_i$. Combining them with~\eqref{eq:ew} gives
\[
 y_i(\bar A)\le |E_i|+
      \left(\frac{12k(k+1)}M+\frac{2k(k+1)}L\right)z
      \le |E_i|+z/k ,
\]
by~\eqref{eq:eparams}. This proves~\eqref{eq:one-label}
for every $S$, including collections with $z=0$.
Lemma~\ref{lem:hallcount} now gives the required assignment.

\subsection{The sum of the radii}\label{sec:ecost}

Return to units of $\Delta$. Count each payment at the
compact label that makes it. Its base and one payment cost
at most $\beta r_i$ by~\eqref{eq:compact}. If the label uses
its own payment for a cheap type, its enlarged base is still
at most $\beta r_i$. A regular medium label starts with
$b_i^0$ from~\eqref{eq:medium-base}. Section~\ref{sec:short}
covers the increases at regular compact and medium labels
using payments from the selected edges.

By Lemma~\ref{lem:helper}, each regular tall label needs at
most $\beta r_i$ in addition to the payments on its selected
edges. This includes all increases that it requires at compact
centers. If several labels require increases at the same
center, their maximum is at most their sum. A remote center
uses $s_i$ and needs no payment. Each compact label pays for
at most one edge. In this accounting we may include the
usual base and payment at a direct compact label and then
add its entire direct radius. This only overestimates the cost.

Recall $W$ from~\eqref{eq:outside-mass}. Charge
$\beta(1+\mu)s_i$ to each label outside $\mathcal D$ and
$(\alpha+\delta)s_i$ to each label in $\mathcal D$.
Two additional charges suffice. The middle case of
\eqref{eq:medium-base} needs at most $u_*\delta s_i\le\delta W$
extra per label. By~\eqref{eq:direct-cost} the direct radii
sum to at most $450\zeta(1+\mu)W$. Put
\[
  \chi=\alpha-\beta(1+\mu)-k\delta-450\zeta(1+\mu)>0.00220 .
\]
The total budget before rounding is at most
$(\alpha+\delta)\sum_i s_i-\chi W$. Round each budget up to
a multiple of $\delta$. Since $\sum_i s_i\le k$, even the
rounded total is below $4k$. All the rounded budgets occur
in the search. By~\eqref{eq:eround} the returned cost satisfies
\begin{equation}\label{eq:eu-saving-mass}
\begin{aligned}
 \mathrm{cost}
 &\le \Delta\left((\alpha+\delta)\sum_i s_i-\chi W+k\delta\right)\\
 &\le \alpha\OPT-\Delta\left(\chi W-(\alpha+2+\delta)k\delta\right)
 \le \alpha\OPT-\Delta W/500 .
\end{aligned}
\end{equation}
Indeed, $(\alpha+2+\delta)k\delta<0.00004$ and $W\ge1$.
Since $\OPT\le k\Delta$, this proves the factor
$\alpha-1/(500k)$. The stronger form~\eqref{eq:eu-saving-mass}
will also give a constant saving under the capacity assumptions
of Section~\ref{sec:eu-variants}.

\subsection{Determinism and running time}\label{sec:etime}

There is a consistent initial guess. At a consistent step,
either a single move makes progress or we can use
Section~\ref{sec:batch}. It gives a simultaneous move with
progress at each of its labels or a completion as proved
above. The bounds in Section~\ref{sec:echoices} apply on
every branch. The algorithm returns the assignment from the
successful trial of smallest total budget.

\subparagraph*{Choices used by one label.}
There are at most $n^2$ choices of the largest center and
a farthest client, at most $k$ choices of $m$, and at most
$(10^5k)^k$ rounded radius vectors. At any step, the height
vector has at most $(1+100/\tau)^k=2^{O(k)}$ choices.
The calls from existing proxies and from an uncovered
client have $O(k^2)$ choices per height vector.

There are $O(\xi^{-1}J_n)$ bins. At a label the region
tests and the set of positive recorded types use $O(k)$
bits. There are at most $b_*$ rows and $b_*+1$ requests
in a sequence. Thus guessing the row totals and hub bins,
the hubs, the pivot indices and the gap bins uses only
$(kJ_n)^{O(1)}$ choices. Here $b_*$ is an absolute constant.
At a small label, given the common order and graph, the
vectors of Lemma~\ref{lem:cover} together have $2^{O(k)}$
choices. Guessing which counts to protect uses $O(k)$
bits. We count the protected bins separately below.
At a large label, only $O(k^{3/4})$ suppliers are relevant
to the recorded types. Their order and all the individual
bins together have $(kJ_n)^{O(k^{3/4})}$ choices by
Section~\ref{sec:rows}. For a reserve list a single type
uses just $O(k)$ bits, including the preceding subset.
A native or capacity list needs no counts. Finally a hitting
object or a list entry has $O(MJ_n)$ choices.

\subparagraph*{Choices shared by several labels.}
An order, the endpoints and dyadic weights of at most
$16\lceil k^{3/2}\rceil$ edges, and at most $k$ protected
nonhub bins at small labels have in total
$(kJ_n)^{O(k^{3/2})}$ choices. We pay this factor once in
a call changing at least $g_*$ labels, independently of
how many labels are changed. For the set of labels in
that call we have at most $2^k$ choices. No request at
a label outside this set needs to be guessed to generate
the call.

Along a branch there are $O(k)$ label changes in all and
hence $O(k/g_*)=O(k^{1/4})$ calls using this shared information.
A completion uses the shared information once more. It chooses
one entry from the saved lists per unfixed label and one of
$O(k^2)$ possible budgets per label.
Completions do not lead to further calls. Multiplying the
bounds along a branch, including one completion, gives
\[
 2^{O(k^2)}(kJ_n)^{O(k^{7/4})} M^{O(k)}
 \ \le\ 2^{O(k^2)}(kJ_n)^{O(k^2/\log k)} .
\]
Here we used~\eqref{eq:eparams} and $\log k=O(k^{1/4})$.
This also bounds the number of trials over the whole tree,
apart from the polynomial number of initial choices. Indeed,
a path is described by its sequence of choices. The lengths
of the calls and their kinds cost only $O(k\log k)$ more bits.
We count every prefix of such a sequence, including those
at which an attempt to make another call fails.
By~\eqref{eq:logpower}, $J_n^j\le 2^{O(j)}n j^j$. For
$j=O(k^2/\log k)$ we have $k^j j^j=2^{O(k^2)}$, so there
are at most $2^{O(k^2)}|\mathcal I|^{O(1)}$ prefixes in all.

\subparagraph*{Work at a prefix.}
Applying the same estimate with $j=O(k/\log k)$
to~\eqref{eq:eparams} gives $M\le 2^{O(k)}n$.
Lemma~\ref{lem:cover} constructs the list of vectors for one
row in time $2^{O(k)}|\mathcal I|^{O(1)}$. For any fixed
choices, constructing the candidate lists, running the flow
tests and testing a tuple by matching take time polynomial
in $k$, $M$, $|\mathcal I|$ and the bit lengths of the numbers
involved. As we show next, these bit lengths are at most
$2^{O(k)}|\mathcal I|^{O(1)}$. Since $n=O(|\mathcal I|)$,
the work at each prefix takes at most
$2^{O(k)}|\mathcal I|^{O(1)}$. We sum this work over all
prefixes, so the total time is $2^{O(k^2)}|\mathcal I|^{O(1)}$.
The graphs defined by the unknown demands, the forests and
the arrays are used only in the proof.

\subparagraph*{Exact comparisons.}
Store coordinates in the original units. The number $\Delta^2$
is rational. All length tests for the lists, heights, regions,
marks, proxy moves and budgets can be made by comparing squared
quantities, separating signs when needed. Compare $q_H/r_i$
to rational thresholds by squaring to determine free types,
the reach intervals and the high types. All tests involving
$k^{3/4}$ can use fourth powers of nonnegative quantities.
The graph weights and vectors of Lemma~\ref{lem:cover}
are dyadic rationals. The capacities, lower bounds and
prescribed net inflows in the row tests have a common
power-of-two denominator of polynomial bit length. Scale
by it and use the deterministic polynomial-time maximum-flow
algorithm of Edmonds and Karp~\cite{EdmondsK72} on the resulting
integers. After scaling back we can compute the ceilings of the
individual counts exactly.
The value $\alpha$ is
needed only in the proof. To compare two total budgets,
square their nonnegative rational multiples of the respective
guesses for $\Delta$.

For clarity, a very short direction in a proxy move causes
no difficulty with the encoding. Use a common denominator
for all input coordinates and their current proxies. A
nonzero difference has norm at least the reciprocal of this
denominator. Proxies begin at input points or existing
proxies, and each move has length at most $\tau r_i\Delta$
in the original units. Thus the logarithm of the largest
coordinate magnitude is bounded by a polynomial in
$|\mathcal I|+\log k$. The binary exponent of the dyadic
multiplier in Lemma~\ref{lem:far} can be found by squared
comparisons. Its absolute value is bounded by a constant
times the current bit length plus a polynomial in
$|\mathcal I|+\log k$. Updating the common denominator thus
increases the bit length by at most the same bound. After
$O(k)$ moves the bit length is at most
$2^{O(k)}|\mathcal I|^{O(1)}$. The endpoints of the bins
can be generated by $O(\xi^{-1}\log n)$ rational
multiplications and have polynomial bit length in $k$ and
$|\mathcal I|$. These costs fit within
$2^{O(k^2)}|\mathcal I|^{O(1)}$. This completes the
proof of Theorem~\ref{thm:eu-upper}.

\begin{remark}\label{rem:more}
For any fixed positive integer $a$, we can obtain a factor
$\alpha-\min\{a,k\}/(500k)$ in time
$2^{O(k^2)}|\mathcal I|^{O(a)}$.
\end{remark}
\begin{proof}
Put $s=\min\{a,k\}$. In the initial guess fix the centers of
the $\min\{s,m\}$ clusters of largest optimal radius. This
requires at most $n^{s-1}$ additional choices. The search and
the proof for a fixed label remain unchanged.

Let $F$ be the sum of the native radii $s_i$ of these labels.
Then $F\ge1$. Pad the optimal radii with zeros to obtain $k$
numbers. The largest $s$ have average at least $\OPT/k$, so
$\Delta F\ge s\OPT/k$. Every initially fixed label lies outside
$\mathcal D$. Thus $W\ge F$ and~\eqref{eq:eu-saving-mass} gives
a cost of at most $\alpha\OPT-\Delta F/500\le
(\alpha-s/(500k))\OPT$. Only the number of initial choices
has changed.
\end{proof}
\FloatBarrier

\section{A common construction and the lower bound in general metrics}
\label{sec:metric-lower}

We prove Theorem~\ref{thm:metric-lower} and give the part of
the reduction that we will also use in Euclidean space.
For uncapacitated sum of radii, Kumar, M\"uller, Ordyniak, and
Schmidt~\cite[Theorem~1]{KumarMOS26} proved $\Wone$-hardness
of the exact problem on weighted bipartite graphs, parameterized
by $k$ plus the cost bound. Here we use capacities to obtain a
gap in the cost even on unweighted bipartite graphs of diameter
three.

Suppose two centers must serve $U$ clients each. If the two centers
together reach fewer than $2U$ clients at small radii, at least
one of them must use a larger radius. We arrange this for every
edge of a graph. The centers using small radii will give us an
independent set.

\subsection{The starting problem}\label{sec:gap}

For a graph $G$ let $\Ind(G)$ denote the maximum size of an
independent set. For a fixed integer $c>1$ we use the following
promise problem.

\defmyproblem{\textsc{Gap Independent Set}}%
  {A nonempty simple undirected graph $G$ and an integer
   $1\le p\le |V(G)|$. We are promised that either
   $\Ind(G)\ge p$ (\YES) or $\Ind(G)<p/c$ (\NO).}%
  {$p$}%
  {Decide whether $G$ has an independent set of size $p$.}

For every fixed $c>1$ this problem is NP-hard by Zuckerman's
gap reduction for Clique~\cite[Theorem~1.1]{Zuckerman07}.
Lin's reduction~\cite[Sections~3.1--3.2]{Lin21} gives
$\mathrm{W[1]}$-hardness with parameter $p$. In both cases we
complement the output graph. A clique in the original graph is
an independent set of the same size in its complement, and
conversely. We can use a gap of $2c$ in the starting problem
to obtain the strict inequality in the \NO{} case.

We may assume that $h=|V(G)|>4p+4$. If necessary add $4p+5$
new vertices, joining them to one another and to every old
vertex. The maximum size of an independent set does not
change, since the old graph is nonempty. This padding will
be useful for the Euclidean capacities.

\subsection{The sets and the cost of a solution}\label{sec:blocks}

Fix $p\ge2$ and put $k=p$. We use the idea of sharing clients
between the endpoints of an edge as in the supplier reduction
of Dai and Li~\cite[Section~3]{DaiLi26}. The same blocks will
serve as points of a Euclidean space in Section~\ref{sec:elower}.

\subparagraph*{A block for each edge.}
Set $B=(p-1)h+3$. The reason for the extra three elements will
become apparent in~\eqref{eq:one-short}.
For each edge $uv\in E(G)$, give its endpoints a common block
$X_{uv}$ of $B$ new elements. Give each vertex $v$ another
$h-\deg_G(v)$ private blocks of size $B$. All blocks are
disjoint, and only the endpoints of an edge use its block.
Let $S_v$ be the union of the $h$ blocks given to $v$. Thus
$|S_v|=t=hB$. For distinct $u,v$, the sets $S_u$ and $S_v$
share precisely the block $X_{uv}$ if $uv\in E(G)$ and are
disjoint otherwise. See Figure~\ref{fig:shared-edge-block}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize]
  \node[font=\footnotesize\bfseries] at (1,2.83) {Graph $G$};
  \node[cap vertex,cap blue] (gu) at (.05,1.85) {$u$};
  \node[cap vertex,cap red] (gv) at (1.95,1.85) {$v$};
  \node[cap vertex,draw=capink] (gw) at (1,.52) {$w$};
  \draw[cap edge] (gu)--(gv);
  \node[font=\footnotesize\bfseries] at (7.45,2.83)
       {The three blocks of each vertex};
  \begin{scope}[shift={(4.3,0)},x=2.1cm,y=.82cm]
    \foreach \row/\v in {2/u,1/v,0/w}
      \node[anchor=east] at (-.04,\row+.5) {$S_{\v}$};
    \foreach \row in {1,2}{
      \path[draw=capblue!48!capred,fill=capblue!48!capred!13,
            line width=.8pt] (.03,\row+.055) rectangle ++(.94,.89);
      \node at (.5,\row+.5) {$X_{uv}$};
    }
    \foreach \col in {1,2}{
      \path[cap blue] (\col+.03,2.055) rectangle ++(.94,.89);
      \path[cap red] (\col+.03,1.055) rectangle ++(.94,.89);
      \node at (\col+.5,2.5) {$P_{u,\col}$};
      \node at (\col+.5,1.5) {$P_{v,\col}$};
    }
    \foreach \col/\j in {0/1,1/2,2/3}{
      \path[draw=capink,fill=capink!5,line width=.65pt]
           (\col+.03,.055) rectangle ++(.94,.89);
      \node at (\col+.5,.5) {$P_{w,\j}$};
    }
  \end{scope}
\end{tikzpicture}
\caption{We illustrate the block construction on a three-vertex
graph before padding. The only edge is $uv$. Both occurrences of $X_{uv}$
denote the same block of $B$ elements. All blocks labeled $P$
are private to their respective vertices. Hence $S_u$ and
$S_v$ share one block and $S_w$ is disjoint from both.}
\label{fig:shared-edge-block}
\end{figure}

Put $q=\min\{p-1,\Ind(G)\}$. The following count will be
useful for the two general-metric constructions and for the
co-located Euclidean construction. In each of them, capacities
force the loads. In every feasible solution exactly $s_0$ open
centers correspond to choices of vertices. We call them the
vertex centers. All other centers together have a fixed cost $C_0$.

\begin{lemma}\label{lem:packing}
Let $u<v$. Suppose that each vertex center must have radius at
least $u$. Suppose also that the vertex centers of radius below
$v$ give distinct independent vertices, at most $p-1$ in number. Suppose further
that any independent set of size $q$ gives a feasible solution
in which $q$ vertex centers have radius at most $u$ and the
other $s_0-q$ have radius at most $v$. Then
\[
                 \OPT=C_0+qu+(s_0-q)v .
\]
\end{lemma}
\begin{proof}
If $a$ vertex centers have radius below $v$, their vertices
form an independent set and $a\le q$. Thus the cost is at least
$C_0+s_0v-a(v-u)\ge C_0+s_0v-q(v-u)$. Conversely there is an
independent set of size $q$. Its solution has cost at most
$C_0+qu+(s_0-q)v$ by the last assumption.
\end{proof}

\subsection{Positions for the general-metric construction}\label{sec:positions}

For Theorem~\ref{thm:metric-lower}, fix $1\le\rho<3$ and take
an integer $c>8/(3-\rho)$ in \textsc{Gap Independent Set}.
For $p\le c$ the promise forces a \YES{} answer, since
$\Ind(G)\ge 1$. Assume $p>c$. We set $k=p$ and obtain cost
$p+2$ in the \YES{} case and cost greater than $(3-2/c)p$ in
the \NO{} case. Since $p>c$ and $c>8/(3-\rho)$,
\begin{equation}\label{eq:hardness-gap}
 \rho\left(1+\frac{2}{p}\right)
 <\rho+\frac{6}{c}<3-\frac{2}{c}.
\end{equation}
Thus we can compare the cost returned by a $\rho$-approximation
with the rational threshold $(3-2/c)p$.

Give the vertices of $G$ just $p-1$ positions. A choice $(i,v)$
places $v$ in position $i$. Two choices \emph{conflict} if they
use the same position, the same vertex, or adjacent vertices.
This includes two copies of the same choice. We will ensure that at most one center per
position can have radius below three. With $p$ centers and
$p-1$ positions, we can use the last center to serve the
remaining clients.

Introduce one point $c_{i,v}$ for each choice. The set
$F=\{c_{i,v}:i\in[p-1],\,v\in V(G)\}$ has size $(p-1)h=B-3$.
We use these points as the candidate vertex centers in the
co-located construction.

\subparagraph*{A block for each position.}
Take two new points $a_0,b_0$ and let
$D=F\cup\{a_0,b_0\}\cup\bigcup_{v\in V(G)} S_v$. Put $s=|D|$.
For each position $i\in[p-1]$ make a new block $Q_i$ of size
$s$. Define
\begin{equation}\label{eq:blocks}
 M_{i,v}=Q_i\cup S_v,\qquad U=s+t .
\end{equation}
Every $M_{i,v}$ has size $U$. The set $D$ and the $p-1$
position blocks together have size $ps$. To obtain exactly
$pU$ clients, add a set $W$ of $pt$ new elements. Thus the
universe is the disjoint union
\[
 \Omega=D\sqcup Q_1\sqcup\cdots\sqcup Q_{p-1}\sqcup W,
 \qquad |\Omega|=ps+pt=pU.
\]

Choices in the same position share $Q_i$, choices of the same
vertex share $S_v$, and choices of adjacent vertices share an
edge block. Thus conflicting choices share at least $B$ elements,
since $s\ge t\ge B$. For nonconflicting choices, both parts
of the sets in~\eqref{eq:blocks} are disjoint.

A disjoint collection uses different positions and gives an
independent set of the same size. Conversely, any independent
set of at most $p-1$ vertices gives a disjoint collection by
putting its vertices in distinct positions. The largest such
collection therefore has size $q=\min\{p-1,\Ind(G)\}$.

\subparagraph*{One count for the two general-metric models.}
In both constructions the clients are $\Omega$ and $k=p$.
Each choice gives one candidate center of capacity $U$. All
other candidates, if any, have smaller capacity. Since there
are $pU$ clients, every solution opens exactly $p$ centers,
each serving $U$ clients. We count each copy separately.

We will check three properties in each construction. Every open
center has radius at least one. The center for $(i,v)$ reaches
$M_{i,v}$ at radius one and all of $\Omega$ at radius three.
Finally, two conflicting choices cannot both have radius below
three. These properties imply
\begin{equation}\label{eq:common-count}
 \OPT=3p-2q .
\end{equation}
To see this, apply Lemma~\ref{lem:packing} with
$s_0=p$, $C_0=0$, $u=1$ and $v=3$. The centers of radius
below three are nonconflicting, so they use distinct positions
and give independent vertices. For the converse, take $q$
independent vertices and give them distinct positions.
Open the corresponding centers and assign each its set at
radius one. Since $|F|=(p-1)h\ge p$, open $p-q$ other distinct
vertex centers. Partition the remaining $(p-q)U$ clients
into groups of size $U$ and give one group to each new center
at radius at most three. This proves the required converse.

In the \YES{} case $q=p-1$, so the optimum is $p+2$. In the
\NO{} case $q<p/c$, so the optimum exceeds $(3-2/c)p$.

\subsection{The co-located construction}\label{sec:colocated-hardness}

Take $\Omega$ as the point set. Give capacity $U$ to each point
of $F$ and $U-1$ to every other point. Form an unweighted
bipartite graph $J$ with one part $F\cup\{b_0\}$ and the other
part consisting of the remaining points. Join $b_0$ to every
point of the other part. Join each $c_{i,v}$ to $a_0$ and to
every point of $M_{i,v}$. Use shortest-path distances in $J$.

Two distinct points in the first part have distance two through
$a_0$, and two in the second part have distance two through $b_0$.
For each nonadjacent pair $c_{i,v},x$ on opposite sides, the
path $c_{i,v},a_0,b_0,x$ has length three. Bipartiteness
excludes a path of length two. Every $x\in W$ gives such a
pair, so the diameter is exactly three.

\subparagraph*{Why two consecutive capacities suffice.}
Only a point of $F$ can take a full load of $U$ clients. In
particular, the point $b_0$ cannot be opened. Since $U>1$,
every open center has radius at least one. By construction
$c_{i,v}$ reaches $M_{i,v}$ at radius one and all clients at
radius three.

Consider two conflicting choices $(i,u)$ and $(j,v)$. At radii
below three, the only clients they can reach in the opposite
part belong to $M_{i,u}\cup M_{j,v}\cup\{a_0\}$. Even if we
count every point of their own part, they reach at most
\begin{equation}\label{eq:one-short}
 2U-B+1+(|F|+1)=2U-1
\end{equation}
distinct clients, since $B=|F|+3$. They must serve $2U$ clients
between them. Thus they cannot both have radius below three.

This verifies all three properties. By~\eqref{eq:common-count}
and~\eqref{eq:hardness-gap}, a $\rho$-approximation distinguishes
the two cases. Since $p\le h$, we have $B=O(h^2)$, $t=hB$, $s\le |F|+2+ht$
and $|\Omega|=p(s+t)=O(h^5)$. We can build the graph and
its distance matrix in polynomial time. A deterministic
polynomial-time approximation would imply $\mathrm{P}=\mathrm{NP}$.
Since $k=p$, a deterministic FPT approximation parameterized by
$k$ would solve the promise problem in FPT time parameterized
by $p$, implying $\mathrm{FPT}=\mathrm{W[1]}$. This proves
Theorem~\ref{thm:metric-lower}.

The same lower bounds hold with soft capacities on these
co-located instances. Each copy must serve $U$ clients, and
\eqref{eq:one-short} applies even to two copies of one center.
The assignment attaining~\eqref{eq:common-count} already uses
distinct centers.

\subsection{Recovering an independent set from a saving}
\label{sec:metric-extraction}

We have so far compared the costs in two cases of a promise
problem. We next use the solution itself. Each time we save two
units from the cost $3p$, we can identify one more independent
vertex.

\begin{lemma}\label{lem:metric-extract}
Let $g$ be a computable nonnegative integer function. Suppose a
deterministic FPT algorithm for \CAPSOR{} in general metrics
has approximation factor at most $3-g(k)/k$ for all sufficiently
large $k$. Given a graph with an independent set of size $p$,
we can find an independent set of size at least
$\min\{p,g(p)\}/2-3$ in deterministic FPT time parameterized
by $p$, for all sufficiently large $p$. It suffices that the
approximation hold on the instances of Theorem~\ref{thm:metric-lower}.
\end{lemma}
\begin{proof}
Apply the construction above with $k=p$. Put $G_p=\min\{p,g(p)\}$.
Since $\Ind(G)\ge p$, equation~\eqref{eq:common-count} gives
$\OPT=p+2$. Let $b$ be the number of centers of radius below
three in the returned solution. Every open center has radius at
least one, and each of the other $p-b$ centers has radius at
least three. Thus
\begin{equation}\label{eq:metric-extract}
       3p-2b\le\left(3-\frac{G_p}{p}\right)(p+2),
       \qquad
       b\ge\frac{G_p}{2}\left(1+\frac2p\right)-3
          \ge\frac{G_p}{2}-3 .
\end{equation}
The $b$ centers give distinct independent vertices by
\eqref{eq:one-short}. A set with at least two vertices contains
no padding vertex, and for a singleton we can use any original
vertex. The construction and extraction take polynomial time
and the call to the approximation algorithm has parameter $p$.
The argument applies to soft capacities as well.
\end{proof}
\FloatBarrier

\section{The Euclidean lower bounds}\label{sec:elower}

We prove Theorem~\ref{thm:eu-lower} and derive the count needed
for the Euclidean part of Theorem~\ref{thm:poly-saving} using the sets $S_v$ of Section~\ref{sec:blocks}. We no longer
need positions. We put a point at the origin and force it to
be a center. This leaves $p-1$ places for the vertices. We
will compute the exact optimum in the original dimension
before reducing the dimension for the constant lower bound.

\subsection{Putting the clients on a sphere}\label{sec:sphere}

Take the graph $G$ and $p\ge2$ of Section~\ref{sec:blocks},
including the padding to $h>4p+4$. We have $k=p$,
$B=(p-1)h+3$, $|S_v|=t=hB$ and $q=\min\{p-1,\Ind(G)\}$.
Choose a rational number $x$ with $1/2<x<1/\sqrt2$ and put
\begin{equation}\label{eq:sphere}
     u=\frac{2x}{1+2x^2},\qquad
     \nu=\frac{1-2x^2}{1+2x^2}.
\end{equation}
Then $1/2<u<1/\sqrt2$, $\nu>0$ and $2u^2+\nu^2=1$.

Use a unit coordinate vector $\mathbf e_v$ for every vertex,
one extra vector $\mathbf e_*$ and a fresh coordinate vector
$\mathbf e_a$ for each element $a$ of the blocks. These
vectors are mutually orthogonal. Include the origin $o$ and
the point $c_v=\mathbf e_v$ for each vertex $v$. If $a$
belongs to the block of edge $vw$, put
\[
                 p_a=u(\mathbf e_v+\mathbf e_w)+\nu\mathbf e_a .
\]
For a private block of $v$ use $\mathbf e_*$ in place of
$\mathbf e_w$. All points are distinct, since $\nu>0$ and
every auxiliary point has a different last coordinate axis.
By~\eqref{eq:sphere} every nonorigin point is on the unit
sphere.

The distance from $c_v$ to $p_a$ is $d_1=\sqrt{2-2u}$ if
$a\in S_v$, and $d_2=\sqrt2$ otherwise. Two different vertex
points are also at distance $d_2$. In particular, $d_1<1<d_2$
and
\begin{equation}\label{eq:ratio}
        \frac{d_2}{d_1}=\frac1{\sqrt{1-u}}
       \longrightarrow\sqrt{2+\sqrt2}=\alpha
             \qquad\text{as }x\longrightarrow1/\sqrt2
             \text{ from below}.
\end{equation}
Figure~\ref{fig:sphere} shows the two coordinate directions
$\mathbf e_v$ and $\mathbf e_w$ corresponding to the endpoints
of the edge $vw$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Stealth]
 \begin{scope}[scale=3.08]
  \draw[->,capgray] (0,0)--(1.21,0) node[right] {$\mathbf e_v$};
  \draw[->,capgray] (0,0)--(0,1.16) node[above] {$\mathbf e_w$};
  \draw[capgray!65,dashed] (1,0) arc (0:90:1);
  \coordinate (p) at (.68,.68);
  \draw[capblue,thick] (1,0)--(p)--(0,1);
  \draw[densely dotted,capgray] (0,.68)--(p)--(.68,0);
  \node[below] at (.68,0) {$u$};
  \node[left] at (0,.68) {$u$};
  \node[cap dot] at (0,0) {};
  \node[below left] at (0,0) {$o$};
  \node[cap dot] at (1,0) {};
  \node[below] at (1,0) {$c_v$};
  \node[cap dot] at (0,1) {};
  \node[left] at (0,1) {$c_w$};
  \node[cap dot,fill=capred] at (p) {};
  \node[above right,text=capred,inner sep=3pt] at (p) {$p_a'$};
 \end{scope}
 \node[anchor=west,text width=6.7cm,align=left] at (5.08,1.72)
 {The projection is $p_a'=u(\mathbf e_v+\mathbf e_w)$.\\[3pt]
  The point $p_a$ has one more coordinate $\nu$ perpendicular to this plane.\\[5pt]
  $\norm{p_a-c_v}^2=(1-u)^2+u^2+\nu^2=2-2u$.\\[3pt]
  $\norm{p_a-c_j}^2=1+2u^2+\nu^2=2$ for $j\notin\{v,w\}$.};
\end{tikzpicture}
\caption{An element of the block for $vw$. The dashed arc is
the unit circle in the plane of the two endpoints. The red
point is the projection of $p_a$ onto this plane.}
\label{fig:sphere}
\end{figure}

\subparagraph*{Forcing the loads.}
There are $h^2-|E(G)|$ blocks, since each edge accounts for
two incidences and one common block. The number of points is
$n=(h^2-|E(G)|)B+h+1$. Give every auxiliary point capacity
one, every vertex point capacity $U=t+1$, and the origin
capacity $U_o=n-(p-1)U$. We have $n>pU$ since
$h^2-|E(G)|\ge h^2/2$ and $h>4p+4$. Thus $U_o>U>1$.
The $p$ largest capacities sum to exactly $n$. Every feasible
solution opens the origin and $p-1$ distinct vertex centers
and fills them all. The radius at the origin is exactly one
because it must serve more than one point.

\begin{lemma}\label{lem:exact-eu}
The optimum of this instance is
\begin{equation}\label{eq:exact-eu}
                   \OPT=1+q d_1+(p-1-q)d_2 .
\end{equation}
In every feasible solution the vertex centers of radius
below $d_2$ give an independent set.
\end{lemma}
\begin{proof}
Each vertex center must have radius at least $d_1$, since
it needs $U>1$ clients. Call it inexpensive if its radius is
below $d_2$. It can then serve only its incident auxiliary
points, itself and the origin. If $v,w$ are adjacent, their
sets share $B$ clients. The two centers together could serve
at most $2t-B+3<2(t+1)=2U$ clients at radii below $d_2$.
Hence inexpensive centers give independent vertices.

Conversely, choose $q$ independent vertices. Give each
corresponding center its own point and the $t$ clients in
its incident blocks. These assignments are disjoint and have
radius $d_1$. Open any other $p-1-q$ distinct vertex centers
and give each $U$ of the remaining clients, at distance at
most $d_2$. The origin takes exactly the $U_o$ clients left
over. Apply Lemma~\ref{lem:packing} with $s_0=p-1$, $C_0=1$,
and the two distances $d_1,d_2$.
\end{proof}

The common part of the two proofs can now be read directly
from the optima. In a general metric each independent vertex
saves two units from the cost $3p$. In the Euclidean instance
it saves $d_2-d_1$ from $1+(p-1)d_2$. In either case at most
$p-1$ vertices can contribute a saving.

\subparagraph*{Why the same constant occurs in the array.}
Suppose that $G$ contains a complete bipartite subgraph with
$\ell$ vertices on either side. Use its two sides as the row
and column centers in Lemma~\ref{lem:array}. For each edge take
one point of its block as the corresponding array entry. This
point has distance $d_1$ from its own row and column centers
and distance $d_2$ from every other center in the array. Thus
\[
 \frac{D_R}{d_1^2}=\frac{D_C}{d_1^2}
   =\frac{1}{\ell}+
      \left(1-\frac{1}{\ell}\right)\frac{d_2^2}{d_1^2}.
\]
By taking $\ell$ large and $x$ close to $1/\sqrt2$ from below,
we can make both ratios arbitrarily close to $2+\sqrt2$.
Thus the first bound in~\eqref{eq:averages} is sharp even for
arrays taken from this construction.

\subsection{A fixed factor in logarithmic dimension}\label{sec:dimension}

\begin{proof}[Proof of Theorem~\ref{thm:eu-lower}]
We give one reduction from \textsc{Gap Independent Set} for both
lower bounds. Fix $1\le\rho<\alpha$ and choose a rational number
$\rho'$ with $\rho<\rho'<\alpha$. We first obtain a gap for $\rho'$
so that we can afford a small change in distances when reducing
the dimension.

Choose $x$ in~\eqref{eq:sphere}
so that $d_2/d_1>\rho'$. Choose a fixed integer $c>1$ so
large that $d_2-(d_2-d_1)/c>\rho'd_1$. For all sufficiently
large $p$ this gives
\begin{equation}\label{eq:egap}
   \rho'\bigl(1+(p-1)d_1\bigr)
    <1+(p-1)d_2-(p/c)(d_2-d_1).
\end{equation}
Indeed the coefficient of $p$ is larger on the right, and
the other terms are constant. For the finitely many smaller
values of $p$ we can enumerate all $p$-sets of the graph in
polynomial time.

Apply the construction of Section~\ref{sec:sphere} to an instance
of \textsc{Gap Independent Set} with this value of $c$. In the
\YES{} case the optimum is $1+(p-1)d_1$. Any solution
with fewer than $p/c$ inexpensive centers costs more than
the right side of~\eqref{eq:egap}. Thus a $\rho'$-approximation
must give at least $p/c$ inexpensive centers in the \YES{}
case. In the \NO{} case this is impossible by
Lemma~\ref{lem:exact-eu}.

\subparagraph*{Reducing the dimension.}
The Johnson--Lindenstrauss lemma~\cite{JohnsonL84} allows us to
preserve all pairwise distances approximately in logarithmic
dimension. Achlioptas~\cite[Theorem~1.1]{Achlioptas03} showed
that a suitably scaled random sign matrix suffices. Here we
need a deterministic construction with bounded integer coordinates.
We can give one directly because the difference of two input
points has at most six nonzero coordinates.

There are $n$ coordinate axes. Choose a rational
$\zeta\in(0,1/5)$ and a dimension $D$ such that
\[
 \rho\sqrt{\frac{1+5\zeta}{1-5\zeta}}<\rho',
 \qquad
 D=\left\lceil\frac{4}{\zeta^2}\right\rceil\lceil\log_2(4n)\rceil .
\]
We map the unit coordinate vectors to sign vectors of length
$D$ with pairwise absolute inner products at most $\zeta D$.

To find these vectors, suppose some have already been chosen.
For any earlier vector its inner product $Z$ with a uniform
random sign vector is a sum of $D$ independent signs. Thus
$\E e^{\zeta Z}=(\cosh\zeta)^D\le e^{\zeta^2D/2}$, where the
inequality follows by comparing the power series. Markov's
inequality applied to both signs gives
$\Pr[|Z|>\zeta D]\le2e^{-\zeta^2D/2}$. Summing over fewer
than $n$ previous vectors gives a probability below one.
Trying all $2^D=n^{O_\rho(1)}$ sign vectors therefore finds
the next one deterministically.

Let $\Phi$ be the resulting linear map. For any difference
$z$ of two points, expanding the square and using
$(\sum_j|z_j|)^2\le6\sum_j z_j^2$ gives
\[
 \bigl|\norm{\Phi z}^2-D\norm z^2\bigr|
 \le \zeta D\sum_{i\ne j}|z_i z_j|
 \le 5\zeta D\norm z^2 .
\]
In particular the images remain distinct. Multiply all
coordinates by a common denominator of $u,\nu$. Each new
coordinate is a sum of at most three signed integers from
a fixed finite set, since $x$ is fixed. This final common
scaling has no effect on approximation factors.

Every radius, and hence every sum of radii, changes by a
factor between $\sqrt{D(1-5\zeta)}$ and $\sqrt{D(1+5\zeta)}$
before the common scaling. The map preserves the identity and
capacity of every point. Thus we can use the same centers and
assignment in both spaces. A $\rho$-approximation in the image
gives an assignment of cost at most
$\rho\sqrt{(1+5\zeta)/(1-5\zeta)}\,\OPT<\rho'\OPT$
in the original space. There we count the vertex centers of
radius below $d_2$ by comparing squared distances with $d_2^2=2$.
We answer \YES{} if and only if this count is at least $p/c$.
The preceding gap proves that the answer is correct in both cases.

\subparagraph*{Running time of the reduction.}
Since $p\le h$, we have $B=O(h^2)$ and
$n=(h^2-|E(G)|)B+h+1=O(h^4)$. For fixed $\rho$, the search
for the $n$ sign vectors takes polynomial time since
$2^D=n^{O_\rho(1)}$. The original coordinates are rational,
so the final comparisons are exact and also take polynomial time.

By Section~\ref{sec:gap}, \textsc{Gap Independent Set} is NP-hard
for this fixed $c$. A deterministic polynomial-time
$\rho$-approximation would therefore imply $\mathrm{P}=\mathrm{NP}$.
The reduction sets $k=p$. Hence a deterministic FPT
$\rho$-approximation parameterized by $k$ would solve the same
$\Wone$-hard problem in FPT time parameterized by $p$, implying
$\FPT=\Wone$.
\end{proof}

In particular, a running time $f(k)2^{O(d)}|\mathcal I|^{O(1)}$
for any fixed factor below $\alpha$ would still imply
$\FPT=\Wone$, since $d=O_\rho(\log n)$ on these instances.

\subsection{How much can we save below the threshold?}\label{sec:esaving}

We now let the rational parameter of the construction depend
on $p$. We work in the original dimension. This avoids a
dimension reduction whose polynomial running time could
depend on the parameter.

\begin{lemma}\label{lem:extract}
Let $g$ be a computable nonnegative integer function. Suppose
a deterministic FPT algorithm for Euclidean \CAPSOR{} guarantees
a factor at most $\alpha-g(k)/k$ for all sufficiently large
$k$. Then, on a graph having an independent set of size $p$,
we can find an independent set of size at least
$\min\{p,g(p)\}-3$ in deterministic FPT time parameterized by
$p$, for all sufficiently large $p$.
\end{lemma}
\begin{proof}
Write $G_p=\min\{p,g(p)\}$. Use~\eqref{eq:sphere} with a
rational $x$ such that $d_2/d_1\ge\alpha-1/p$.
We can find one by taking increasing binary truncations of
$1/\sqrt2$ from below and testing~\eqref{eq:ratio}. The
comparisons are between algebraic numbers of bounded degree
and can also be made by isolating the square roots and
squaring. The search terminates by~\eqref{eq:ratio} and its
bit cost depends only on $p$. Thus the reduction still takes
FPT time. Use the padding of Section~\ref{sec:gap} if needed.
If the returned independent set has at least two vertices,
it uses no padding vertex. For size one we can always choose
an original vertex.

In the \YES{} case, let $m_0$ be the number of inexpensive
vertex centers in the returned solution. We have
\[
  1+(p-1)d_2-m_0(d_2-d_1)
  \le \left(\alpha-\frac{G_p}{p}\right)
                         \bigl(1+(p-1)d_1\bigr).
\]
Put $r=d_2/d_1$. Rearranging and dividing by $d_1$ gives
\[
 \begin{aligned}
  m_0(r-1)
    &\ge (p-1)(r-\alpha)
           +\frac{G_p}{p}\left(p-1+\frac1{d_1}\right)
           -\frac{\alpha-1}{d_1}\\
    &\ge G_p-3 .
 \end{aligned}
\]
The last step uses $r\ge\alpha-1/p$, $1/2<d_1<1$ and
$\alpha<2$. Since $0<r-1<1$, we get $m_0\ge G_p-3$.
Lemma~\ref{lem:exact-eu} recovers the required vertices.
\end{proof}
\FloatBarrier

\section{Lower bounds on the saving as a function of \texorpdfstring{$k$}{k}}
\label{sec:saving}

We now prove Theorem~\ref{thm:poly-saving} and give the matching
lower bound on the order of the saving under the Clique hypothesis.
Let $\tau=3$ for general metrics and $\tau=\alpha$ for Euclidean
space of arbitrary dimension. In the first case we use only the
bipartite graph metrics with two consecutive capacities constructed
in Section~\ref{sec:colocated-hardness}.

Suppose a deterministic FPT algorithm in one of the settings
achieves $\tau-g(k)/k$ for all sufficiently large $k$, for a
computable nonnegative integer function $g$. On a graph having
an independent set of size $p$, Lemma~\ref{lem:metric-extract}
or Lemma~\ref{lem:extract}, respectively, gives an independent
set of size at least
\begin{equation}\label{eq:both-extractions}
               \frac{\min\{p,g(p)\}}{2}-3
\end{equation}
for all sufficiently large $p$. We use the weaker of the two
estimates so that the rest of the proof applies to both settings.
Given a graph on at least $p$ vertices, apply the construction to
its complement and
check the size and independence of the returned set. A set
that passes the check is a clique in the input graph. The
construction gives a feasible instance even if the input graph
has no $p$-clique. The size guarantee is needed only when it does.

The size of the clique we can recover determines which hardness
result we need. Lin~\cite{Lin21} proved $\Wone$-hardness for
every constant approximation factor for parameterized Clique.
Karthik C.~S. and Khot~\cite[Theorem~1]{KarthikK22} obtained
hardness for subpolynomial factors by randomized reductions.
For example, if $g(p)=\lfloor\sqrt p\rfloor$,
\eqref{eq:both-extractions} guarantees only about $\sqrt p/2$
vertices of a clique. To use this guarantee, we need a
polynomial gap and a deterministic reduction.

\begin{proof}[Proof of Theorem~\ref{thm:poly-saving}]
Suppose the stated approximation exists. Choose a rational
$0<\varepsilon'<\varepsilon$ and put
$g(k)=\lfloor k^{\varepsilon'}\rfloor$. For sufficiently large
$k$, $g(k)\le ck^\varepsilon$, so the assumed approximation
suffices for~\eqref{eq:both-extractions}. For sufficiently
large $p$ the number in~\eqref{eq:both-extractions} is at least
$p^{\varepsilon'/2}$.

Chen, Laekhanukit, and Zheng~\cite[Theorem~1.1]{CLZ26} proved
that for any fixed $0<\lambda<1$, distinguishing $p$-partite
graphs of clique number $p$ from those of clique number below
$p^\lambda$ is $\Wone$-hard under deterministic FPT reductions.
Set $\lambda=\varepsilon'/2$. If there is a $p$-clique, our
procedure finds at least $p^\lambda$ vertices of a clique.
If the clique number is below $p^\lambda$, the check fails.
For graphs with fewer than $p$ vertices we can reject on the
promise. Brute force handles the finitely many smaller parameter
values. This gives a deterministic FPT algorithm for the promise
problem, proving $\FPT=\Wone$.
\end{proof}

For the next statement we use the \emph{Clique hypothesis}
that no deterministic algorithm decides whether an $N$-vertex
graph contains a clique of size $s$ in time $N^{o(s)}$.
It allows us to consider even a multiplier growing more slowly
than every positive power of $k$.

\begin{corollary}\label{cor:full-saving}
Assume the Clique hypothesis. For every unbounded computable
nonnegative integer function $g$, no deterministic FPT algorithm
for \CAPSOR{} can guarantee an approximation factor at most
$3-g(k)/k$ in general metrics for all sufficiently large $k$.
The same holds for $\alpha-g(k)/k$ in Euclidean space of
arbitrary dimension.
\end{corollary}
\begin{proof}
By Laekhanukit~\cite[Theorem~1]{Laek26}, under this hypothesis
there is no deterministic FPT algorithm distinguishing graphs
of clique number $p$ from those of clique number less than
$f(p)$, for any unbounded computable integer function with
$1\le f(p)\le p$. Suppose one of the two approximations exists
and put
\[
       f(p)=\max\left\{1,
            \left\lfloor\frac{\min\{p,g(p)\}}2\right\rfloor-3
                  \right\}.
\]
The function is computable and unbounded even if $g$ is not
monotone. Indeed for every integer $b$ there are arbitrarily
large $p$ with $g(p)\ge 2b+6$. Taking also $p\ge 2b+6$ gives
$f(p)\ge b$.

When $f(p)=1$ it suffices to check whether the graph is nonempty.
For $f(p)>1$ use the procedure above and test for a returned clique
of size at least $f(p)$. A graph of clique number $p$ passes by
\eqref{eq:both-extractions}. A graph of clique number below $f(p)$
cannot pass. Again we can reject graphs with fewer than $p$
vertices on the promise and test for a $p$-clique directly at
the finitely many smaller parameters. This contradicts the
stated result.
\end{proof}

Thus the savings in Theorems~\ref{thm:metric-upper}
and~\ref{thm:eu-upper} have the right order under the Clique
hypothesis. The restriction to unbounded multipliers matters.
In Remark~\ref{rem:more} the multiplier is a fixed constant.
Allowing it to grow with $k$ in that argument would also allow
the polynomial exponent to grow with $k$.
\FloatBarrier

\section{The supplier model in general metrics}\label{sec:supplier}

In the supplier model of Section~\ref{sec:common} we serve all
clients using at most $k$ facility copies. We pay the sum of
their radii. A facility may be used once with hard capacities
and several times with soft capacities.

Dai and Li~\cite[Theorems~1.3, 1.4, and 1.6]{DaiLi26} obtained
a deterministic FPT $(5+\varepsilon)$-approximation for general
hard capacities and randomized FPT approximations with factors
$3+\varepsilon$ for uniform hard capacities and
$3.795+\varepsilon$ for soft capacities. They also ruled out
every fixed factor below $3$ for deterministic polynomial-time
and FPT algorithms with uniform hard capacities, assuming
$\mathrm{P}\ne\mathrm{NP}$ and $\FPT\ne\Wone$,
respectively~\cite[Theorems~1.1 and~1.2]{DaiLi26}.
Both lower bounds carry over to nonuniform hard capacities since
this case includes all uniform instances. In
Section~\ref{sec:soft-hardness} we show that their construction
also gives both lower bounds for uniform soft capacities.
Section~\ref{sec:eu-variants} considers Euclidean space.

\subsection{Allowing several copies of a facility}

\begin{corollary}\label{cor:supplier-upper}
For $k\ge2$, the supplier problem in general metrics with hard
or soft capacities admits a deterministic $\rgm$-approximation
in time
$2^{O(k^2)}|\mathcal I|^{O(1)}$.
For $k=1$ we can solve the problem exactly in polynomial time.
\end{corollary}

\begin{proof}
The algorithm in Sections~\ref{sec:metric-upper}
and~\ref{sec:analysis} already treats clients and facilities
separately. It works with hard capacities even when distinct
objects have distance zero.

For soft capacities, return the empty assignment if there are no
clients. Otherwise replace each facility $f$ by
$\min\{k,|\clients|\}$ distinct facilities at the same location,
each of capacity $U_f$. These facilities inherit all distances
from $f$ and have hard capacities.

Discarding empty clusters leaves at most $\min\{k,|\clients|\}$
open copies in any soft-capacity solution. For each $f$, map
its open copies to distinct facilities created from $f$.
Conversely, interpret each open facility in the expanded
instance as one copy of the facility it came from. In both
directions we keep the assigned clients, so the loads and
radii are unchanged.

The expansion preserves $k$ and the optimum. It creates at most
$|\fac||\clients|$ facilities and only copies distances and
capacities from the original input. Hence the expanded instance
has encoding length polynomial in $|\mathcal I|$. Applying the
hard-capacity algorithm gives the claimed running time.
\end{proof}

The same expansion gives the result for co-located soft
capacities. In Euclidean space we can give all copies of a
facility its original coordinates. We will use this observation
in Section~\ref{sec:eu-variants}.

\subsection{Uniform soft capacities}\label{sec:soft-hardness}

Giving each point a client copy and a facility copy at distance
zero transfers the co-located lower bounds of
Section~\ref{sec:metric-lower} to the supplier model. With separate
clients and facilities, we can also make all capacities equal
and all facility--client distances positive. We first use the
construction of Section~\ref{sec:positions}, which keeps $k=p$
and will also give the bounds on the saving. We then show how
to obtain the same hardness result from Dai and Li's construction.

\begin{corollary}\label{cor:supplier-soft-lower}
For every fixed $1\le\rho<3$, a deterministic $\rho$-approximation
for capacitated sum of radii with uniform soft capacities in the
supplier model would imply $\mathrm{P}=\mathrm{NP}$ if it runs
in polynomial time, and $\mathrm{FPT}=\mathrm{W[1]}$ if it runs
in FPT time parameterized by $k$. The result holds when all
facility--client distances are in $\{1,3\}$.
\end{corollary}

\begin{proof}
Use the same instance of \textsc{Gap Independent Set} and the
sets from Sections~\ref{sec:blocks} and~\ref{sec:positions}. Every element of $\Omega$ is
a client. For each $i\in[p-1]$ and $v\in V(G)$, introduce a new
facility $f_{i,v}$ of capacity $U$. Set $k=p$. The distance
from $f_{i,v}$ to a client is one if the client belongs to
$M_{i,v}$ and three otherwise. Two distinct facilities have
distance two, as do two distinct clients.

These distances define a metric. In any triangle on three
distinct objects, two objects have the same kind and are at
distance two. The other two distances have sum at least two
and differ by at most two.

We check the properties used in~\eqref{eq:common-count}. Every
copy must serve $U$ clients and has radius at least one.
Facility $f_{i,v}$ reaches $M_{i,v}$ at radius one and all
clients at radius three. A copy of radius below three must
serve its entire set $M_{i,v}$, since this set has exactly
$U$ clients. Two conflicting choices have intersecting sets,
so they cannot both have radius below three. This includes
two copies of the same facility.

Thus~\eqref{eq:common-count} gives
$\OPT=3p-2\min\{p-1,\Ind(G)\}$. By~\eqref{eq:hardness-gap}
a $\rho$-approximation distinguishes the two cases. The
construction has polynomial size and $k=p$, giving both lower
bounds.
\end{proof}

The assignment attaining~\eqref{eq:common-count} uses distinct
facilities. Thus the same formula holds with uniform hard
capacities. Together with Corollary~\ref{cor:supplier-upper},
this gives the same threshold of $3$ for deterministic FPT
approximation in both uniform-capacity supplier problems under
$\mathrm{FPT}\ne\mathrm{W[1]}$.

\subparagraph*{Extending the argument of Dai and Li to soft capacities.}
Dai and Li~\cite[Lemma~3.1]{DaiLi26} use the fact that their
auxiliary facility can be opened only once. For a second proof
of Corollary~\ref{cor:supplier-soft-lower}, we show that even
with soft capacities at most two copies can have radius one.

Fix $1\le\rho<3$ and an integer $c>6/(3-\rho)$. For this $c$,
\textsc{Gap Independent Set} remains NP-hard and $\Wone$-hard
parameterized by $p$ on regular graphs of positive
degree~\cite[Theorems~3.1 and~3.2]{DaiLi26}. Let $G$ be such a
graph with $h=|V(G)|$ vertices and degree $d$. Recall that $p\le h$.
In the construction of Dai and Li~\cite[Section~3]{DaiLi26},
$k=p+1$, each facility has capacity $U=|E(G)|+d$, and there
are $kU$ clients. Hence every solution opens exactly $k$ copies
and assigns $U$ clients to each. All facility--client distances
are either one or three.

There is one client for each edge, a separate block of $|E(G)|$
clients for each position $i\in[p]$, and $(p+1)d$ additional
clients. The ordinary facility for position $i$ and vertex $v$
reaches exactly the block of $i$ and the $d$ edges incident to
$v$ at radius one. A copy of radius one must serve all of them.
Thus two such copies cannot use the same position, the same
vertex, or adjacent vertices. They give distinct independent
vertices.

The auxiliary facility reaches exactly the edge clients and the
additional clients at radius one. If $b$ of its copies have
radius one, they serve disjoint sets of $U$ clients each.
Since $2|E(G)|=hd$, we obtain
\[
 b\le\frac{|E(G)|+(p+1)d}{|E(G)|+d}
   =1+\frac{2p}{h+2}<3 .
\]

In the \YES{} case, place $p$ independent vertices in distinct
positions. The corresponding facilities serve disjoint sets of
$U$ clients at radius one. Only edge clients and additional
clients remain, so the auxiliary facility serves the remaining
$U$ clients at radius one. Thus $\OPT=k$.

In the \NO{} case, fewer than $p/c+2$ copies have radius one
and all others have radius three. Since $1\le\Ind(G)<p/c$,
we have $k>p>c$. Hence
\[
  \OPT>3k-2(p/c+2)>(3-6/c)k>\rho k .
\]
Thus the same polynomial-size construction with $k=p+1$
gives both lower bounds for uniform soft capacities.

\subsection{The dependence on the number of centers}

\begin{corollary}\label{cor:supplier-saving}
Theorem~\ref{thm:poly-saving} and Corollary~\ref{cor:full-saving}
with $\tau=3$ hold in the supplier model even for uniform
capacities, hard or soft, and facility--client distances in
$\{1,3\}$.
\end{corollary}
\begin{proof}
In the first proof of Corollary~\ref{cor:supplier-soft-lower},
every center of radius below three identifies a distinct
independent vertex, and every other center has radius three.
This holds also for copies of a facility. On a graph with an
independent set of size $p$ the optimum is $p+2$ and $k=p$.
Thus the count in~\eqref{eq:metric-extract} applies without
change, and the two implications in Section~\ref{sec:saving}
follow with the same assumptions.
\end{proof}
\FloatBarrier

\section{Soft capacities and uniform hard capacities in Euclidean space}
\label{sec:eu-variants}

For nonuniform hard capacities, Theorem~\ref{thm:eu-upper}
applies to the Euclidean supplier problem. Both lower bounds in
Theorem~\ref{thm:eu-lower} also carry over. Give each input
point a client and a facility at its original coordinates, as
in Section~\ref{sec:common}. Every feasible assignment keeps
its cost in both directions.

What happens if the capacities are uniform or we can open
several copies of a facility? In either case we can save a
positive constant below $\alpha$. Table~\ref{tab:eu-variants}
summarizes the bounds. Each open copy counts towards $k$ and
contributes its own radius to the cost.

\begin{table}[!htbp]
\centering
\caption{Our bounds for deterministic FPT approximation in the
Euclidean supplier model. The last column rules out every fixed
factor below the stated value unless $\FPT=\Wone$. All upper
bounds also hold in the co-located model. For that model we
prove the lower bound in the first row only.}
\label{tab:eu-variants}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Capacities & Approximation factor & FPT lower bound\\
\midrule
Nonuniform hard & $\alpha-1/(500k)$ & $\alpha$\\
Uniform hard & $\alpha-\max\{1/(500k),1/10000\}$ & $\sqrt{9787/3771}$\\
Soft, possibly nonuniform & $\alpha-\max\{1/(500k),1/10000\}$ & $\sqrt{9787/3771}$\\
\bottomrule
\end{tabular*}
\end{table}
\FloatBarrier

\Needspace{9\baselineskip}
\subsection{Replacing clusters in an optimal solution}
\label{sec:eu-replace}

\begin{theorem}\label{thm:eu-variants}
In Euclidean space of arbitrary dimension, suppose that the
capacities are soft or that they are uniform and hard. Soft
capacities may be nonuniform. For both the co-located model
and the supplier model we obtain a deterministic
$\bigl(\alpha-\max\{1/(500k),1/10000\}\bigr)$-approximation in
time $2^{O(k^2)}|\mathcal I|^{O(1)}$.
\end{theorem}

For hard capacities we use the search of Section~\ref{sec:esearch}
directly. For soft capacities we first make
$\min\{k,|\clients|\}$ copies of each facility as in the proof
of Corollary~\ref{cor:supplier-upper}. Give each copy its own
identifier and the coordinates and capacity of the original
facility. The search distinguishes identifiers, even at
distance zero. This preserves the optimum and increases the
input length by at most a polynomial factor.

What do we gain from the assumption on the capacities? Recall
from~\eqref{eq:eu-saving-mass} that the search saves at least
$\Delta W/500$ below $\alpha\OPT$, where $W$ is the sum of the
native radii outside $\mathcal D$. It suffices to show that
$\OPT\le20\Delta W$. We prove this by constructing a second
feasible solution from the optimum. The algorithm never needs
to find this solution.

\subparagraph*{Grouping the original clusters.}
Fix an optimum with $m\ge2$ nonempty clusters and $\OPT>0$.
Follow the consistent choices until we can complete a trial
as in Sections~\ref{sec:batch} and~\ref{sec:eend}. In particular,
no single move required in the analysis is possible. Use the
resulting order of the regions and measure lengths in units
of $\Delta$.
Throughout this argument $o_i$ and $C_i$ are the center and
the clients of the \emph{original} cluster $i$ in the optimum.
In the soft case an original label specifies one open copy.

Recall that $\mathcal D$ consists of the medium labels with
$6/5\le h_i<1.87$. For $i\in\mathcal D$ all clients of $C_i$
are far at $i$. At this step $T_\bot=\varnothing$, so the
sets $T_H$, $H\in\resolved$, partition all clients. Choose
$H(i)$ maximizing $|C_i\cap T_H|$. Since there are at most
$k$ types, $|C_i\cap T_{H(i)}|\ge N_i/k$. Put
\[
 I_H=\{i\in\mathcal D:H(i)=H\},\qquad
 \mathcal A=\{H\in\resolved:I_H\ne\varnothing\}.
\]
For each $H\in\mathcal A$ choose a single label $j(H)$
maximizing $|C_j\cap T_H|$ over \emph{all} $j\in[m]$. We
make these choices before moving any client. Several types
may choose the same label.

\begin{lemma}\label{lem:eu-group}
For every $H\in\mathcal A$ we have $j(H)\notin\mathcal D$ and
\begin{equation}\label{eq:eu-group-load}
           \sum_{i\in I_H} N_i\le |C_{j(H)}\cap T_H|.
\end{equation}
If $i\in I_H$ and $C_j\cap T_H\ne\varnothing$, the center
$o_j$ reaches all of $C_i$ at radius $s_j+12q_H$. If also
$j\in\mathcal D$, radius $17q_H$ suffices.
\end{lemma}
\begin{proof}
Fix $H\in\mathcal A$. Since $I_H$ is nonempty, so is $T_H$.
The original clusters partition the clients. Hence the choice
of $j(H)$ gives $|C_{j(H)}\cap T_H|\ge |T_H|/m\ge |T_H|/k$.

Now consider any $u\in\mathcal D$. All clients of $C_u$ are
far at $u$, and none is free by~\eqref{eq:early-touch}.
Thus $d_{uH}=|C_u\cap T_H|$ is the demand of a single recorded
type. If it is positive, its reserve list gives at least
$Md_{uH}$ distinct clients in $T_H$ by~\eqref{eq:manynative}.
This applies also if $u$ is direct. Hence $d_{uH}\le |T_H|/M$,
including when the demand is zero. Since $M\ge 2k^3>k$
by~\eqref{eq:eparams}, every such cluster contains strictly
fewer than $|T_H|/k$ clients of $T_H$.
This proves that $j(H)\notin\mathcal D$.

For each $i\in I_H$, the choice of $H(i)$ gives
$N_i\le k d_{iH}$. Summing over at most $k$ labels gives
\[
   \sum_{i\in I_H}N_i
   \le \frac{k^2}{M}|T_H|\le \frac{|T_H|}{k}
   \le |C_{j(H)}\cap T_H|.
\]

It remains to bound the radii. For any $u\in\mathcal D$ with
$C_u\cap T_H\ne\varnothing$, the demand at $H$ is positive.
Lemma~\ref{lem:dist} gives $h_u\le1+q_H/r_u$. Since
$h_u\ge6/5$, we have
\begin{equation}\label{eq:eu-touch}
                       s_u\le r_u\le5q_H .
\end{equation}
This holds even if $H(u)\ne H$.

Now fix $i\in I_H$ and $j$ with $C_j\cap T_H\ne\varnothing$.
For $x\in C_i$, choose $y\in C_i\cap T_H$ and
$z\in C_j\cap T_H$. Both $y$ and $z$ lie within $q_H$ of
$a_H$. Since $x$ and $y$ are served by $o_i$ in the optimum,
\[
 \norm{x-o_j}\le \norm{x-y}+\norm{y-z}+\norm{z-o_j}
          \le 2s_i+2q_H+s_j\le 12q_H+s_j .
\]
If $j\in\mathcal D$, apply~\eqref{eq:eu-touch} also to $j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:eu-variants}]
The search handles infeasibility, cost zero and a one-center
optimum directly. Otherwise use the groups just constructed.
Keep every original cluster outside $\mathcal D$ unchanged.
These clusters cost at most $W$ in the current units.
We describe how to serve all the remaining clients. Each
belongs to exactly one set $\bigcup_{i\in I_H}C_i$.
Since the labels of $\mathcal A$ are compact, they all lie
outside $\mathcal D$. In particular,
\begin{equation}\label{eq:eu-group-radii}
 \sum_{H\in\mathcal A}q_H\le
 \sum_{H\in\mathcal A}r_H\le(1+\mu)W .
\end{equation}

\subparagraph*{Soft capacities.}
Put $\mathcal J=\{j(H):H\in\mathcal A\}$. By
Lemma~\ref{lem:eu-group}, every $j\in\mathcal J$ lies outside
$\mathcal D$, so its original copy still serves $C_j$.
For each $j\in\mathcal J$ open \emph{one} new copy at $o_j$.
Assign to it all clients of the clusters in $I_H$ for every
$H$ with $j(H)=j$.
If two original labels in $\mathcal J$ refer to copies of the
same facility, each gets its own new copy there.

To check capacity at the new copy, sum~\eqref{eq:eu-group-load}
over the types choosing $j$. The sets $T_H$ are disjoint, so
\[
 \sum_{H:j(H)=j}\ \sum_{i\in I_H}N_i
 \le \sum_{H:j(H)=j}|C_j\cap T_H|\le N_j\le U_{o_j}.
\]
The number of copies used is
$m-|\mathcal D|+|\mathcal J|\le m$, since
$|\mathcal J|\le|\mathcal A|\le|\mathcal D|$.

For $j\in\mathcal J$ let $Q_j=\max_{H:j(H)=j}q_H$.
Lemma~\ref{lem:eu-group} bounds the radius of the new copy at
$o_j$ by $s_j+12Q_j$. Since $\mathcal J\cap\mathcal D=\varnothing$,
we have $\sum_{j\in\mathcal J}s_j\le W$. Moreover,
$\sum_{j\in\mathcal J}Q_j\le\sum_{H\in\mathcal A}q_H$ since
each type chose just one label. Including the unchanged
clusters, the cost is at most $2W+12\sum_{H\in\mathcal A}q_H$.

\subparagraph*{Uniform hard capacities.}
For each $H\in\mathcal A$ keep one original center $o_i$
with $i\in I_H$ and assign to it every client of every
cluster in $I_H$. By~\eqref{eq:eu-group-load} this requires
at most $N_{j(H)}$ places, which is at most the common
capacity. The groups are disjoint subsets of $\mathcal D$,
so these centers are distinct from one another and from
all unchanged centers. We use $m-|\mathcal D|+|\mathcal A|\le m$
centers. For each $H\in\mathcal A$ the retained label belongs
to $\mathcal D$ and its cluster meets $T_H$. Thus
Lemma~\ref{lem:eu-group} gives radius at most $17q_H$ for
that group. The cost is at most
$W+17\sum_{H\in\mathcal A}q_H$.

\subparagraph*{Comparing with the optimum.}
Both constructions are feasible with at most $m\le k$ centers.
By optimality and~\eqref{eq:eu-group-radii},
\[
 \frac{\OPT}{\Delta}
 \le \max\{2+12(1+\mu),\,1+17(1+\mu)\}W <20W .
\]
Thus~\eqref{eq:eu-saving-mass} saves at least $\OPT/10000$
below $\alpha\OPT$. The same inequality already saves
$\OPT/(500k)$, giving the larger of the two savings.
The search and its running time are unchanged.
\end{proof}

\subsection{A lower bound for the Euclidean supplier problem}
\label{sec:eu-uniform-gap}

In the first proof of
Corollary~\ref{cor:supplier-soft-lower}, the capacity of each
facility equals the number of clients it can reach at small
radius. Consequently, a second copy cannot also serve a full
load at small radius. We use the same observation here. The
main issue is to realize the required intersections by Euclidean
balls of equal radius.

\begin{theorem}\label{thm:eu-uniform-gap}
Fix $1\le\rho<\sqrt{9787/3771}$. For the Euclidean supplier
problem with uniform capacities, hard or soft, a deterministic
$\rho$-approximation would imply $\mathrm{P}=\mathrm{NP}$ if it
runs in polynomial time, and $\FPT=\Wone$ if it runs in FPT
time parameterized by $k$. This holds even when all clients
and facilities are distinct points with bounded integer
coordinates.
\end{theorem}
\begin{proof}
Let $R=\sqrt{3771}$ and $D=\sqrt{9787}$. We will arrange that
each facility has exactly $U$ clients at distance $R$, where
$U$ is the common capacity. Its distance to every other client
will be between $D$ and $2R$. We use the choices of
Section~\ref{sec:positions}, with a new set of clients for each
choice.

Take an instance $(G,p)$ of \textsc{Gap Independent Set} from
Section~\ref{sec:gap} with a fixed integer
$c>\max\{3,(D+\rho R)/(D-\rho R)\}$. If $p\le c$, the promise
forces a \YES{} answer since $G$ is nonempty. Hence assume
$p>c$, write $h=|V(G)|\ge p$, and set $k=p$. For each choice
$a=(i,v)$ with $i\in[p-1]$ and $v\in V(G)$ make a facility
$c_a$. Two choices conflict if they use the same position,
the same vertex, or adjacent vertices.

\subparagraph*{The clients shared by two choices.}
Start with an empty set $X_a$ for each choice $a$. For every
unordered pair of conflicting choices $a,b$ in different
positions add one new client to both $X_a$ and $X_b$. For a fixed choice there are at most
$t=(p-2)h$ such pairs, since there are $p-2$ other positions.
Add private clients to each $X_a$ until $|X_a|=t$. Put
$X=\bigcup_a X_a$ and $N=|X|$. Each client of $X$ occurs in at
most two sets. Counting the $(p-1)ht$ incidences gives
$N\ge(p-1)ht/2>pt$, where the strict inequality uses $h\ge p\ge4$.

\subparagraph*{One set of clients for each position.}
For each position $i$ add a set $Q_i$ of $s=N-pt$ new clients,
disjoint from $X$ and the other position sets. For $a=(i,v)$
put $M_a=Q_i\cup X_a$ and set $U=s+t$. The choice of $s$
ensures that
\[
          |\clients|=N+(p-1)s=p(s+t)=pU .
\]
Thus every feasible solution opens exactly $p$ copies and
fills each to capacity. Each $M_a$ has size $U$. Since $s>0$,
choices at the same position share clients. Choices at
different positions share a client precisely when their
vertices coincide or are adjacent. In particular, two copies
of the same facility have the same set $M_a$.

\subparagraph*{The coordinates.}
Use mutually orthogonal unit coordinate vectors $e_i$ for
positions, $f_a$ for choices and $u_x$ for clients. Include
a dummy position $0$ and a dummy choice $\star$ at that
position, with no facility. For a private client of $X_a$ we
will use $\star$ as its second choice. Place the facilities
and clients as follows.
\begin{itemize}
\item For $a=(i,v)$ put $c_a=47e_i+59f_a$.
\item For $x\in Q_i$ put $x=64e_i+u_x$.
\item For a client $x\in X$ with choices $a,b$ at positions
$i,j$, respectively, put
$x=23(e_i+e_j)+51(f_a+f_b)+u_x$.
For a private client use $b=\star$ and $j=0$.
\end{itemize}
The coordinate $u_x$ makes each client distinct and adds
one to its squared distance from every facility. A client
in $X$ can share a position coordinate with $c_a$ even when
it does not share the choice coordinate $f_a$.

Fix $a=(i,v)$. Table~\ref{tab:eu-uniform-dist} gives the
squared distances from $c_a$. We use
$\norm{x-c_a}^2=\norm{x}^2+\norm{c_a}^2-2\ip{x}{c_a}$.
Here $\norm{c_a}^2=5690$. Clients in a position set have squared
norm $4097$, and clients of $X$ have squared norm $6261$.
For $x\in X_a$ the inner product with $c_a$ is
$47\cdot23+59\cdot51$. If $x\in X\setminus X_a$, only the
position coordinate can contribute. The two kinds of clients
in $M_a$ are therefore at the same distance from $c_a$.

\begin{table}[!htbp]
\centering
\caption{Squared distances from the facility $c_a$ for $a=(i,v)$.
A client in $X$ uses position $i$ if one of its two choices is at $i$.}
\label{tab:eu-uniform-dist}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Client $x$ & $\ip{x}{c_a}$ & $\norm{x-c_a}^2$\\
\midrule
$x\in Q_i$ & $64\cdot47$ & $3771$\\
$x\in X_a$ & $23\cdot47+51\cdot59$ & $3771$\\
$x\in Q_j$, $j\ne i$ & $0$ & $9787$\\
$x\in X\setminus X_a$ using position $i$ & $23\cdot47$ & $9789$\\
$x\in X$ not using position $i$ & $0$ & $11951$\\
\bottomrule
\end{tabular*}
\end{table}

It follows that $\Ball{c_a}{R}=M_a$. Every other client is at
distance at least $D$, and every client is at distance less
than $2R$ since $11951<4\cdot3771$.

\subparagraph*{Which copies can have radius below $D$?}
Such a copy must serve all of $M_a$, since it has to serve
$U=|M_a|$ distinct clients. Consequently, two conflicting
choices cannot both have radius below $D$. This includes two
copies of the same facility. The copies of radius below $D$
therefore give distinct independent vertices in distinct
positions.

Conversely, let $q\le p-1$ and take $q$ independent vertices.
Give them distinct positions. Their $q$ sets $M_a$ are
pairwise disjoint. Open the corresponding facilities and
give each its set at radius $R$. Open $p-q$ further distinct
facilities, which is possible since $(p-1)h\ge p$. Partition
the remaining $(p-q)U$ clients into groups of size $U$ and
assign one group to each new facility at radius at most $2R$.
This assignment works for hard and soft capacities.

\subparagraph*{Distinguishing the two cases.}
In the \YES{} case we can take $q=p-1$, so the optimum is at
most $(p+1)R$. In the \NO{} case fewer than $p/c$ copies can
have radius below $D$. The cost is then greater than
$(1-1/c)pD$. Our choice of $c$ and the inequality $p>c$ give
\[
 \rho(1+1/p)R < \rho(1+1/c)R < (1-1/c)D .
\]
On a \YES{} instance a $\rho$-approximation must therefore
return more than $p/c$ copies of radius below $D$. Otherwise
at least $(1-1/c)p$ copies would each cost at least $D$.
Counting the copies of radius below $D$ distinguishes the
cases using only comparisons of squared distances with $9787$.

The number of choices, clients and coordinates is polynomial
in $h$, and every coordinate is an integer between $0$ and
$64$. The $f_a$ and $u_x$ coordinates ensure that all points
are distinct. Since $k=p$, both claims follow from
Section~\ref{sec:gap}.
\end{proof}

In particular, the threshold is strictly greater than $1.611$,
since $9787\cdot1000^2-3771\cdot1611^2=44509>0$. The facilities
in the construction are separate from the clients. Thus the
lower bound concerns the supplier model. The replacement
argument of Theorem~\ref{thm:eu-variants} also applies when
every point plays both roles.
\FloatBarrier

\Needspace{9\baselineskip}
\section{Concluding remarks}

For both metrics we chose centers and radii before assigning a
single client. Hall's theorem allowed us to use the same
extra client when counting the neighbors of different collections
of centers.
In general metrics the triangle inequality supplied these
clients. In Euclidean space the corresponding question led to
the array of Lemma~\ref{lem:array} and the constant
$\sqrt{2+\sqrt2}$.

With nonuniform hard capacities we obtain a saving of order
$1/k$ in both settings.
Corollary~\ref{cor:full-saving} shows that this order is optimal
under the Clique hypothesis. Can we rule out every unbounded
computable improvement over $1/k$ under $\FPT\ne\Wone$ alone?
Theorem~\ref{thm:poly-saving} rules out an improvement by any
fixed positive power of $k$ under this assumption.

In the supplier model, uniform soft capacities already give
the threshold of $3$ in general metrics. In Euclidean space the
same freedom to open copies lets us save a constant below
$\alpha$. We can also obtain this saving with uniform hard
capacities. For these Euclidean supplier problems our bounds
leave a gap between $\sqrt{9787/3771}$ and $\alpha-1/10000$.
What is the best constant in each case?

\section*{Scope of this version}

We obtained our results independently of Feng et al.~\cite{Feng26}.
When they posted their results for general metrics on arXiv,
we decided to make this version of our work public. We plan to
study our arguments in greater depth, simplify them where possible,
and rewrite the proofs to make them easier to follow and verify.

\section*{Use of AI Tools}

The authors first studied Capacitated Sum of Radii in Euclidean space with
nonuniform hard capacities. Their initial ideas led to a
deterministic FPT $(A+\varepsilon)$-approximation, where
$A=1+\sqrt2+\sqrt{2+2\sqrt2}\approx 4.61158$.
They then used ChatGPT (GPT 6.2 Astra) to show that, assuming
$\FPT\ne\Wone$, no deterministic FPT algorithm can achieve a fixed
approximation factor below $\sqrt{2+\sqrt2}\approx 1.84776$.
With the help of GPT 6.3 Astra, they obtained the matching upper
bound in Sections~\ref{sec:esearch}--\ref{sec:eend} and developed
the proof of the lower bound presented in Section~\ref{sec:elower}.
The authors subsequently turned to general metrics and used
GPT 6.2 Astra to obtain the tight upper and lower bounds in
Sections~\ref{sec:metric-upper}--\ref{sec:analysis}
and~\ref{sec:metric-lower}, respectively. They also used GPT 6.2
Astra to check the arguments and help draft the manuscript.
They used GPT 6.3 Astra to simplify the algorithms and proofs in
both settings, study the dependence on $k$, and improve the
exposition.

\FloatBarrier


\begin{thebibliography}{10}
\interlinepenalty=10000

\bibitem{Achlioptas03}
Dimitris Achlioptas.
\newblock Database-friendly random projections: {Johnson--Lindenstrauss} with
  binary coins.
\newblock {\em Journal of Computer and System Sciences}, 66(4):671--687, 2003.
\newblock \href {https://doi.org/10.1016/S0022-0000(03)00025-4}
  {\path{doi:10.1016/S0022-0000(03)00025-4}}.

\bibitem{AhmadianS16}
Sara Ahmadian and Chaitanya Swamy.
\newblock Approximation algorithms for clustering problems with lower bounds
  and outliers.
\newblock In {\em 43rd International Colloquium on Automata, Languages, and
  Programming (ICALP 2016)}, volume 55 of {\em LIPIcs}, pages 69:1--69:15, 2016.
\newblock \href {https://doi.org/10.4230/LIPIcs.ICALP.2016.69}
  {\path{doi:10.4230/LIPIcs.ICALP.2016.69}}.

\bibitem{AnBCGMS15}
Hyung-Chan An, Aditya Bhaskara, Chandra Chekuri, Shalmoli Gupta, Vivek Madan,
  and Ola Svensson.
\newblock Centrality of trees for capacitated {$k$}-center.
\newblock {\em Mathematical Programming}, 154(1--2):29--53, 2015.
\newblock \href {https://doi.org/10.1007/s10107-014-0857-y}
  {\path{doi:10.1007/s10107-014-0857-y}}.

\bibitem{BadoiuC03}
Mihai B\u{a}doiu and Kenneth~L. Clarkson.
\newblock Smaller core-sets for balls.
\newblock In {\em Proceedings of the Fourteenth Annual ACM-SIAM Symposium
  on Discrete Algorithms (SODA 2003)}, pages 801--802, 2003.
\newblock URL: \url{https://kenclarkson.org/coresets2.pdf}.

\bibitem{BadoiuHI02}
Mihai B\u{a}doiu, Sariel Har-Peled, and Piotr Indyk.
\newblock Approximate clustering via core-sets.
\newblock In {\em Proceedings of the 34th Annual ACM Symposium on Theory
  of Computing (STOC 2002)}, pages 250--257, 2002.
\newblock \href {https://doi.org/10.1145/509907.509947}
  {\path{doi:10.1145/509907.509947}}.

\bibitem{BandyapadhyayC25}
Sayan Bandyapadhyay and Tianzhi Chen.
\newblock Improved {FPT} approximation for sum of radii clustering with
  mergeable constraints.
\newblock In {\em Approximation, Randomization, and Combinatorial
  Optimization. Algorithms and Techniques (APPROX/RANDOM 2025)},
  volume 353 of {\em LIPIcs}, pages 23:1--23:17, 2025.
\newblock \href {https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2025.23}
  {\path{doi:10.4230/LIPIcs.APPROX/RANDOM.2025.23}}.

\bibitem{BandyapadhyayLS23}
Sayan Bandyapadhyay, William Lochet, and Saket Saurabh.
\newblock {FPT} constant-approximations for capacitated clustering to minimize
  the sum of cluster radii.
\newblock In {\em 39th International Symposium on Computational Geometry (SoCG
  2023)}, volume 258 of {\em LIPIcs}, pages 12:1--12:14, 2023.
\newblock URL: \url{https://arxiv.org/abs/2303.07923v2}, \href
  {https://doi.org/10.4230/LIPIcs.SoCG.2023.12}
  {\path{doi:10.4230/LIPIcs.SoCG.2023.12}}.

\bibitem{BronnimannG95}
Herv\'e Br\"onnimann and Michael~T. Goodrich.
\newblock Almost optimal set covers in finite {VC}-dimension.
\newblock {\em Discrete \& Computational Geometry}, 14(4):463--479, 1995.
\newblock \href {https://doi.org/10.1007/BF02570718}
  {\path{doi:10.1007/BF02570718}}.

\bibitem{BuchemERW24}
Moritz Buchem, Katja Ettmayr, Hugo K.~K. Rosado, and Andreas Wiese.
\newblock A {$(3+\varepsilon)$}-approximation algorithm for the minimum sum of
  radii problem with outliers and extensions for generalized lower bounds.
\newblock In {\em Proceedings of the 2024 Annual ACM-SIAM Symposium on
  Discrete Algorithms (SODA)}, pages 1738--1765, 2024.
\newblock \href {https://doi.org/10.1137/1.9781611977912.69}
  {\path{doi:10.1137/1.9781611977912.69}}.

\bibitem{ChakrabartyS19}
Deeparnab Chakrabarty and Chaitanya Swamy.
\newblock Approximation algorithms for minimum norm and ordered optimization
  problems.
\newblock In {\em Proceedings of the 51st Annual ACM SIGACT Symposium
  on Theory of Computing (STOC 2019)}, pages 126--137, 2019.
\newblock \href {https://doi.org/10.1145/3313276.3316322}
  {\path{doi:10.1145/3313276.3316322}}.

\bibitem{CharikarP04}
Moses Charikar and Rina Panigrahy.
\newblock Clustering to minimize the sum of cluster diameters.
\newblock {\em Journal of Computer and System Sciences}, 68(2):417--441, 2004.
\newblock \href {https://doi.org/10.1016/j.jcss.2003.07.014}
  {\path{doi:10.1016/j.jcss.2003.07.014}}.

\bibitem{ChenXXZ24}
Xianrun Chen, Dachuan Xu, Yicheng Xu, and Yong Zhang.
\newblock Parameterized approximation algorithms for sum of radii clustering
  and variants.
\newblock In {\em Proceedings of the 38th AAAI Conference on Artificial
  Intelligence (AAAI 2024)}, pages 20666--20673, 2024.
\newblock \href {https://doi.org/10.1609/aaai.v38i18.30053}
  {\path{doi:10.1609/aaai.v38i18.30053}}.

\bibitem{CLZ26}
Yijia Chen, Bundit Laekhanukit, and Yangluo Zheng.
\newblock Subspace recovery and polynomial inapproximability of
  parameterized {$k$-Clique}.
\newblock arXiv preprint arXiv:2612.22155, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.22155}.

\bibitem{CohenAddadL19}
Vincent Cohen-Addad and Jason Li.
\newblock On the fixed-parameter tractability of capacitated clustering.
\newblock In {\em 46th International Colloquium on Automata, Languages, and
  Programming (ICALP 2019)}, volume 132 of {\em LIPIcs}, pages 41:1--41:14, 2019.
\newblock \href {https://doi.org/10.4230/LIPIcs.ICALP.2019.41}
  {\path{doi:10.4230/LIPIcs.ICALP.2019.41}}.

\bibitem{CyganHK12}
Marek Cygan, MohammadTaghi Hajiaghayi, and Samir Khuller.
\newblock {LP} rounding for {$k$}-centers with non-uniform hard capacities.
\newblock In {\em 53rd Annual IEEE Symposium on Foundations of Computer Science
  (FOCS 2012)}, pages 273--282, 2012.
\newblock \href {https://doi.org/10.1109/FOCS.2012.63}
  {\path{doi:10.1109/FOCS.2012.63}}.

\bibitem{CyganK14}
Marek Cygan and Tomasz Kociumaka.
\newblock Constant factor approximation for capacitated {$k$}-center with
  outliers.
\newblock In {\em 31st International Symposium on Theoretical Aspects of
  Computer Science (STACS 2014)}, volume 25 of {\em LIPIcs},
  pages 251--262, 2014.
\newblock \href {https://doi.org/10.4230/LIPIcs.STACS.2014.251}
  {\path{doi:10.4230/LIPIcs.STACS.2014.251}}.

\bibitem{DaiLi26}
Han Dai and Shi Li.
\newblock Capacitated sum of radii: Improved {FPT} approximations and hardness
  bounds.
\newblock arXiv preprint arXiv:2612.07177, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.07177}.

\bibitem{DaiLP26}
Han Dai, Shi Li, and Sijin Peng.
\newblock On tight {FPT} time approximation algorithms for {$k$}-clustering
  problems.
\newblock In {\em 53rd International Colloquium on Automata, Languages, and
  Programming (ICALP 2026)}, volume 374 of {\em LIPIcs}, pages 72:1--72:23, 2026.
\newblock \href {https://doi.org/10.4230/LIPIcs.ICALP.2026.72}
  {\path{doi:10.4230/LIPIcs.ICALP.2026.72}}.

\bibitem{EdmondsK72}
Jack Edmonds and Richard~M. Karp.
\newblock Theoretical improvements in algorithmic efficiency for network flow
  problems.
\newblock {\em Journal of the ACM}, 19(2):248--264, 1972.
\newblock \href {https://doi.org/10.1145/321694.321699}
  {\path{doi:10.1145/321694.321699}}.

\bibitem{Feng26}
Hao Feng, Zhize Li, Chenglin Fan, Junyu Huang, and Qilong Feng.
\newblock Optimal {FPT} approximations for capacitated sum of radii.
\newblock arXiv preprint arXiv:2612.36267, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.36267}.

\bibitem{FiltserG26}
Arnold Filtser and Ameet Gadekar.
\newblock {FPT} approximations for capacitated sum of radii and diameters.
\newblock In {\em 42nd International Symposium on Computational Geometry (SoCG
  2026)}, volume 367 of {\em LIPIcs}, pages 48:1--48:18, 2026.
\newblock URL: \url{https://arxiv.org/abs/2409.04984v2}, \href
  {https://doi.org/10.4230/LIPIcs.SoCG.2026.48}
  {\path{doi:10.4230/LIPIcs.SoCG.2026.48}}.

\bibitem{FordF56}
L.~R. Ford, Jr. and D.~R. Fulkerson.
\newblock Maximal flow through a network.
\newblock {\em Canadian Journal of Mathematics}, 8:399--404, 1956.
\newblock \href {https://doi.org/10.4153/CJM-1956-045-5}
  {\path{doi:10.4153/CJM-1956-045-5}}.

\bibitem{FoxS11}
Jacob Fox and Benny Sudakov.
\newblock Dependent random choice.
\newblock {\em Random Structures \& Algorithms}, 38(1--2):68--99, 2011.
\newblock \href {https://doi.org/10.1002/rsa.20344}
  {\path{doi:10.1002/rsa.20344}}.

\bibitem{FriggstadJ22}
Zachary Friggstad and Mahya Jamshidian.
\newblock Improved polynomial-time approximations for clustering with minimum
  sum of radii or diameters.
\newblock In {\em 30th Annual European Symposium on Algorithms (ESA 2022)},
  volume 244 of {\em LIPIcs}, pages 56:1--56:14, 2022.
\newblock \href {https://doi.org/10.4230/LIPIcs.ESA.2022.56}
  {\path{doi:10.4230/LIPIcs.ESA.2022.56}}.

\bibitem{Gadekar26}
Ameet Gadekar.
\newblock {On the Parameterized Approximability of (Mergeable) Sum of Radii
  Clustering}.
\newblock In {\em 21st International Symposium on Parameterized and Exact
  Computation (IPEC 2026)}, volume 398 of {\em LIPIcs}, pages 10:1--10:19,
  2026.
\newblock \href {https://doi.org/10.4230/LIPIcs.IPEC.2026.10}
  {\path{doi:10.4230/LIPIcs.IPEC.2026.10}}.

\bibitem{Gale57}
David Gale.
\newblock A theorem on flows in networks.
\newblock {\em Pacific Journal of Mathematics}, 7(2):1073--1082, 1957.
\newblock \href {https://doi.org/10.2140/pjm.1957.7.1073}
  {\path{doi:10.2140/pjm.1957.7.1073}}.

\bibitem{GibsonKKPV10}
Matt Gibson, Gaurav Kanade, Erik Krohn, Imran~A. Pirwani, and
  Kasturi Varadarajan.
\newblock On metric clustering to minimize the sum of radii.
\newblock {\em Algorithmica}, 57(3):484--498, 2010.
\newblock \href {https://doi.org/10.1007/s00453-009-9282-7}
  {\path{doi:10.1007/s00453-009-9282-7}}.

\bibitem{GibsonKKPV12}
Matt Gibson, Gaurav Kanade, Erik Krohn, Imran~A. Pirwani, and
  Kasturi Varadarajan.
\newblock On clustering to minimize the sum of radii.
\newblock {\em SIAM Journal on Computing}, 41(1):47--60, 2012.
\newblock \href {https://doi.org/10.1137/100798144}
  {\path{doi:10.1137/100798144}}.

\bibitem{Gonzalez85}
Teofilo~F. Gonzalez.
\newblock Clustering to minimize the maximum intercluster distance.
\newblock {\em Theoretical Computer Science}, 38:293--306, 1985.
\newblock \href {https://doi.org/10.1016/0304-3975(85)90224-5}
  {\path{doi:10.1016/0304-3975(85)90224-5}}.

\bibitem{GoverK10}
Eugene Gover and Nishan Krikorian.
\newblock Determinants and the volumes of parallelotopes and zonotopes.
\newblock {\em Linear Algebra and its Applications}, 433(1):28--40, 2010.
\newblock \href {https://doi.org/10.1016/j.laa.2010.01.031}
  {\path{doi:10.1016/j.laa.2010.01.031}}.

\bibitem{GrandoniGY26}
Fabrizio Grandoni, Anupam Gupta, and Jatin Yadav.
\newblock {FPT} approximation schemes for min-sum radii and min-sum diameters
  clustering.
\newblock arXiv preprint arXiv:2605.10895, 2026.
\newblock The \href{https://focs.computer.org/2026/main-program/}{program}
  of the {\em 67th IEEE Symposium on Foundations of Computer Science
  (FOCS 2026)} lists this paper as {\em FPT Approximation Schemes for
  Min-Sum Radii and Min-Sum Diameters}.
\newblock URL: \url{https://arxiv.org/abs/2605.10895}.

\bibitem{GrandoniGYPTAS26}
Fabrizio Grandoni, Anupam Gupta, and Jatin Yadav.
\newblock A {PTAS} for the minimum sum of radii problem.
\newblock arXiv preprint arXiv:2612.20647, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.20647}.

\bibitem{Hall35}
Philip Hall.
\newblock On representatives of subsets.
\newblock {\em Journal of the London Mathematical Society}, 10(1):26--30, 1935.
\newblock \href{https://doi.org/10.1112/jlms/s1-10.37.26}
  {\path{doi:10.1112/jlms/s1-10.37.26}}.

\bibitem{HochbaumS85}
Dorit~S. Hochbaum and David~B. Shmoys.
\newblock A best possible heuristic for the {$k$}-center problem.
\newblock {\em Mathematics of Operations Research}, 10(2):180--184, 1985.
\newblock \href {https://doi.org/10.1287/moor.10.2.180}
  {\path{doi:10.1287/moor.10.2.180}}.

\bibitem{HochbaumS86}
Dorit~S. Hochbaum and David~B. Shmoys.
\newblock A unified approach to approximation algorithms for bottleneck
  problems.
\newblock {\em Journal of the ACM}, 33(3):533--550, 1986.
\newblock \href {https://doi.org/10.1145/5925.5933}
  {\path{doi:10.1145/5925.5933}}.

\bibitem{HopcroftK73}
John~E. Hopcroft and Richard~M. Karp.
\newblock An {$n^{5/2}$} algorithm for maximum matchings in bipartite graphs.
\newblock {\em SIAM Journal on Computing}, 2(4):225--231, 1973.
\newblock \href {https://doi.org/10.1137/0202019}
  {\path{doi:10.1137/0202019}}.

\bibitem{InamdarV20}
Tanmay Inamdar and Kasturi Varadarajan.
\newblock Capacitated sum-of-radii clustering: An {FPT} approximation.
\newblock In {\em 28th Annual European Symposium on Algorithms (ESA 2020)},
  volume 173 of {\em LIPIcs}, pages 62:1--62:17, 2020.
\newblock \href {https://doi.org/10.4230/LIPIcs.ESA.2020.62}
  {\path{doi:10.4230/LIPIcs.ESA.2020.62}}.

\bibitem{JaiswalKY26}
Ragesh Jaiswal, Amit Kumar, and Jatin Yadav.
\newblock {FPT} approximation for capacitated sum of radii.
\newblock {\em Journal of Computer and System Sciences}, 160:103799, 2026.
\newblock \href {https://doi.org/10.1016/j.jcss.2026.103799}
  {\path{doi:10.1016/j.jcss.2026.103799}}.

\bibitem{Johnson74}
David~S. Johnson.
\newblock Approximation algorithms for combinatorial problems.
\newblock {\em Journal of Computer and System Sciences}, 9(3):256--278, 1974.
\newblock \href {https://doi.org/10.1016/S0022-0000(74)80044-9}
  {\path{doi:10.1016/S0022-0000(74)80044-9}}.

\bibitem{JohnsonL84}
William~B. Johnson and Joram Lindenstrauss.
\newblock Extensions of {Lipschitz} mappings into a {Hilbert} space.
\newblock In {\em Conference on Modern Analysis and Probability}, volume~26
  of {\em Contemporary Mathematics}, pages 189--206. American Mathematical
  Society, 1984.
\newblock \href {https://doi.org/10.1090/conm/026/737400}
  {\path{doi:10.1090/conm/026/737400}}.

\bibitem{KarthikK22}
Karthik C.~S. and Subhash Khot.
\newblock Almost polynomial factor inapproximability for parameterized
  {$k$-Clique}.
\newblock In {\em 37th Computational Complexity Conference (CCC 2022)},
  volume 234 of {\em LIPIcs}, pages 6:1--6:21, 2022.
\newblock \href {https://doi.org/10.4230/LIPIcs.CCC.2022.6}
  {\path{doi:10.4230/LIPIcs.CCC.2022.6}}.

\bibitem{KhullerS00}
Samir Khuller and Yoram~J. Sussmann.
\newblock The capacitated {$k$}-center problem.
\newblock {\em SIAM Journal on Discrete Mathematics}, 13(3):403--418, 2000.
\newblock \href {https://doi.org/10.1137/S0895480197329776}
  {\path{doi:10.1137/S0895480197329776}}.

\bibitem{KumarMOS26}
Pankaj Kumar, Haiko M\"uller, Sebastian Ordyniak, and Melanie Schmidt.
\newblock On the parameterized complexity of min-sum-radii.
\newblock In {\em 20th Scandinavian Symposium on Algorithm Theory
  (SWAT 2026)}, volume 370 of {\em LIPIcs}, pages 26:1--26:18, 2026.
\newblock \href {https://doi.org/10.4230/LIPIcs.SWAT.2026.26}
  {\path{doi:10.4230/LIPIcs.SWAT.2026.26}}.

\bibitem{Laek26}
Bundit Laekhanukit.
\newblock A note on total {FPT}-inapproximability of {$k$-Clique}
  from the {$k$-Clique} hypothesis.
\newblock arXiv preprint arXiv:2612.26260, 2026.
\newblock URL: \url{https://arxiv.org/abs/2612.26260}.

\bibitem{Lin21}
Bingkai Lin.
\newblock Constant approximating {$k$-Clique} is {W[1]}-hard.
\newblock In {\em Proceedings of the 53rd Annual ACM SIGACT Symposium on Theory
  of Computing (STOC 2021)}, pages 1749--1756, 2021.
\newblock URL: \url{https://arxiv.org/abs/2102.04769}, \href
  {https://doi.org/10.1145/3406325.3451016}
  {\path{doi:10.1145/3406325.3451016}}.

\bibitem{SpielmanS11}
Daniel~A. Spielman and Nikhil Srivastava.
\newblock Graph sparsification by effective resistances.
\newblock {\em SIAM Journal on Computing}, 40(6):1913--1926, 2011.
\newblock \href {https://doi.org/10.1137/080734029}
  {\path{doi:10.1137/080734029}}.

\bibitem{Zuckerman07}
David Zuckerman.
\newblock Linear degree extractors and the inapproximability of max clique
  and chromatic number.
\newblock {\em Theory of Computing}, 3:103--128, 2007.
\newblock \href {https://doi.org/10.4086/toc.2007.v003a006}
  {\path{doi:10.4086/toc.2007.v003a006}}.

\end{thebibliography}
\end{document}